\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{xcolor,microtype,enumitem}
\usepackage{graphicx,tikz,caption,needspace,placeins}
\usetikzlibrary{arrows.meta,positioning,calc,matrix,fit,backgrounds,decorations.pathreplacing}
\definecolor{inkBlue}{HTML}{174B75}
\definecolor{warmRed}{HTML}{AF4D36}
\definecolor{mutedGray}{HTML}{66717C}
\definecolor{paleBlue}{HTML}{EAF2F7}
\definecolor{softGreen}{HTML}{186B5A}
\definecolor{paleGreen}{HTML}{EAF4EF}
\newcommand{\readerstep}[1]{\par\medskip\noindent\textbf{#1}\quad}

\definecolor{linkblue}{HTML}{164B79}
\definecolor{linkgreen}{HTML}{186B5A}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkgreen,urlcolor=linkblue]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\diag}{diag}

\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Motives and apolar algebras of immanants},pdfauthor={Eren Ercan}}
\title{Motives and apolar algebras of immanants}
\author{Eren Ercan}
\date{4 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine the K3 contribution to every scalar fibre of the fourth
permanent and compute the number of points in every fibre over every
finite field. The same calculation gives all unit-target congruence
counts over complete discrete valuation rings. Over $\mathbb C$, size
four is the first permanent size with non-mixed-Tate fibres: every such
fibre is rational and has non-Tate compactly supported cohomology.
The arithmetic is governed by the weight-three CM form
$\eta(2\tau)^3\eta(6\tau)^3$ away from the primes two and three, which
we treat directly. For graph vertex products, we reduce the fibre
motives to the simplex Laurent-polynomial family; the difference
between the bipartition sizes determines the residual dimension.

For every irreducible immanant of size $n\ge4$, we classify the
quadratic apolar relations in characteristic zero or $p\ge n-1$.
The determinant and permanent are precisely the Koszul cases in this
range. In the fixed-point character family, we determine all apolar
Hilbert functions over every field. Apolarity commutes with arbitrary
coefficient base change in odd size; in even size the comparison
kernel is a square-zero socle in the middle degree. For smooth quadric
cones, we determine the singularities of their schemes of points over
square-zero algebras and compute the normalization at the first
nonnormal case. The conductor cover has a crepant resolution in every
characteristic, and its generic algebra is the even Clifford algebra
of a binary quadratic form. Explicit equations for the Coble quotient
and the elliptic pencils complete the study of the permanent K3 surface.
\end{abstract}

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
An immanant weights the permutation monomials of a matrix by the values
of an irreducible character. For $\lambda\vdash n$, write
\[
 I_\lambda(X)=\sum_{\sigma\in S_n}\chi^\lambda(\sigma)
                         \prod_{i=1}^n x_{i,\sigma(i)}.
\]
The characters are ordinary irreducible characters of $S_n$. Their
integer values are reduced in the ground field, so this definition
also applies in positive characteristic. The trivial and sign
characters give the permanent and determinant.

The scalar fibres and derivative spaces of these polynomials lead to
the results below. Expanding a permanent along one row turns a fibre
calculation into the study of a cofactor variety. Differentiating an
immanant separates its character values into small matching blocks.
The first construction leads to a K3 surface and a point-count formula;
the second gives the apolar classification. Schemes of points over
square-zero algebras provide a third setting in which derivatives
control the geometry, through the ranks of their Jacobian matrices.

\subsection*{Results and reading routes}
\label{reader:results}
\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.18\textwidth}X>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.15\textwidth}@{}}
\toprule
Object & Main conclusion & Field or range & Proof\\
\midrule
Fourth permanent & K3 fibre classes; first non-Tate permanent size;
all finite-field and unit congruence counts & Classes: $\operatorname{char}k=0$ or $>3$;
counts: every finite field &
\S\ref{sp:permanent-motive-section}\\
Graph vertex products & Reduction to the simplex Laurent family;
Artin--Tate fibres for nonbipartite graphs & Every field; rational motives &
\S\ref{seqgraph:section}\\
Balanced graphs & Minimal exponents from maximum matchings;
quadratic transverse singularities on the coefficient discriminant &
$\mathbb C$; matching-covered graphs &
Thm.~\ref{explore:graph-exponent}\\
Irreducible immanants & All quadratic apolar relations;
Koszul precisely for determinant and permanent & $n\ge4$;
$\operatorname{char}k=0$ or $p\ge n-1$ &
Thm.~\ref{seqchar:quadratic-classification}\\
Fixed-point family & All Hilbert functions; arbitrary base change;
even-size middle socle & $n\ge4$; every field &
Thms.~\ref{seqchar:standard-hilbert}, \ref{seqchar:apolar-basechange}\\
Square-zero sources & Jacobian-rank criteria; quadric normalizations
and crepant conductor covers & Every field; geometric hypotheses
in the statements &
Thms.~\ref{sequelgeom:lci-thresholds}, \ref{sequelgeom:quadric-normalization}\\
Cayley Hessian K3 & Coble quotient, two elliptic pencils
and noncongruence modular coverings & Characteristic zero &
Props.~\ref{ep:belyi}, \ref{sp:coble-invariant-ring}\\
\bottomrule
\end{tabularx}
\caption{Principal conclusions and their hypotheses. Each reference links
to the statement or the beginning of its proof sequence.}
\label{reader:result-table}
\end{table}

The permanent-fibre calculation in \S\ref{sp:permanent-motive-section}
and the apolar classification can be read independently.
The graph reduction proves the size-three assertion used in the
permanent comparison and then develops the elliptic residual family.
Part~\ref{reader:part-sources} begins with tangent-space dimensions;
its incidence construction gives the quadric normalization and
conductor. Part~\ref{reader:part-k3} returns to the permanent K3 surface
and computes its elliptic pencils and quotient maps.

\clearpage

\subsection*{Permanent fibres and their arithmetic}
Let $X_a=\{\per_4=a\}\subset\mathbb A^{16}$, and let
$\mathcal C\subset\mathbb A^{12}$ be the common zero locus of the four
maximal permanents of a $3\times4$ matrix. If $d$ is the last row, then
\[
 \per_4(M,d)=\sum_{j=1}^4 P_j(M)d_j.
\]
For $M\notin\mathcal C$, this is one nonzero linear equation in four
variables. It follows that the fibre classes satisfy
\[
 [X_a]=\mathbb L^{15}-\mathbb L^3[\mathcal C]\quad(a\ne0),\qquad
 [X_0]=\mathbb L^{15}+\mathbb L^3(\mathbb L-1)[\mathcal C],
\]
where $\mathbb L=[\mathbb A^1]$. The main calculation determines
$[\mathcal C]$. In characteristic zero or greater than three,
\[
 [\mathcal C]=A(\mathbb L)+(\mathbb L-1)^6[S],\qquad
 S\longrightarrow\{e_1e_3-4e_4=0\}\subset\mathbb P^3,
\]
where $e_i$ are the elementary symmetric polynomials and $S$ is the
minimal resolution. The polynomial $A$ is given in
\eqref{sp:cofactor-tate-polynomial}. Thus the whole contribution outside
the Tate classes is expressed through the Cayley Hessian K3 surface.

Over $\mathbb C$, every scalar permanent fibre in sizes at most three
is mixed Tate, whereas every size-four fibre has off-diagonal Hodge
types. Every size-four fibre is also rational, and every nonzero fibre
is smooth. Compactly supported cohomology records the complement of
a rational chart, which is where the K3 contribution occurs.

The fibre counts are explicit over every finite field. For
$q=p^r$ with $p>3$, their nonpolynomial term is governed by the
Frobenius traces of $\eta(2\tau)^3\eta(6\tau)^3$.
At $p=3$, a configuration of twenty-one rational divisor classes gives
the remaining trace $(-3)^r$. Characteristic two gives the determinant
counts. Proposition~\ref{sp:permanent-four-cm-count} and
Corollary~\ref{sp:all-finite-fields-permanent-count} state the formulas.
The same row expansion gives, for every unit target in a complete
discrete valuation ring with residue field $\mathbb F_q$,
\[
             N_k(a)=q^{15(k-1)}N_1(\bar a).
\]
Here $N_k$ counts matrices modulo the $k$th power of the maximal ideal;
the ramification is arbitrary.

Kirkup obtained the eight components of $\mathcal C$ and the
fourteen-node quartic attached to its nondegenerate component
\cite{Kirkup}. The Cayley Hessian surface and its transcendental lattice
are classical~\cite{DvG}. Our fibre calculation includes every boundary
stratum, so it gives identities in the Grothendieck ring over the ground
field, together with their Hodge and counting consequences.

\subsection*{Apolar algebras and coefficient specialization}
The degree-$q$ part of an apolar algebra is the space of derivatives
of order $q$. The row and column multigrading decomposes the associated
catalecticant into blocks indexed by partial matchings. In degree two,
each block has two columns. Classifying when these columns are
dependent determines all quadratic apolar relations.

Theorem~\ref{seqchar:quadratic-classification} performs this calculation
for every irreducible character, for $n\ge4$ in characteristic zero or
$p\ge n-1$. It gives the full quadratic annihilator and the second
catalecticant rank. The determinant and permanent are precisely the
Koszul cases in this range. The same rank calculation excludes every
other immanant from both same-size determinant and permanent orbit
closures.

For the family with coefficient $t+\operatorname{fix}(\sigma)$, the
matching blocks have entries $t+u_\alpha+v_\beta$. Their Smith forms
determine all Hilbert functions over every field and the comparison
under every coefficient base change. In odd size that comparison is
an isomorphism. In even size it has a middle-degree square-zero socle
kernel. The flat limit and the apolar algebra of the specialized
polynomial are connected by this quotient; the latter remains
Gorenstein.

\subsection*{Graph fibres and generalized jets}
For a graph, let $F_c=\sum_vc_v\prod_{e\ni v}x_e$ be the sum of its
vertex monomials, with coefficients $c_v$. The incidence matrix gives the relations among these
monomials. In the bipartite case, deleting one variable on each side
reduces the fibre recursively to
\[
 \prod_{i=1}^{d}z_i=\rho,\qquad \sum_{i=1}^{d}z_i=t,
 \qquad d=\bigl||U|-|V|\bigr|.
\]
The cases $d=1,2,3$ give finite schemes and a marked elliptic curve;
nonbipartite graphs give quadratic covers with Artin--Tate motives.
This also explains the mixed Tate result for the third permanent.

For a connected simple balanced graph over $\mathbb C$, assume that
every edge belongs to a perfect matching, and write $n$ for the size of
each part. If $S$ is a proper nonempty coefficient support, its minimal exponent is
\[
              \widetilde\alpha(F_c)=|S|-\nu(G[S]),
\]
where $\nu(G[S])$ is the maximum matching size in the induced graph.
For full support, the minimal exponent is $n$ away from
$\prod_{u\in U}c_u=(-1)^n\prod_{v\in V}c_v$, and $n-1$ on this
coefficient hypersurface. In the latter case, the singularity transverse
to the critical torus is an ordinary quadratic singularity in $2n-2$
variables. Here $n\ge2$; Theorem~\ref{explore:graph-exponent} gives the
full statement and the smaller-weight perturbation consequence follows
in the same section.

For a variety $X$, its points over
$k[\epsilon_1,\ldots,\epsilon_r]/(\epsilon_1,\ldots,\epsilon_r)^2$
form a scheme $T_r(X)$. Its points are a point of $X$ together with
$r$ tangent vectors there. The codimensions of the Jacobian-rank strata
determine when $T_r(X)$ is a complete intersection, integral or normal.
For a geometrically smooth projective quadric and its affine cone, an
incidence variety computes the normalization when normality first
fails. The conductor is a quadratic cover with a crepant resolution
in every characteristic. The binary quadratic form on the orthogonal
complement identifies its generic algebra as an even Clifford algebra.

\paragraph{Conventions.}
In the Grothendieck ring, $[X]=[Z]+[X\setminus Z]$ for a closed
subvariety $Z\subset X$, and an affine-space bundle of rank $s$ has
class $\mathbb L^s$ times the class of its base. We apply this relation
to constant-rank strata. Motives have rational coefficients throughout;
their mixed Tate and Artin--Tate subcategories are defined when used.
Each section states its characteristic assumptions. The apolar
operators act by ordinary differentiation on the multiaffine
polynomials under consideration.
\clearpage
\part{Fibre motives}
\label{reader:part-motives}
\section{The K3 contribution to permanent-four fibres}
\label{sp:permanent-motive-section}

Let \(k\) have characteristic zero or characteristic greater than three, and
write \(\mathbb L=[\mathbb A^1_k]\) in \(K_0(\operatorname{Var}_k)\).
Let
\[
 Y=\{e_1(z)e_3(z)-4e_4(z)=0\}\subset\mathbb P^3_k,
 \qquad S\longrightarrow Y
\]
be its minimal resolution. Thus \(S\) is the Cayley Hessian K3 surface
\cite[Section~3.1]{DvG}. Put
\begin{equation}\label{sp:cofactor-tate-polynomial}
 A(\mathbb L)=
 7\mathbb L^8+18\mathbb L^7-76\mathbb L^6+76\mathbb L^5
 -9\mathbb L^4-30\mathbb L^3+16\mathbb L^2-1.
\end{equation}
For a \(3\times4\) matrix \(M\), let \(P_j(M)\) be the permanent of the
matrix obtained by deleting its \(j\)-th column, and set
\[
 \mathcal C=\{P_1=P_2=P_3=P_4=0\}\subset\mathbb A^{12}_k.
\]
Classes here refer to the underlying varieties. The row expansion of
the permanent reduces every scalar fibre to this one cofactor variety.
We compute its class by normalizing the first row and then stratifying
a symmetric matrix by rank.

\begin{theorem}\label{sp:permanent-four-motive}
The cofactor variety satisfies
\begin{equation}\label{sp:cofactor-motive}
 [\mathcal C]=A(\mathbb L)+(\mathbb L-1)^6[S].
\end{equation}
Let \(X_a=\{\operatorname{per}_4=a\}\subset\mathbb A^{16}_k\), and let
\(\mathcal P=\{\operatorname{per}_4=0\}\subset\mathbb P^{15}_k\).
Then
\begin{align}
 [X_a]&=\mathbb L^{15}-\mathbb L^3[\mathcal C],
       &&a\in k^\times, \label{sp:permanent-nonzero-motive}\\
 [X_0]&=\mathbb L^{15}+\mathbb L^3(\mathbb L-1)[\mathcal C],
       \label{sp:permanent-zero-motive}\\
 [\mathcal P]&=[\mathbb P^{14}_k]+\mathbb L^3[\mathcal C].
       \label{sp:permanent-projective-motive}
\end{align}
All identities hold over the ground field \(k\).
\end{theorem}

The factor \((\mathbb L-1)^6\) records six nonzero scalar parameters.
Four normalize the first row. The other two scale a point of the affine
cone over \(Y\) and a vector in the kernel of its rank-three matrix.
The remaining strata contribute polynomials in \(\mathbb L\).
Figure~\ref{reader:cofactor-rank} displays the rank calculation from
which both contributions follow.

\subsection{The rank strata of the cofactor matrix}

Write the three rows as \(a,b,c\), and define
\[
 B_{ii}=0,\qquad B_{ij}=a_kb_l+a_lb_k
       \quad\text{for }\{i,j,k,l\}=\{1,2,3,4\}.
\]
Then
\begin{equation}\label{sp:cofactor-kernel-map}
 (P_1,P_2,P_3,P_4)^t=B(a,b)c^t.
\end{equation}
For any matrix of regular functions, the kernels on a constant-rank
stratum form a vector bundle. Consequently their classes are obtained by
multiplying the stratum class by the appropriate power of \(\mathbb L\).

Stratify \(a\) by its set of nonzero coordinates. If this set has size
\(j\), diagonal changes of \(b\) and \(c\) normalize the nonzero coordinates
of \(a\) to one. More explicitly, choose \(d_i=a_i\) on the support and
\(d_i=1\) elsewhere, put \(D_a=\operatorname{diag}(d_i)\) and
\(a=D_a a'\), and write \(b=D_a b'\), \(c=D_a c'\). Then
\[
 B(a,b)=\left(\prod_i d_i\right)D_a^{-1}B(a',b')D_a^{-1},
\]
so the normalization is an isomorphism of the entire kernel incidence.
Let \(C_j\) denote the class for the fixed row
\(a'=(1,\ldots,1,0,\ldots,0)\) with \(j\) ones. Thus
\begin{equation}\label{sp:support-sum}
 [\mathcal C]=(\mathbb L-1)^4C_4
 +4(\mathbb L-1)^3C_3
 +6(\mathbb L-1)^2C_2+4(\mathbb L-1)C_1+C_0.
\end{equation}

\begin{lemma}\label{sp:boundary-kernel-classes}
The normalized incidences have classes
\begin{align*}
 C_0&=\mathbb L^8,\\
 C_1=C_2&=\mathbb L^6+\mathbb L^5-\mathbb L^3
                   -\mathbb L^2(\mathbb L-1)^4,\\
 C_3&=\mathbb L^5+3\mathbb L^4-3\mathbb L^3,\\
 C_4&=2\mathbb L^4-1+(\mathbb L-1)^2([Y]+10\mathbb L).
\end{align*}
\end{lemma}

\begin{proof}
\readerstep{Support sizes zero, one and two.}
For \(j=0\), the matrix \(B\) vanishes, leaving all eight coordinates of
\((b,c)\) free.

For \(j=1\), one row and column of \(B\) vanish and the remaining block is
\[
 \begin{pmatrix}0&x&y\\x&0&z\\y&z&0\end{pmatrix}.
\]
There is also one free coordinate of \(b\). This block has rank three when
\(xyz\ne0\), rank two on the remainder of
\(\mathbb A^3\setminus\{0\}\), and rank zero at the origin. Indeed, its
determinant is \(2xyz\), and any nonzero off-diagonal entry gives a
nonzero \(2\times2\) minor.
For \(j=2\), the first two rows of \(B\) agree. A change of basis separates
their common kernel and leaves exactly the same block, with coordinates
\(b_3,b_4,b_1+b_2\); a fourth coordinate of \(b\) is free.
Therefore, in both cases,
\[
 C_j=\mathbb L\left\{
 \mathbb L(\mathbb L-1)^3+
 \mathbb L^2\bigl(\mathbb L^3-(\mathbb L-1)^3-1\bigr)
 +\mathbb L^4\right\},
\]
which is the asserted expression.

\readerstep{Support size three.}
Write \(b=(z_1,z_2,z_3,w)\). The matrix is
\[
 \begin{pmatrix}
 0&w&w&z_2+z_3\\
 w&0&w&z_1+z_3\\
 w&w&0&z_1+z_2\\
 z_2+z_3&z_1+z_3&z_1+z_2&0
 \end{pmatrix}.
\]
When \(w\ne0\), the upper \(3\times3\) block is invertible, and the Schur
complement vanishes precisely when
\(z_1z_2+z_1z_3+z_2z_3=0\). This affine quadric cone has class
\(\mathbb L^2\): its projective conic is smooth and has a \(k\)-point.
The contribution from \(w\ne0\) is therefore
\[
 (\mathbb L-1)\{\mathbb L^3-\mathbb L^2+\mathbb L\mathbb L^2\}.
\]
For \(w=0\), the matrix has rank two unless all three sums
\(z_1+z_2,z_1+z_3,z_2+z_3\) vanish. Their coefficient matrix is invertible
in characteristic different from two. Thus this part contributes
\[
 (\mathbb L^3-1)\mathbb L^2+\mathbb L^4.
\]
Adding gives \(C_3\).

\readerstep{Full support.}
For \(j=4\), the normalized matrix is
\[
 H(z)=\begin{pmatrix}
 0&z_3+z_4&z_2+z_4&z_2+z_3\\
 z_3+z_4&0&z_1+z_4&z_1+z_3\\
 z_2+z_4&z_1+z_4&0&z_1+z_2\\
 z_2+z_3&z_1+z_3&z_1+z_2&0
 \end{pmatrix},\qquad
 \det H=-4(e_1e_3-4e_4).
\]
Its rank-zero stratum is the origin; there are
no rank-one points; and its rank-two stratum is the union, with the origin
removed, of the ten lines over the six projective points \([e_i-e_j]\)
and the four permutations of \([-1:1:1:1]\).
Let \(\widehat Y\) be the affine cone over \(Y\), so
\([\widehat Y]=1+(\mathbb L-1)[Y]\).
The rank-three stratum has class
\([\widehat Y]-1-10(\mathbb L-1)\), and the rank-four stratum has class
\(\mathbb L^4-[\widehat Y]\). Hence
\[
 \begin{aligned}
 C_4={}&\mathbb L^4+10\mathbb L^2(\mathbb L-1)
 +\mathbb L\bigl([\widehat Y]-1-10(\mathbb L-1)\bigr)
 +\mathbb L^4-[\widehat Y]\\
 ={}&2\mathbb L^4-1+(\mathbb L-1)^2([Y]+10\mathbb L).
 \end{aligned}
 \]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[anchor=west,font=\bfseries\small,text=inkBlue] at (0,0)
    {The normalized incidence $H(z)c=0$};
 \fill[paleBlue] (0,-1.05) rectangle (14.5,-.4);
 \node[anchor=west] at (.2,-.72) {Base stratum in $\mathbb A^4_z$};
 \node at (8.25,-.72) {$\operatorname{rank}H$};
 \node at (10.5,-.72) {Fibre in $c$};
 \node at (13,-.72) {Class factor};
 \draw[mutedGray!50] (0,-1.12)--(14.5,-1.12);
 \node[anchor=west] at (.2,-1.55) {$z=0$};
 \node at (8.25,-1.55) {$0$};
 \node at (10.5,-1.55) {$\mathbb A^4$};
 \node at (13,-1.55) {$\mathbb L^4$};
 \node[anchor=west] at (.2,-2.25) {Ten punctured lines over nodes of $Y$};
 \node at (8.25,-2.25) {$2$};
 \node at (10.5,-2.25) {$\mathbb A^2$};
 \node at (13,-2.25) {$\mathbb L^2$};
 \fill[paleGreen] (0,-3.3) rectangle (14.5,-2.6);
 \node[anchor=west,text=softGreen] at (.2,-2.95)
    {$\widehat Y\setminus(\{0\}\cup\text{ten punctured lines})$};
 \node[text=softGreen] at (8.25,-2.95) {$3$};
 \node[text=softGreen] at (10.5,-2.95) {$\mathbb A^1$};
 \node[text=softGreen] at (13,-2.95) {$\mathbb L$};
 \node[anchor=west] at (.2,-3.65) {$\mathbb A^4\setminus\widehat Y$};
 \node at (8.25,-3.65) {$4$};
 \node at (10.5,-3.65) {$\{0\}$};
 \node at (13,-3.65) {$1$};
 \draw[mutedGray!50] (0,-4.08)--(14.5,-4.08);
 \node[anchor=west,font=\bfseries\small] at (0,-4.55)
    {Where the six nonzero parameters enter};
 \node[align=center] at (2.2,-5.35)
    {first row\\$a\in\mathbb G_m^4$};
 \node[align=center] at (7.25,-5.35)
    {cone over the rank-three locus\\$z\mapsto[z]\in Y$};
 \node[align=center] at (12.3,-5.35)
    {nonzero kernel vector\\$c\in\ker H(z)\setminus\{0\}$};
 \node[text=softGreen] at (2.2,-6.15) {$4$ scalar parameters};
 \node[text=softGreen] at (7.25,-6.15) {$1$ scalar parameter};
 \node[text=softGreen] at (12.3,-6.15) {$1$ scalar parameter};
\end{tikzpicture}
\caption{The rank strata compute $C_4$ by multiplying each base class
by the displayed fibre class. The rank-three stratum carries the
quartic $Y$. On dense open subsets, its cone and kernel line bundles
are trivial, so the nondegenerate component is birational to
$Y\times\mathbb G_m^6$. Replacing $Y$ by its resolution changes only
the polynomial contribution.}
\label{reader:cofactor-rank}
\end{figure}

\subsection{The resolution over the ground field}

To replace \([Y]\) by \([S]\) over \(k\), we need the exceptional curves
to be split over \(k\). This follows from the following node calculation.
On the coordinate torus the
equation is
\[
 \left(\sum_i z_i\right)\left(\sum_i z_i^{-1}\right)=4.
\]
At a singular point all \(z_i^2\) are equal. In the stated characteristics
this gives the four projective sign patterns with one sign different from
the other three. On the coordinate boundary, points with exactly one zero
are smooth, the six points with two zeros are singular precisely when the
two remaining coordinates sum to zero, and the four coordinate points
are singular. These are all the singular points.

The tangent quadratic forms at representatives of the three orbits are
shown below. The coordinates in the middle column are affine coordinates
centred at the indicated point.
\[
\begin{array}{c|l|c|c}
 \text{node}&\text{tangent quadratic form}&
 \text{determinant}&\text{isotropic vector}\\ \hline
 {[1:0:0:0]}&uv+uw+vw&1/4&(1,0,0)\\
 {[1:-1:0:0]}&-uv-uw-v^2+2vw-w^2&1&(1,0,0)\\
 {[-1:1:1:1]}&3u^2+2uv+2uw-v^2+2vw-w^2&4&(-1,0,1)
\end{array}
\]
Each exceptional conic is therefore smooth and split over \(k\).
Replacing a node by its exceptional \(\mathbb P^1\) changes the class by
\(\mathbb L\), so
\begin{equation}\label{sp:split-node-resolution}
 [Y]=[S]-14\mathbb L.
\end{equation}
The resolution is a K3 surface: a quartic has trivial dualizing sheaf, the
ordinary double points are rational double points, and their resolution
preserves the canonical class and \(H^1(\mathcal O)\).
The classical complex identification and its transcendental lattice are
given in \cite[Section~3.1 and Proposition~3.2]{DvG}.

The same singular-point calculation also verifies the Hessian rank
stratification used above. A rank-at-most-two point of \(H\) is singular
on \(\det H=0\); the four coordinate nodes have rank three and the other
ten nodes have rank two. Any nonzero off-diagonal entry gives a nonzero
principal \(2\times2\) minor. Thus rank at most one forces every entry of
\(H\) to vanish, and the equations \(z_i+z_j=0\) force \(z=0\).

\begin{proof}[Proof of Theorem~\ref{sp:permanent-four-motive}]
\readerstep{The cofactor class.}
Substitute Lemma~\ref{sp:boundary-kernel-classes} and
\eqref{sp:split-node-resolution} into \eqref{sp:support-sum}.
The coefficient of \([S]\) is \((\mathbb L-1)^6\); expanding the remaining
terms gives \eqref{sp:cofactor-tate-polynomial}.

\readerstep{The affine fibres.}
Expand the permanent in the last row \(d\):
\[
 \operatorname{per}_4(a,b,c,d)=\sum_{j=1}^4P_j(a,b,c)d_j.
\]
Over \(\mathbb A^{12}\setminus\mathcal C\), each fibre is a Zariski locally
trivial affine-space bundle of rank three. Over \(\mathcal C\), the
nonzero fibres are empty and the zero fibre is an affine-space bundle of
rank four. Thus
\[
 [X_a]=\mathbb L^3(\mathbb L^{12}-[\mathcal C])\quad(a\ne0),
 \qquad
 [X_0]=\mathbb L^3(\mathbb L^{12}-[\mathcal C])
                      +\mathbb L^4[\mathcal C].
\]
This proves \eqref{sp:permanent-nonzero-motive} and
\eqref{sp:permanent-zero-motive}.

\readerstep{The projective hypersurface.}
Separate the locus where the first three
rows vanish; it is \(\mathbb P^3\). Projection from this locus to
\(\mathbb P^{11}\) has affine-space fibres of dimension three away from
\(\mathbb P(\mathcal C)\), and dimension four over
\(\mathbb P(\mathcal C)\). Hence
\[
 [\mathcal P]=[\mathbb P^3]+\mathbb L^3[\mathbb P^{11}]
       +(\mathbb L^4-\mathbb L^3)[\mathbb P(\mathcal C)].
\]
Using \([\mathcal C]=1+(\mathbb L-1)[\mathbb P(\mathcal C)]\) gives
\eqref{sp:permanent-projective-motive} by addition and multiplication
in the Grothendieck ring.
\end{proof}

\subsection{Components, Hodge types and point counts}

Kirkup obtained the component decomposition over \(\mathbb Q\) by
computer algebra and reduced its nondegenerate component to a quartic
surface with fourteen double points \cite[Proposition~11 and Section~7]{Kirkup}.
The expanded quartic there is \(e_1e_3-4e_4\). The following argument
recovers the decomposition from the rank strata, proves it over the
fields under consideration, and identifies the component's birational
type through the classical Cayley Hessian surface.

\begin{proposition}\label{sp:cofactor-components}
The cofactor variety \(\mathcal C\) has exactly eight geometrically
irreducible components, all of dimension eight:
\begin{enumerate}
 \item the three linear spaces obtained by setting one row to zero;
 \item for each of the four columns, the variety obtained by setting that
 column to zero and imposing the permanent equation on the remaining
 \(3\times3\) matrix;
 \item the closure of the locus where all entries of the first row are
 nonzero, the normalized matrix \(H\) has rank three, and its kernel
 vector is nonzero.
\end{enumerate}
The last component is birational over \(k\) to
\(S\times\mathbb G_m^6\). Over \(\mathbb C\) it is not stably rational.
\end{proposition}

\begin{proof}
The rank strata in Lemma~\ref{sp:boundary-kernel-classes} determine
dimensions as well as classes. Their largest dimensions for the fixed
first rows with support sizes \(0,1,2,3,4\) are respectively
\(8,5,5,5,4\). Adding the support parameters shows that
\(\dim\mathcal C=8\). Every component of the common zero locus of four
equations in \(\mathbb A^{12}\) has dimension at least eight. Hence
every component has dimension eight.

On the locus with all four first-row entries nonzero, the
dimension-eight strata are \(b=0\), \(c=0\), and the rank-three
incidence with \(b,c\ne0\). The first two give the zero-row components.
For the third, the normalization contributes \(\mathbb G_m^4\).
The nonzero cone over a dense open subset of \(Y\) contributes a
\(\mathbb G_m\)-bundle, and a nonzero vector in its kernel contributes
a second \(\mathbb G_m\)-bundle. Both line bundles are trivial over
suitable dense open subsets. Since \(Y\) is geometrically integral and
birational to \(S\), this stratum is geometrically irreducible and
birational to \(S\times\mathbb G_m^6\).

Suppose the first row has support three, with the fourth coordinate
zero. In the matrix used above, the locus \(w\ne0\) has total dimension
at most seven. The only dimension-eight stratum has \(w=0\) and
\((z_1,z_2,z_3)\ne0\). Its equations force \(c_4=0\) and
\[
 (z_2+z_3)c_1+(z_1+z_3)c_2+(z_1+z_2)c_3=0.
\]
These say precisely that the fourth column vanishes and that the
permanent of the other three columns is zero. Varying the omitted
column gives four components. Each is geometrically irreducible:
the permanent is a primitive linear polynomial in one row, whose
three quadratic coefficients have no common factor.

Support sizes one and two give dimensions at most six and seven, so
they give no further components. The stratum \(a=0\) is the third
zero-row component. This exhausts all components and also shows that
the eight listed components are distinct. Over \(\mathbb C\), stable
rationality of the last component would imply stable rationality of
\(S\). A smooth projective K3 surface has
\(H^0(S,\Omega_S^2)\ne0\), which excludes stable rationality.
\end{proof}

\begin{corollary}\label{sp:permanent-four-not-tate}
Over \(\mathbb C\), the cofactor variety \(\mathcal C\), every affine
fibre \(X_a\), and the projective permanent hypersurface \(\mathcal P\)
have non-Tate compactly supported cohomology. In particular their motives
with compact support are not mixed Tate.
\end{corollary}

\begin{proof}
Write \(E(-;u,v)\) for the Hodge--Deligne polynomial. A K3 surface has
\[
 E(S;u,v)=1+20uv+u^2+v^2+(uv)^2.
\]
The terms with unequal powers of \(u\) and \(v\) in \(E(\mathcal C;u,v)\)
are exactly
\[
 (uv-1)^6(u^2+v^2).
\]
For \(X_a\) with \(a\ne0\), for \(X_0\), and for \(\mathcal P\), they are,
respectively,
\[
 -(uv)^3(uv-1)^6(u^2+v^2),\qquad
 (uv)^3(uv-1)^7(u^2+v^2),\qquad
 (uv)^3(uv-1)^6(u^2+v^2).
\]
Each is nonzero. Mixed Tate cohomology has only diagonal Hodge types, so
these expressions prove the claim.
\end{proof}

\begin{corollary}\label{sp:first-nontate-permanent}
Over \(\mathbb C\), size four is the first permanent size whose scalar
fibres fail to be mixed Tate. Every scalar fibre in sizes at most three
is mixed Tate, whereas every scalar fibre in size four is rational and
has non-Tate compactly supported cohomology. Moreover, every nonzero
permanent-four fibre is smooth.
\end{corollary}

\begin{proof}
Size one gives points. Changing the sign of one entry identifies the
size-two permanent with the determinant. Its zero fibre is stratified
by ranks zero and one; the rank-one stratum is a \(\mathbb G_m\)-bundle
over \(\mathbb P^1\times\mathbb P^1\). A nonzero fibre is isomorphic
to \(\operatorname{SL}_2\), an \(\mathbb A^1\)-bundle over
\(\mathbb A^2\setminus\{0\}\). These strata and bundles are mixed Tate.
Corollary~\ref{seqgraph:permanent-three-motive} handles size three, and
Corollary~\ref{sp:permanent-four-not-tate} handles size four.
The row expansion exhibits an affine-space bundle of rank three over
the nonempty open subset \(\mathbb A^{12}\setminus\mathcal C\).
It is rational and is the whole nonzero fibre. In the zero fibre its
complement has dimension \(\dim\mathcal C+4=12\), whereas every
component of the hypersurface has dimension fifteen. The bundle is
therefore dense, proving rationality of the zero fibre as well.
Finally the rowwise Euler identity
\[
 \operatorname{per}_4=
 \sum_{j=1}^4d_j\frac{\partial\operatorname{per}_4}{\partial d_j}
\]
shows that every critical point lies on the zero fibre.
\end{proof}

\begin{corollary}\label{sp:permanent-four-exact-count}
For \(q\) of characteristic greater than three, put
\[
 c_q=A(q)+(q-1)^6\#S(\mathbb F_q).
\]
Then
\[
 \#X_a(\mathbb F_q)=q^{15}-q^3c_q\quad(a\ne0),\qquad
 \#X_0(\mathbb F_q)=q^{15}+q^3(q-1)c_q,
\]
and
\[
 \#\mathcal P(\mathbb F_q)=1+q+\cdots+q^{14}+q^3c_q.
\]
\end{corollary}

Hunter, Kwan and Sauermann use the same complementary-minor matrix to
obtain distributional bounds as the matrix size grows
\cite[Section~2]{HKS}. In size four, the rank calculation above gives
the full cofactor class. The next subsections evaluate its K3 term over
finite fields, including characteristics two and three.

% Insert after the exact-count corollary in sequel-permanent-motive.tex.
\subsection{The modular form and the point counts}

The motivic formula reduces the permanent counts to \(\#S(\mathbb F_q)\).
Twenty rational divisor classes contribute \(20q\); the remaining
two-dimensional cohomology is described by a modular form. Let
\[
 f(\tau)=\eta(2\tau)^3\eta(6\tau)^3
       =\sum_{m\geq1}a_m e^{2\pi i m\tau},
\]
the normalized weight-three newform of level twelve and character
\(\chi_{-3}\). Here \(\eta\) is the Dedekind eta function, and
\(\chi_{-3}(p)\) is \(1\) or \(-1\) according as
\(p\equiv1\) or \(2\pmod3\). For a prime \(p>3\), define
integers \(t_{p,r}\) by
\begin{equation}\label{sp:cm-trace-recurrence}
 t_{p,0}=2,\qquad t_{p,1}=a_p,\qquad
 t_{p,r}=a_p t_{p,r-1}-\chi_{-3}(p)p^2t_{p,r-2}\quad(r\geq2).
\end{equation}
Complex multiplication gives the elementary formula
\begin{equation}\label{sp:cm-prime-coefficient}
 a_p=
 \begin{cases}
  2(x^2-3y^2),&p\equiv1\pmod3,\quad p=x^2+3y^2,
                    \quad x,y\in\mathbb Z,\\
  0,&p\equiv2\pmod3.
 \end{cases}
\end{equation}
The signs of \(x,y\) do not affect this value.

\Needspace{15\baselineskip}
\begin{proposition}\label{sp:permanent-four-cm-count}
For every \(p>3\) and \(r\geq1\), with \(q=p^r\),
\begin{equation}\label{sp:k3-cm-count}
 \#S(\mathbb F_q)=1+20q+q^2+t_{p,r}.
\end{equation}
Consequently the quantity \(c_q\) in
Corollary~\ref{sp:permanent-four-exact-count} is explicitly
\begin{equation}\label{sp:cofactor-cm-count}
 \begin{aligned}
 c_q={}&8q^8+32q^7-180q^6+350q^5-379q^4\\
       &\quad+244q^3-88q^2+14q+(q-1)^6t_{p,r}.
 \end{aligned}
\end{equation}
In particular \eqref{sp:cm-trace-recurrence} determines the point counts
of every scalar permanent-four fibre over every finite extension of
\(\mathbb F_p\).
\end{proposition}

\begin{proof}
We first identify the field of definition of the divisor classes. Put
\(Q=e_1e_3-4e_4\). For \(R=J-2I\), where \(J\) is the all-ones
\(4\times4\) matrix, direct
expansion gives
\[
 e_3(Rx)=-\frac83\left(\sum_{i=0}^3x_i^3
                          -\frac14\Bigl(\sum_{i=0}^3x_i\Bigr)^3\right),
 \qquad Q(Rx)=16Q(x).
\]
Thus our Hessian has the rational Sylvester presentation with coefficients
\((1,1,1,1,1/4)\). Its ten pentahedral edges and vertices are defined
over \(\mathbb Q\), as are its four additional nodes and the six lines
joining them. Dardanelli--van Geemen show that twenty strict transforms
and exceptional curves from this configuration form a basis of
\(\operatorname{NS}(S_{\overline{\mathbb Q}})\), with discriminant
\(-12\) \cite[Sections~1.5--1.6 and Proposition~3.2]{DvG}.
Every member of this basis is defined over \(\mathbb Q\). Galois therefore
acts trivially on the N\'eron--Severi group, and the corresponding cycle
classes contribute \(20q\) to the Frobenius trace over \(\mathbb F_q\).

For a K3 surface with Picard rank twenty over \(\mathbb Q\) and
discriminant \(-12\), Sch\"utt identifies the transcendental modular
form uniquely as the weight-three form of level twelve
\cite[Theorem~4, equation~(6) and Remark~21]{SchuttPicard20}.
Its eta-product expression is the displayed \(f\)
\cite[Theorem~1.2 and the following paragraph]{LiLongTu}.
In particular this identifies the rational form, including its twist.
The fourteen-node resolution is smooth and proper over
\(\mathbb Z[1/6]\), as follows from the node calculation and
nondegenerate tangent quadrics above. Thus every \(p>3\) is a good prime.
The two transcendental Frobenius eigenvalues \(\alpha_p,\beta_p\) satisfy
\[
 \alpha_p+\beta_p=a_p,\qquad
 \alpha_p\beta_p=\chi_{-3}(p)p^2.
\]
The power sums satisfy the recurrence because
\[
 \alpha_p^r+\beta_p^r
 = (\alpha_p+\beta_p)(\alpha_p^{r-1}+\beta_p^{r-1})
   -\alpha_p\beta_p(\alpha_p^{r-2}+\beta_p^{r-2}).
\]
Thus \(t_{p,r}=\alpha_p^r+\beta_p^r\), and the trace formula gives
\eqref{sp:k3-cm-count}. Substitution in
\(c_q=A(q)+(q-1)^6\#S(\mathbb F_q)\) gives
\eqref{sp:cofactor-cm-count}.
\end{proof}

For example, \(a_5=0\), \(a_7=2\), \(a_{11}=0\),
\(a_{13}=-22\) and \(a_{19}=26\). At an inert prime
\(p\equiv2\pmod3\), the recurrence gives \(t_{p,r}=0\) for odd
\(r\) and \(t_{p,r}=2q\) for even \(r\).
For general \(p>3\), the extension-field trace is
\(\alpha_p^r+\beta_p^r\); for instance
\(t_{p,2}=a_p^2-2\chi_{-3}(p)p^2\).
The K3 zeta function is consequently
\begin{equation}\label{sp:k3-cm-zeta}
 Z(S/\mathbb F_p,T)=
 \frac{1}{(1-T)(1-pT)^{20}(1-p^2T)
              (1-a_pT+\chi_{-3}(p)p^2T^2)}.
\end{equation}
The motivic identities then determine the zeta functions of
\(\mathcal C\), \(X_a\) and \(\mathcal P\) by the same trace formula.

% Follows sequel-permanent-modularity.tex; no change to the frozen manuscript.
\subsection{Characteristic three and the count over every finite field}

In characteristic three the quartic acquires a fifteenth ordinary double
point. The exceptional curves and six lines account for twenty-one of the
twenty-two dimensions of its second cohomology. A count over \(\mathbb F_3\)
then determines the remaining Frobenius eigenvalue.

\begin{proposition}\label{sp:char3-quartic-count}
Let \(Y_3=\{e_1e_3-4e_4=0\}\subset\mathbb P^3_{\mathbb F_3}\), and let
\(S_3\to Y_3\) be its minimal resolution. For \(q=3^r\),
\begin{align}
 \#S_3(\mathbb F_q)&=1+q^2+21q+(-3)^r,
                  \label{sp:char3-k3-count}\\
 \#Y_3(\mathbb F_q)&=1+q^2+6q+(-3)^r.
                  \label{sp:char3-singular-count}
\end{align}
Over any field \(k\) of characteristic three, the cofactor variety satisfies
\begin{equation}\label{sp:char3-cofactor-motive}
 [\mathcal C]=A(\mathbb L)+(\mathbb L-1)^6([S_3]-\mathbb L),
\end{equation}
where \(S_3\) denotes its base change to \(k\).
\end{proposition}

\begin{proof}
Write \(x_4=-x_0-x_1-x_2-x_3\). Since \(4=1\), the quartic has the
presentation
\[
 Y_3=\left\{\sum_{i=0}^4x_i=0,\quad
             \sum_{i=0}^4\prod_{j\ne i}x_j=0\right\}
       \subset\mathbb P^4_{\mathbb F_3}.
\]
On the four-coordinate torus, the critical-point equations force all
\(z_i^2\) to be equal. The equation
\((\sum z_i)(\sum z_i^{-1})=1\) admits the four old sign patterns
and the additional all-equal pattern; the coordinate-boundary calculation
still gives ten nodes. Thus its fifteen nodes are the ten pentahedral vertices
\(P_{ijk}=\{x_i=x_j=x_k=0\}\), and the five points with one coordinate
\(-1\) and the other four coordinates \(1\). The first fourteen nodes
are those already listed above. At the additional point
\([1:1:1:1]\) in the four-coordinate presentation, put
\(z_i=1+u_i\) for \(i=1,2,3\) and \(z_4=1\). If \(s_j\) are the
elementary symmetric functions in \(u_1,u_2,u_3\), the local equation is
\[
 Q=s_2-s_1s_2+s_1s_3.
\]
Its tangent form \(s_2=u_1u_2+u_1u_3+u_2u_3\) is nondegenerate and
isotropic. The earlier tangent forms remain nondegenerate in
characteristic three. Blowing up the fifteen nodes therefore gives a
smooth projective surface, and all exceptional curves are split copies of
\(\mathbb P^1\). A quartic has trivial dualizing sheaf; resolution of
these rational double points is crepant and preserves
\(H^1(\mathcal O)=0\). Thus this smooth surface is a K3 surface over
\(\mathbb F_3\).

Let \(E_1,\ldots,E_{15}\) be the exceptional curves, and take the strict
transforms of the six lines
\[
 L_{ij}=\{x_i=x_j=0\},\qquad 0\leq i<j\leq3.
\]
Each line passes through three pentahedral vertices. Two selected lines
meet at a vertex precisely when their index pairs share one index, and
their strict transforms are disjoint. Their intersection matrix therefore
has block form
\[
 \begin{pmatrix}-2I_{15}&B\\B^t&-2I_6\end{pmatrix},
 \qquad B^tB=3I_6+A,
\]
where \(A\) is the adjacency matrix of the line graph of \(K_4\), namely
the octahedral graph in Figure~\ref{sp:char3-incidence-figure}. Eliminating
the exceptional-curve block leaves the Schur complement
\[
 -2I_6+\tfrac12 B^tB=\tfrac12(A-I_6),\qquad
 \operatorname{Spec}(A-I_6)=\{3,(-1)^{[3]},(-3)^{[2]}\}.
\]
Here brackets denote eigenvalue multiplicities. All eigenvalues are
nonzero, so the full intersection matrix is nonsingular.
Hence these twenty-one divisor classes
are independent in \(H^2_{\mathrm{\acute et}}(S_{3,\overline{\mathbb F}_3},
\mathbb Q_\ell)\) for \(\ell\ne3\). All are defined over \(\mathbb F_3\),
so Frobenius acts on their span by multiplication by three.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \coordinate (a) at (2.35,3.7);
 \coordinate (b) at (3.95,2.8);
 \coordinate (c) at (3.95,1);
 \coordinate (d) at (2.35,.1);
 \coordinate (e) at (.75,1);
 \coordinate (f) at (.75,2.8);
 \foreach \u/\v in {a/b,b/c,c/d,d/e,e/f,f/a,a/c,b/d,c/e,d/f,e/a,f/b}
   \draw[inkBlue!65,thick] (\u)--(\v);
 \draw[warmRed,very thick] (a)--(b);
 \foreach \u/\lab in {a/01,b/02,c/03,d/23,e/13,f/12}
   \node[draw=inkBlue,fill=paleBlue,rounded corners,inner sep=4pt]
       at (\u) {$L_{\lab}$};
 \node[align=center,text=warmRed,font=\footnotesize] at (2.35,4.35)
       {$L_{01}$ and $L_{02}$ pass through $P_{012}$};
 \node[align=center,font=\footnotesize,text width=4.6cm] at (2.35,-.65)
       {Edges record common vertices\\before resolution.};
 \draw[rounded corners,draw=inkBlue!30,fill=paleBlue]
       (5.2,-1.35) rectangle (14.6,4.6);
 \node[anchor=north west,align=left,text width=8.65cm]
       at (5.5,4.32) {Each of the six lines contains three vertices.\\[5pt]
       $\displaystyle (B^tB)_{ij}=
       \begin{cases}3,&i=j,\\1,&L_i,L_j\text{ joined by an edge},\\0,&\text{otherwise}.
       \end{cases}$\\[9pt]
       $\displaystyle
       \begin{pmatrix}-2I_{15}&B\\B^t&-2I_6\end{pmatrix}
       \quad\rightsquigarrow\quad \frac{A-I_6}{2}$\\[8pt]
       The Schur complement has eigenvalues\\[3pt]
       $\displaystyle \frac32,\quad-\frac12\ (3\text{ times}),
                  \quad-\frac32\ (2\text{ times}).$\\[8pt]
       All $15+6=21$ divisor classes are independent.};
\end{tikzpicture}
\caption{The octahedral graph converts line--vertex incidence into the
intersection calculation on \(S_3\). Its vertices are the six selected
lines, and its edges record common pentahedral vertices. After resolution
the strict transforms are disjoint; the incidence is recorded by their
intersections with the exceptional curves, through the matrix \(B\).
The nonsingular Schur complement leaves just one Frobenius eigenvalue
to determine by point counting.}
\label{sp:char3-incidence-figure}
\end{figure}
\FloatBarrier

The remaining cohomology quotient is one-dimensional, since a K3 surface
has second Betti number twenty-two. To determine its eigenvalue, count
\(Y_3(\mathbb F_3)\) in the five-coordinate presentation. The possible
support sizes are two, three and five, contributing respectively
\(\binom52\), \(\binom53\) and five points. Thus
\[
 \#Y_3(\mathbb F_3)=25,\qquad
 \#S_3(\mathbb F_3)=25+15\cdot3=70.
\]
The trace formula forces the last eigenvalue to be
\(70-1-3^2-21\cdot3=-3\). Taking powers proves
\eqref{sp:char3-k3-count}, and subtracting the fifteen exceptional
contributions proves \eqref{sp:char3-singular-count}.

The cofactor rank calculation also remains valid. At the additional node
the matrix \(H\) is \(I-J\), of rank three, so its rank-two stratum still
consists of the same ten punctured lines. Consequently the expression in
Lemma~\ref{sp:boundary-kernel-classes} holds with \(Y_3\).
Here \([Y_3]=[S_3]-15\mathbb L\); substitution in the support sum gives
\eqref{sp:char3-cofactor-motive}.
\end{proof}

\begin{corollary}\label{sp:all-finite-fields-permanent-count}
The scalar-fibre counts are explicit over every finite field.
For odd \(q=p^r\), formulas
\eqref{sp:cofactor-cm-count} and
Corollary~\ref{sp:permanent-four-exact-count} apply, where
\(t_{3,r}=(-3)^r\) and the other \(t_{p,r}\) are given by
\eqref{sp:cm-trace-recurrence}.
For \(q\) even, put
\[
 G_4(q)=\prod_{j=0}^3(q^4-q^j).
\]
Then
\[
 \#X_0(\mathbb F_q)=q^{16}-G_4(q),\qquad
 \#X_a(\mathbb F_q)=\frac{G_4(q)}{q-1}\quad(a\ne0).
\]
\end{corollary}

\begin{proof}
For \(p=3\), Proposition~\ref{sp:char3-quartic-count} gives
\[
 \#S_3(\mathbb F_q)-q=1+20q+q^2+(-3)^r.
\]
Using this in \eqref{sp:char3-cofactor-motive} gives
\eqref{sp:cofactor-cm-count} with the stated trace.
The last-row expansion works in every characteristic.
For \(p=2\), permanent and determinant coincide, and \(G_4(q)\) is the
number of invertible \(4\times4\) matrices. The determinant map has
equally sized fibres over \(\mathbb F_q^\times\), which proves the formulas.
\end{proof}

The eta product has \(a_3=-3\). Thus the characteristic-three term is also
the power of its degree-one Euler-factor eigenvalue. The resolved special
fibre determines this term by the same geometric trace calculation.

The finite-field formulas also count congruences with unit target. The
reason is that the permanent is smooth at every point with nonzero value.

\begin{corollary}\label{sp:unit-congruence-count}
Let \(R\) be a complete discrete valuation ring with uniformizer \(\pi\)
and residue field \(\mathbb F_q\). For \(a\in(R/\pi^k)^\times\), let
\[
 N_k(a)=\#\{M\in\operatorname{Mat}_4(R/\pi^k):
                         \operatorname{per}_4(M)=a\}.
\]
Then, for every \(k\geq1\),
\[
 N_k(a)=q^{15(k-1)}N_1(\bar a),
 \qquad
 N_1(\bar a)=
 \begin{cases}
 q^{15}-q^3c_q,&q\text{ odd},\\
 G_4(q)/(q-1),&q\text{ even}.
 \end{cases}
\]
The formula holds for every residue characteristic and every ramification
index.
\end{corollary}

\begin{proof}
The row identity
\[
 \operatorname{per}_4(M)=\sum_{j=1}^4
       m_{4j}\frac{\partial\operatorname{per}_4}{\partial m_{4j}}(M)
\]
shows that at a solution with unit value at least one partial derivative
is a unit. For \(r\geq1\), write a lift modulo \(\pi^{r+1}\) as
\(M+\pi^r H\), where \(H\) ranges over
\(\operatorname{Mat}_4(\mathbb F_q)\). The condition on the lift is
\[
 \sum_{i,j}\frac{\partial\operatorname{per}_4}{\partial m_{ij}}(M)
              H_{ij}
       \equiv \frac{a-\operatorname{per}_4(M)}{\pi^r}\pmod\pi.
\]
At least one coefficient is nonzero, so this affine linear equation in
sixteen variables has \(q^{15}\) solutions. Iterating gives
\(N_k(a)=q^{15(k-1)}N_1(\bar a)\).
\end{proof}

\clearpage
\section{Bipartite vertex products and toric Calabi--Yau fibres}
\label{seqgraph:section}

Graph incidence matrices place the size-three permanent calculation in
a larger family. Each vertex gives a monomial in its incident edge
variables. The single relation among these monomials will reduce a
fibre by removing one vertex variable from each side of the graph.

Let $G=(U\sqcup V,E)$ be a connected bipartite graph with at least one
edge. Put $a=|U|$, $b=|V|$, $e=|E|$, and
\[
 \beta=e-a-b+1,\qquad
 F_c(x)=\sum_{v\in U\sqcup V}c_v\prod_{e\ni v}x_e,
 \qquad X_{c,t}=\{F_c=t\}\subseteq\mathbb A^e_k.
\]
Here $k$ is any field. Write $\mathbb L=[\mathbb A^1_k]$ in the
Grothendieck ring $K_0(\operatorname{Var}_k)$. We use rational coefficients
for compactly supported motives. A motive is mixed Tate if it belongs
to the thick triangulated subcategory generated by the Tate motives.

\subsection{The uniform reduction}

\begin{theorem}\label{seqgraph:motivic-reduction}
Assume first that every $c_v$ is nonzero, and define
\[
 \tau=\frac{\prod_{u\in U}c_u}{\prod_{v\in V}c_v}.
\]
If $a=b$, every fibre $X_{c,t}$ has mixed Tate compactly supported
motive, and its class is a polynomial in $\mathbb L$.

Suppose $a\ne b$, set $m=\min(a,b)$ and $d=|a-b|$, and put
\[
 \rho=\begin{cases}(-1)^m/\tau,&b>a,\\(-1)^m\tau,&a>b.\end{cases}
 \qquad
 M_d(\rho,t)=
 \left\{(z_1,\ldots,z_d)\in\mathbb G_m^d:
      \prod z_i=\rho,\quad\sum z_i=t\right\}.
\]
There is an explicitly computable polynomial $P_{G,t}\in\mathbb Z[T]$,
depending on whether $t$ is zero, such that
\begin{equation}\label{seqgraph:class-reduction}
 [X_{c,t}]=P_{G,t}(\mathbb L)
       +\mathbb L^m(\mathbb L-1)^\beta[M_d(\rho,t)].
\end{equation}
In the Verdier quotient
$\operatorname{DM}_{\mathrm{gm}}(k;\mathbb Q)/
 \operatorname{DMT}_{\mathrm{gm}}(k;\mathbb Q)$ there is an isomorphism
\begin{equation}\label{seqgraph:motive-reduction}
 M^c(X_{c,t})\simeq
 \bigoplus_{j=0}^{\beta}
 \left(M^c(M_d(\rho,t))(m+j)[2m+\beta+j]\right)^{
          \oplus\binom\beta j}.
\end{equation}
If at least one coefficient vanishes, every scalar fibre is mixed Tate
and its class is a polynomial in $\mathbb L$.
\end{theorem}

Eliminating $z_d$ identifies the residual variety with
\[
 z_1+\cdots+z_{d-1}+\frac{\rho}{z_1\cdots z_{d-1}}=t.
\]
This is the standard simplex Laurent-polynomial family. After a scalar
base change that normalizes $\rho$, its toric compactification is the
mirror of the Dwork family. This family, its monodromy and its arithmetic
are studied by Rojas-Le\'on and Wan~\cite{RLW}. Thus the graph determines
the remaining dimension through its bipartition sizes, while its cycle
rank determines the split torus factor.

For $d=1$ the residual fibre is a point or the empty set. For $d=2$ it is
the scheme of roots of $z^2-tz+\rho$; over the ground field this may carry
a nontrivial Artin motive. For $d=3$ and $t^3\ne27\rho$, the residual
family is an elliptic curve with three sections removed. These distinctions persist in
\eqref{seqgraph:motive-reduction}.

\subsection{Integral incidence and the coordinate boundary}

Let $M$ be the edge-by-vertex incidence matrix. Multiplying the columns
on one side by $-1$ turns $M$ into the transpose of an oriented incidence
matrix. A spanning tree gives a maximal minor equal to $\pm1$, and
\[
 \ker_{\mathbb Z}M=\mathbb Z(1_U,-1_V).
\]
Consequently the monomial map from the edge torus is a split surjection
onto $\{\prod y_u=\prod y_v\}$, with kernel $\mathbb G_m^\beta$.
Rescaling $y_v$ by $c_v$ gives
\begin{equation}\label{seqgraph:torus-split}
 X_{c,t}\cap\mathbb G_m^E\simeq
 \mathbb G_m^\beta\times Y_{a,b}(\tau,t),\qquad
 Y_{a,b}(\tau,t)=
 \left\{\prod u_i=\tau\prod v_j,\quad\sum u_i+\sum v_j=t\right\}
 \subseteq\mathbb G_m^{a+b}.
\end{equation}
The integral lattice splitting gives this isomorphism over $k$; a
choice of splitting is involved.

To handle the coordinate boundary, fix an edge support $H\subseteq E$.
A vertex monomial survives on its
coordinate torus precisely when its whole star lies in $H$ and its
coefficient is nonzero. Let $S_H$ be this set and $s_H=|S_H|$.
Unless $H=E$ and all coefficients are nonzero, $S_H$ is a proper subset
of the vertices. Its incidence columns are independent: the unique
relation above has every coordinate nonzero. They are also saturated,
since the incidence matrix is totally unimodular. Rows outside $H$
are zero on these columns, so deleting those rows changes neither fact.
It follows that, when $s_H>0$, the fibre on this stratum is
\[
 \mathbb G_m^{|H|-s_H}\times
 \{z_1+\cdots+z_{s_H}=t\}\subseteq
 \mathbb G_m^{|H|-s_H}\times\mathbb G_m^{s_H}.
\]
When $s_H=0$, the whole stratum occurs for $t=0$ and the stratum is empty
for $t\ne0$.

The torus hyperplanes have mixed Tate motives. Successively solving for
the last coordinate proves this by localization, and gives their classes
\begin{equation}\label{seqgraph:hyperplane}
 H_s(t)=
 \begin{cases}
 ((\mathbb L-1)^s+(-1)^s(\mathbb L-1))/\mathbb L,&t=0,\\
 ((\mathbb L-1)^s-(-1)^s)/\mathbb L,&t\ne0.
 \end{cases}
\end{equation}
The numerators are divisible by $\mathbb L$ in $\mathbb Z[\mathbb L]$,
so these are identities in $K_0(\operatorname{Var}_k)$. The coordinate boundary
is therefore mixed Tate. Its polynomial class is
\begin{equation}\label{seqgraph:boundary-polynomial}
 B_{G,t}(\mathbb L)=
 \sum_{\substack{H\subsetneq E\\s_H>0}}
    (\mathbb L-1)^{|H|-s_H}H_{s_H}(t)
 +\mathbf1_{t=0}
    \sum_{\substack{H\subsetneq E\\s_H=0}}(\mathbb L-1)^{|H|}.
\end{equation}
For a proper coefficient support, the same sum including $H=E$ proves
the final assertion of Theorem~\ref{seqgraph:motivic-reduction}.

\subsection{Removing one variable on each side}

The remaining step reduces $Y_{a,b}$ to $Y_{a-1,b-1}$. Keeping the
exceptional locus of the elimination is essential: it is precisely
the smaller fibre that will survive modulo mixed Tate motives.
Assume $a,b\ge1$ and $r=a+b-2\ge1$. On the torus $T=\mathbb G_m^r$
of the remaining variables, set
\[
 A=\prod_{i<a}u_i,\quad B=\prod_{j<b}v_j,\quad
 C=t-\sum_{i<a}u_i-\sum_{j<b}v_j,\quad D=A+\tau B.
\]
The original two equations become
\[
 Au_a=\tau Bv_b,\qquad u_a+v_b=C.
\]
Since $A$ and $B$ are units, the substitution
\begin{equation}\label{seqgraph:pair-map}
             u_a=\tau Bw,\qquad v_b=Aw
\end{equation}
is an isomorphism
\[
        Y_{a,b}(\tau,t)\simeq\{Dw=C\}\subseteq T\times\mathbb G_m.
\]
On $D\ne0$, the unique value is $w=C/D$, which is allowed precisely
when $C\ne0$. On $D=0$, the condition is $C=0$ and $w$ is arbitrary
in $\mathbb G_m$. The intersection
\[
 I=\{D=C=0\}\subseteq T
\]
is $Y_{a-1,b-1}(-\tau,t)$, with the natural interpretation when one side
has become empty. Since $D=0$ is a translate of a split subtorus,
inclusion--exclusion gives
\[
 [Y_{a,b}]=[T]-[D=0]-[C=0]+[I]+(\mathbb L-1)[I].
\]
Thus
\begin{equation}\label{seqgraph:recursion}
 [Y_{a,b}(\tau,t)]
  =(\mathbb L-1)^r-(\mathbb L-1)^{r-1}-H_r(t)
       +\mathbb L[Y_{a-1,b-1}(-\tau,t)].
\end{equation}

To obtain the motive isomorphism, allow $w=0$ and write
$\widetilde Y=\{Dw=C\}\subseteq T\times\mathbb A^1$.
Its closed part over $D=0$ is $I\times\mathbb A^1$, and the complement
is $T\setminus\{D=0\}$. The latter is mixed Tate. Moreover,
$\widetilde Y\setminus Y=\{C=0,w=0\}$ is the torus hyperplane from
\eqref{seqgraph:hyperplane}, hence mixed Tate. The two localization
triangles give
\begin{equation}\label{seqgraph:categorical-step}
                   M^c(Y_{a,b}(\tau,t))\simeq M^c(I)(1)[2]
          \quad\text{modulo mixed Tate motives}.
\end{equation}
Figure~\ref{reader:graph-pair} records both the fibre calculation and
the two localization steps. We use the compact-support localization triangle, valid with
rational coefficients over arbitrary fields; the needed formulation is
recalled in Park--Spink, Proposition~5.1~\cite{ParkSpink}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[font=\bfseries\small,anchor=west,text=inkBlue] at (0,0)
    {Eliminating $u_a$ and $v_b$: the equation $Dw=C$ with $w\ne0$};
 \node at (5.1,-.65) {$C\ne0$};
 \node at (11.1,-.65) {$C=0$};
 \node at (.7,-1.45) {$D\ne0$};
 \node at (.7,-2.65) {$D=0$};
 \draw[mutedGray!55] (1.8,-.95) rectangle (14.1,-3.25);
 \draw[mutedGray!55] (1.8,-2.1)--(14.1,-2.1);
 \draw[mutedGray!55] (8,-.95)--(8,-3.25);
 \fill[paleGreen] (8.02,-3.23) rectangle (14.08,-2.12);
 \node[align=center] at (5,-1.5) {$w=C/D$\\one point};
 \node[align=center,text=mutedGray] at (11.05,-1.5)
    {$w=0$ is excluded\\empty fibre};
 \node[align=center,text=mutedGray] at (5,-2.67)
    {$0=C\ne0$\\empty fibre};
 \node[align=center,text=softGreen] at (11.05,-2.67)
    {$w\in\mathbb G_m$\\base $I=Y_{a-1,b-1}(-\tau,t)$};
 \node[font=\bfseries\small,anchor=west] at (0,-3.85)
    {Allowing $w=0$ makes the surviving fibre an affine line};
 \node (closed) at (2.1,-4.65) {$I\times\mathbb A^1$};
 \node (total) at (7.1,-4.65) {$\widetilde Y=\{Dw=C\}$};
 \node (open) at (12.1,-4.65) {$T\setminus\{D=0\}$};
 \draw[->,inkBlue,thick] (closed)--(total);
 \draw[->,inkBlue,thick] (open)--(total);
 \node[align=center,text=softGreen] at (2.1,-5.4)
    {closed part\\$M^c(I)(1)[2]$};
 \node[align=center,text=mutedGray] at (12.1,-5.4)
    {open part\\mixed Tate};
 \node[align=center,text width=12.7cm] at (7.1,-6.45)
    {Removing $\{w=0,C=0\}$ from $\widetilde Y$ also removes a mixed
     Tate motive. Hence $M^c(Y_{a,b})\simeq M^c(I)(1)[2]$ modulo mixed Tate motives.};
\end{tikzpicture}
\caption{The exceptional locus $D=C=0$ determines the recursion.
For classes, its contribution is $[I]+(\mathbb L-1)[I]=\mathbb L[I]$.
For motives, adjoining the zero section gives an affine-line fibre over
$I$; both the complement and the removed zero section are mixed Tate.
The two localization triangles therefore produce the same Tate twist.}
\label{reader:graph-pair}
\end{figure}

Iteration proves \eqref{seqgraph:class-reduction}; explicitly, for
$a\ne b$ its polynomial term is
\[
 P_{G,t}(\mathbb L)=B_{G,t}(\mathbb L)
  +(\mathbb L-1)^\beta\sum_{j=0}^{m-1}\mathbb L^j
   \bigl((\mathbb L-1)^{a+b-2-2j}
       -(\mathbb L-1)^{a+b-3-2j}-H_{a+b-2-2j}(t)\bigr).
\]
The terminal relation gives the stated $\rho$. Iterating
\eqref{seqgraph:categorical-step} and using
$M^c(\mathbb G_m)\simeq\mathbb Q(1)[2]\oplus\mathbb Q[1]$ proves
\eqref{seqgraph:motive-reduction}. Tensoring by this fixed split-torus
motive preserves mixed Tate motives, so it descends to the Verdier
quotient. This uses only tensoring by the fixed split-torus motive;
it requires no tensor structure on the Verdier quotient.

If $a=b=n$, stop at $Y_{1,1}((-1)^{n-1}\tau,t)$. For its own coefficient
parameter $\tau$, $Y_{1,1}(\tau,t)$ is $\mathbb G_m$ when
$\tau=-1,t=0$, a point when $\tau\ne-1,t\ne0$, and empty otherwise.
Induction using the same two localization triangles proves the balanced
assertion, including the singular coefficient value.

\subsection{Balanced fibres and the permanent of size three}

\begin{corollary}\label{seqgraph:balanced-count}
For $n\ge1$, let
\[
 G_n^0=\frac{(\mathbb L-1)^{2n-1}+1-\mathbb L^n}{\mathbb L},
 \qquad
 G_n^*=\frac{(\mathbb L-1)^{2n}-1+\mathbb L^n}
                    {\mathbb L(\mathbb L-1)}.
\]
These are integer polynomials. For $\tau\ne(-1)^n$,
$[Y_{n,n}(\tau,0)]=G_n^0$ and $[Y_{n,n}(\tau,t)]=G_n^*$ when $t\ne0$.
At $\tau=(-1)^n$ their respective changes are
\[
                    \mathbb L^{n-1}(\mathbb L-1),\qquad
                    -\mathbb L^{n-1}.
\]
The corresponding changes for the full graph fibres are these
expressions multiplied by $(\mathbb L-1)^{e-2n+1}$.
\end{corollary}

\begin{proof}
Substitute \eqref{seqgraph:hyperplane} in
\eqref{seqgraph:recursion} and induct from $Y_{1,1}$. The boundary
polynomial \eqref{seqgraph:boundary-polynomial} is independent of the
nonzero coefficients. This also proves the last assertion.
\end{proof}

For example, over $\mathbb F_q$ the two zero-fibre counts on the universal
torus are
\[
 \frac{(q-1)^{2n-1}+1-q^n}{q},\qquad
 \frac{(q-1)^{2n-1}+1-q^n}{q}+q^{n-1}(q-1).
\]
Thus the whole balanced graph fibre has a polynomial point count over
every finite extension of every finite field.

The six permutation monomials in size three form the vertex products
of $K_{3,3}$: the three even permutations and three odd permutations
form its two sides, while each matrix entry joins the two monomials
containing it. Figure~\ref{reader:permanent-three-graph} gives this
identification explicitly. The permanent has $\tau=1$, while the
determinant has $\tau=-1$. Since $(-1)^3=-1$, the determinant is at the
exceptional coefficient value in odd characteristic. Hence
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[anchor=west,font=\bfseries\small,text=inkBlue] at (0,.6)
    {Permutation monomials as vertices of $K_{3,3}$};
 \foreach \i/\y in {0/0,1/-1.4,2/-2.8}{
    \coordinate (u\i) at (.9,\y);
    \coordinate (v\i) at (5.2,\y);
 }
 \foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
    \draw[mutedGray!45] (u\i)--(v\j);
 }}
 \draw[inkBlue,very thick] (u0)--node[above,pos=.47,fill=white,inner sep=2pt] {$x_{33}$}(v0);
 \draw[inkBlue,very thick] (u0)--node[above,sloped,pos=.34,fill=white,inner sep=1.5pt] {$x_{22}$}(v1);
 \draw[inkBlue,very thick] (u0)--node[below,sloped,pos=.34,fill=white,inner sep=1.5pt] {$x_{11}$}(v2);
 \foreach \i/\a/\b in {0/123/213,1/231/321,2/312/132}{
    \fill[inkBlue] (u\i) circle (2.5pt);
    \fill[warmRed] (v\i) circle (2.5pt);
    \node[anchor=east,text=inkBlue] at ($(u\i)+(-.1,0)$) {$\a$};
    \node[anchor=west,text=warmRed] at ($(v\i)+(.1,0)$) {$\b$};
 }
 \node[align=center] at (10.5,-1.1) {$\begin{array}{c|ccc}
    &213&321&132\\\hline
    123&x_{33}&x_{22}&x_{11}\\
    231&x_{12}&x_{31}&x_{23}\\
    312&x_{21}&x_{13}&x_{32}
    \end{array}$};
 \node[align=center,text width=6.6cm] at (10.5,-2.7)
    {Each entry is the variable shared by its row and column permutations.};
 \node[text=inkBlue] at (2.9,-3.55)
    {$m_{123}=x_{11}x_{22}x_{33}$};
 \node[align=center] at (10.5,-3.55)
    {$\displaystyle\prod_{\sigma\ \mathrm{even}}m_\sigma
       =\prod_{\sigma\ \mathrm{odd}}m_\sigma$};
\end{tikzpicture}
\caption{Permutations are written in one-line notation. Each matrix
entry occurs in one even and one odd permutation monomial, giving the
nine edges. The highlighted star recovers the identity monomial.
The incidence relation is the single product relation used in the
balanced reduction; its split torus kernel has dimension
$9-6+1=4$.}
\label{reader:permanent-three-graph}
\end{figure}

\begin{corollary}\label{seqgraph:permanent-three-motive}
Every scalar fibre of every size-three immanant is mixed Tate over
every field. If $\operatorname{char}k\ne2$, then
\[
 \begin{aligned}
 [\{\per_3=0\}]&=\mathbb L^9-[\operatorname{GL}_3]
                          -\mathbb L^2(\mathbb L-1)^5,\\
 [\{\per_3=t\}]&=[\operatorname{SL}_3]
                          +\mathbb L^2(\mathbb L-1)^4\quad(t\ne0).
 \end{aligned}
\]
Here $[\operatorname{GL}_3]=\mathbb L^3(\mathbb L-1)
(\mathbb L^2-1)(\mathbb L^3-1)$ and
$[\operatorname{SL}_3]=\mathbb L^3(\mathbb L^2-1)(\mathbb L^3-1)$.
\end{corollary}

\begin{proof}
The determinant and permanent have full coefficient support; the
$(2,1)$ character has proper support, also after reduction in any
characteristic. Apply Theorem~\ref{seqgraph:motivic-reduction}. The class
identities follow from Corollary~\ref{seqgraph:balanced-count} with
$n=3,e=9$, and the standard determinant fibre classes.
\end{proof}

\subsection{The elliptic residual family}

The first positive-dimensional residual variety occurs at $d=3$.
Write its equations as $xyz=\rho$ and $x+y+z=t$. The substitutions
\begin{equation}\label{seqgraph:tate-map}
             X=-\frac\rho x,\qquad Y=\frac{\rho z}{x}
\end{equation}
give the Weierstrass curve
\begin{equation}\label{seqgraph:elliptic}
 E_{\rho,t}:\quad Y^2+tXY+\rho Y=X^3.
\end{equation}
Their inverse is
\[
 x=-\frac\rho X,\qquad z=-\frac YX,\qquad
 y=t+\frac{\rho+Y}{X}.
\]
Since $Y(Y+tX+\rho)=X^3$, the locus $X\ne0$ has all three inverse
coordinates nonzero. Thus these maps identify the complete torus fibre
with $E_{\rho,t}\setminus\{O,(0,0),(0,-\rho)\}$, whenever the
projective cubic is smooth. Its discriminant and invariant are
\begin{equation}\label{seqgraph:elliptic-invariants}
 \Delta=\rho^3(t^3-27\rho),\qquad
 j=\frac{t^3(t^3-24\rho)^3}{\rho^3(t^3-27\rho)}.
\end{equation}
The tangent $Y=0$ meets the curve three times at $(0,0)$, so this point
has order three. The cyclic permutation $(x,y,z)\mapsto(y,z,x)$ is
translation by it: on the Weierstrass chart the map is
\[
 (X,Y)\longmapsto
       \left(-\frac{\rho Y}{X^2},-\frac{\rho^2Y}{X^3}\right).
\]
For characteristic different from $2,3$, the invariant functions
$\sigma=xy+yz+zx$ and $\delta=(x-y)(x-z)(y-z)$ give its degree-three
quotient
\[
 \delta^2=t^2\sigma^2-4\sigma^3-4t^3\rho-27\rho^2
                                      +18t\sigma\rho.
\]
Indeed these are the cyclic invariants of the cubic with roots $x,y,z$;
the displayed relation is its discriminant. A smooth projective
completion gives the elliptic three-isogeny.

The one-parameter Tate equation with
$a_1=3(1-\lambda)$ and $a_3=(1-\lambda)^2$ is a pullback of this family.
The substitution
\[
                 t=3(1-\lambda),\qquad\rho=(1-\lambda)^2
\]
identifies the equations, including their marked three-torsion points.
The invariant becomes
$-27(\lambda-1)(9\lambda-1)^3/\lambda$.
This is an equality of Weierstrass families on $\lambda\ne1$.

In particular, when $|a-b|=3$ and $t^3\ne27\rho$, the class in
\eqref{seqgraph:class-reduction} is
\[
 P_{G,t}(\mathbb L)+\mathbb L^m(\mathbb L-1)^\beta([E_{\rho,t}]-3).
\]
Over $\mathbb C$, its off-diagonal Hodge terms are
$-(u+v)(uv)^m(uv-1)^\beta$. They are nonzero, proving that these graph
fibres are not mixed Tate. Over a finite field, the same identity gives
their point counts over every finite extension from the elliptic trace.
It also determines their Hasse--Weil zeta functions, including the
elliptic factors and their Tate twists.

The star with four edges gives a small explicit example. For
\[
          f=x_1x_2x_3x_4+x_1+x_2+x_3+x_4
\]
and $t^3+27\ne0$, solving for $x_4$ gives
\[
 [\{f=t\}]=\mathbb L^3-(\mathbb L-1)^2+
              \mathbb L[M_3(-1,t)]
           =\mathbb L^3-\mathbb L^2-\mathbb L-1
              +\mathbb L[E_{-1,t}].
\]
Indeed the exceptional base locus is
$x_1x_2x_3=-1$, $x_1+x_2+x_3=t$, and the free variable there is $x_4$.
This affine hypersurface has dimension three, and its elliptic
contribution is visible in a single elimination.

On $t\ne0$, scaling the Weierstrass coordinates gives the parameter
$q=\rho/t^3$. The fundamental period of the simplex Laurent family is
the constant term
\[
 \phi(q)=\operatorname{CT}_{x,y}
    \frac1{1-x-y-q/(xy)}
   =\sum_{r\ge0}\frac{(3r)!}{(r!)^3}q^r.
\]
In the expansion, a constant term uses the same number of factors
$x$, $y$ and $q/(xy)$, which gives the displayed multinomial
coefficient. The recurrence of these coefficients gives the
Picard--Fuchs equation
\[
 q(1-27q)\phi''+(1-54q)\phi'-6\phi=0.
\]
Thus its solution regular at $q=0$ and equal to one there is
\[
 \phi(q)=\sum_{r\ge0}\frac{(3r)!}{(r!)^3}q^r
       ={}_2F_1\left(\tfrac13,\tfrac23;1;27q\right).
\]
The rational maps above identify this standard elliptic mirror period
within the graph fibres. Equivalently, the Gauss--Manin equation for
$4X^3+(X+q)^2$ gives the same operator.

\subsection{Nonbipartite graphs and quadratic covers}
\label{seqgraph:nonbipartite-section}

The unsigned incidence lattice gives a different residual variety for a
nonbipartite graph. Its only torsion is of order two, and the resulting
cover of a torus hyperplane is a quotient of a diagonal quadric.

Let $G=(V,E)$ be a finite connected loopless nonbipartite graph, put
$r=|V|$, $e=|E|$ and $\gamma=e-r\geq0$, and retain
\[
 F_c(x)=\sum_{v\in V}c_v\prod_{a\ni v}x_a,
 \qquad X_{c,t}=\{F_c=t\}\subseteq\mathbb A^e_k.
\]
Parallel edges are allowed. An Artin--Tate motive means an object in the
thick triangulated subcategory generated by Tate twists of the motives
of finite separable extensions of $k$. All motives below have rational
coefficients.

\begin{theorem}\label{seqgraph:nonbipartite-motives}
Every scalar fibre $X_{c,t}$ has Artin--Tate compactly supported motive.
It is mixed Tate if $k$ is separably closed, if
$\operatorname{char}k=2$, or if at least one $c_v$ vanishes.

When all $c_v$ are nonzero, set $C=\prod_v c_v$. There is an isomorphism
over $k$
\begin{equation}\label{seqgraph:nonbipartite-split}
 X_{c,t}\cap\mathbb G_m^E\simeq
 \mathbb G_m^{\gamma}\times Z_C(t),\qquad
 Z_C(t)=\left\{(y_1,\ldots,y_r,z)\in\mathbb G_m^{r+1}:
       \prod_i y_i=Cz^2,\quad\sum_i y_i=t\right\}.
\end{equation}
The coordinate boundary has mixed Tate motive and polynomial class in
$K_0(\operatorname{Var}_k)$, given by the same proper-support sum as
\eqref{seqgraph:boundary-polynomial}.
\end{theorem}

\begin{proof}
\readerstep{The coordinate boundary.}
Write $M$ for the edge-by-vertex unsigned incidence matrix. Every
proper subset of its columns is independent and saturated. Indeed, root
a spanning tree at a vertex outside the subset. For each selected
vertex, select the edge leading towards its parent. Ordered by distance
from the root, the resulting square submatrix is triangular with
diagonal entries one. On a coordinate stratum, the entire star of each
surviving vertex lies in the edge support, so all these selected rows
remain available. The torus-hyperplane description and boundary proof
preceding \eqref{seqgraph:boundary-polynomial} therefore apply unchanged.
They also prove the assertion when a coefficient vanishes, by including
the full edge support in the same stratification.

\readerstep{The integral incidence lattice.}
Assume that all coefficients are nonzero. The equations
$u_i+u_j=0$ along edges imply $u=0$ over $\mathbb Q$, because the graph
is connected and contains an odd cycle. Thus $M$ has rank $r$. Every
maximal minor is even: modulo two, the sum of its columns is zero. On
the other hand, an odd cycle can be extended by tree edges to a spanning
unicyclic subgraph. Its incidence determinant is $\pm2$, as follows by
deleting leaves and then expanding around the odd cycle. Consequently
the nonzero Smith invariants of $M$ are
\[
                         1,\ldots,1,2.
\]
If $L=M\mathbb Z^V\subseteq\mathbb Z^E$, then
$2\mathbf1_E=M\mathbf1_V$, whereas $\mathbf1_E\notin L$: the equations
$u_i+u_j=1$ have no integral solution around an odd cycle. It follows
that
\begin{equation}\label{seqgraph:nonbipartite-saturation}
                L^{\mathrm{sat}}=L+\mathbb Z\mathbf1_E.
\end{equation}
The corresponding monomial map is
\[
        y_v=c_v\prod_{a\ni v}x_a,\qquad z=\prod_{a\in E}x_a.
\]
Its image is the split torus $\prod y_v=Cz^2$. Its character lattice is
the saturated lattice in \eqref{seqgraph:nonbipartite-saturation}; the
only relation among the displayed generators is
$\sum_v M_v=2\mathbf1_E$. The inclusion splits integrally, giving a
split kernel $\mathbb G_m^{e-r}$ and proving
\eqref{seqgraph:nonbipartite-split}.

\readerstep{The quadratic cover in characteristic different from two.}
The diagonal quadric
\[
 Q^\circ_{c,t}=\left\{(\xi_1,\ldots,\xi_r)\in\mathbb G_m^r:
                  \sum_i c_i\xi_i^2=t\right\}
\]
maps to $Z_C(t)$ by $y_i=c_i\xi_i^2$ and $z=\prod_i\xi_i$. It is a
finite \'etale quotient by
\[
       H=\{(\epsilon_1,\ldots,\epsilon_r)\in\mu_2^r:
                            \prod_i\epsilon_i=1\}.
\]
Indeed, the invariant Laurent monomials have exponent vectors in
$2\mathbb Z^r+\mathbb Z\mathbf1$, so the invariant ring is generated by
$\xi_i^{\pm2}$ and $(\prod_i\xi_i)^{\pm1}$ with the displayed relation.
The action is free on the torus, and the quotient commutes with imposing
the invariant quadric equation. Rational transfer makes
$M^c(Z_C(t))$ a direct summand of $M^c(Q^\circ_{c,t})$.

Choose a finite separable extension that contains square roots of
$-1$, of every $c_i$, and of $t$ when $t\ne0$. Over this extension,
the projective closures of all coordinate sections of the diagonal
quadric are split quadrics or cones over split quadrics. Their motives
are mixed Tate: split projective quadrics have cellular decompositions,
and cones and affine charts follow by localization. Removing the
coordinate hyperplanes preserves this property, again by localization
and induction on the number of coordinates. Thus $Q^\circ_{c,t}$ becomes
mixed Tate over the extension. Pushing forward and using rational
transfer shows that its motive over $k$ is Artin--Tate. The same holds
for $Z_C(t)$ and then for $X_{c,t}$. If $k$ is separably closed, the
chosen extension is trivial, which gives the stronger mixed Tate claim.

\readerstep{Characteristic two.}
The projection
\[
       Z_C(t)\longrightarrow
       \{(y_1,\ldots,y_r)\in\mathbb G_m^r:\sum_i y_i=t\}
\]
is finite, surjective and radicial, since $z^2=\prod_i y_i/C$. It is
therefore a universal homeomorphism. Rational compactly supported
motives are invariant under this map by
\cite[Theorem~2.1.1 and Remarks~2.1.2, 2.1.10, 2.1.13]{ElmantoKhan}.
The target is a mixed Tate torus hyperplane over $k$. This proves the
characteristic-two assertion and completes the proof.
\end{proof}

\begin{remark}\label{seqgraph:nonbipartite-scope}
The characteristic-two argument is an equality of rational motives; it
does not assert equality of classes under a universal homeomorphism in
the ordinary Grothendieck ring. Over an arbitrary field of
characteristic different from two, the quadratic Artin factors explain
why the natural uniform conclusion is Artin--Tate. Together with
Theorem~\ref{seqgraph:motivic-reduction}, the theorem shows that, over
an algebraically closed field, a connected vertex-product graph can
have a non-mixed-Tate scalar fibre only if it is bipartite with part
sizes $a,b$ satisfying $|a-b|\ge3$ and all its vertex coefficients are
nonzero. For $|a-b|\le2$, the residual fibres are points or finite
schemes, or the balanced case of that theorem applies.
\end{remark}

\subsection{Finite-field counts for nonbipartite graphs}
\label{seqgraph:nonbipartite-count-section}

For a finite field $\mathbb F_q$, let
\[
 h_r(t)=\#\{y\in(\mathbb F_q^*)^r:\sum_i y_i=t\}
 =\begin{cases}
   ((q-1)^r+(-1)^r(q-1))/q,&t=0,\\
   ((q-1)^r-(-1)^r)/q,&t\ne0.
  \end{cases}
\]
The boundary polynomial $B_{G,t}$ is defined by
\eqref{seqgraph:boundary-polynomial}, with the same surviving-star
condition for the present graph.

\begin{corollary}\label{seqgraph:nonbipartite-counts}
Suppose all $c_v\in\mathbb F_q^*$ and put $C=\prod_v c_v$.
If $q$ is odd and $\chi$ is its quadratic character, then
\begin{equation}\label{seqgraph:nonbipartite-count-formula}
 \#X_{c,t}(\mathbb F_q)=B_{G,t}(q)
       +(q-1)^{e-r}\bigl(h_r(t)+\chi(C)j_r(t)\bigr),
\end{equation}
where
\[
 j_r(t)=
 \begin{cases}
  0,&t=0,\ r\text{ odd},\\
  (q-1)\chi(-1)^{r/2}q^{r/2-1},&t=0,\ r\text{ even},\\
  \chi(t)\chi(-1)^{(r-1)/2}q^{(r-1)/2},&t\ne0,\ r\text{ odd},\\
  -\chi(-1)^{r/2}q^{r/2-1},&t\ne0,\ r\text{ even}.
 \end{cases}
\]
If $q$ is even, the count is
\[
          \#X_{c,t}(\mathbb F_q)
             =B_{G,t}(q)+(q-1)^{e-r}h_r(t).
\]
For a proper coefficient support, the whole fibre count is the
torus-hyperplane support sum, with $H=E$ included.
\end{corollary}

\begin{proof}
In odd characteristic, the number of $z\in\mathbb F_q^*$ satisfying
$z^2=\prod_i y_i/C$ is $1+\chi(C)\chi(\prod_i y_i)$. Hence
\[
 \#Z_C(t)=h_r(t)+\chi(C)j_r(t),\qquad
 j_r(t)=\sum_{\substack{y_i\in\mathbb F_q^*\\\sum_i y_i=t}}
                                   \chi\left(\prod_i y_i\right).
\]
Choose a nontrivial additive character $\psi$ and put
$g=\sum_{u\ne0}\chi(u)\psi(u)$. The quadratic Gauss-sum identity gives
$g^2=\chi(-1)q$, while additive orthogonality yields
\[
             j_r(t)=\frac{g^r}{q}
                 \sum_{a\ne0}\chi(a)^r\psi(-at).
\]
For even $r$, the last sum is $q-1$ at zero and $-1$ elsewhere.
For odd $r$, it is zero at zero and $\chi(-t)g$ elsewhere. These are
the four stated cases. In characteristic two, squaring permutes
$\mathbb F_q^*$, so each $y$ has exactly one lift. The torus splitting
and boundary stratification now give the full-fibre formulas.
\end{proof}

% Minimal exponents of bipartite vertex-product polynomials.
\section{Minimal exponents from a bipartite incidence matrix}

Let $G=(U\sqcup V,E)$ be a finite connected simple bipartite graph.
Assume that $|U|=|V|=n\ge2$ and that every edge belongs to a perfect
matching. Such a graph is called \emph{matching covered}. Give each edge $e$
a variable $x_e$, and put
\[
 m_v=\prod_{e\ni v}x_e,\qquad
 F_c=\sum_{v\in U\sqcup V}c_v m_v,
 \qquad c\in\mathbb C^{2n}\setminus\{0\}.
\]
The \emph{coefficient support} is $S=\{v:c_v\ne0\}$. Write
$\nu(G[S])$ for the maximum size of a matching in the induced subgraph
on $S$. Each monomial records the edges incident to one selected vertex.

\begin{theorem}\label{explore:graph-exponent}
The local minimal exponent of $F_c$ at the origin equals its global
minimal exponent. Its value is
\[
 \widetilde\alpha(F_c)=
 \begin{cases}
 |S|-\nu(G[S]),&\varnothing\ne S\subsetneq U\sqcup V,\\[2pt]
 n,&S=U\sqcup V,\quad \Delta(c)\ne0,\\[2pt]
 n-1,&S=U\sqcup V,\quad \Delta(c)=0,
 \end{cases}
 \qquad
 \Delta(c)=\prod_{u\in U}c_u-(-1)^n\prod_{v\in V}c_v.
\]
On the full coefficient torus, $\Delta=0$ is precisely the locus with
a critical point in the variable torus. There the critical locus is
smooth of dimension $|E|-2n+2$, and the transverse singularity is an
ordinary quadratic singularity in $2n-2$ variables.
\end{theorem}

The incidence matrix has one linear relation, which determines
$\Delta$. On proper coefficient supports, the exponent is the minimum
weight of edges covering $S$. We compute this minimum from a maximum matching
and a maximum independent set.

\subsection{The incidence relation and positive weights}
Let $M$ be the $|E|\times 2n$ matrix whose column at $v$ is the exponent
vector of $m_v$. If $Mb=0$, then $b_u+b_v=0$ on each edge $uv$.
Connectedness gives
\begin{equation}\label{explore:incidence-kernel}
 \ker M=\mathbb C\varepsilon,
 \qquad \varepsilon=(\underbrace{1,\ldots,1}_{U},
                     \underbrace{-1,\ldots,-1}_{V}).
\end{equation}
In particular, every proper set of columns is linearly independent.
The integral kernel is $\mathbb Z\varepsilon$, so the monomial map has
toric image closure
\[
 \prod_{u\in U}y_u=\prod_{v\in V}y_v,
 \qquad y_v=m_v(x).
\]
The integer Graver basis is the pair $\{\varepsilon,-\varepsilon\}$.

Average the incidence vectors of all perfect matchings. This gives
rational weights $w_e>0$ satisfying
\[
                  \sum_{e\ni v}w_e=1\quad\text{for every }v.
\]
Thus every $F_c$ is positively weighted homogeneous of degree one.
There are no degree-one vertices: their edge would be forced in every
perfect matching, which would exclude any other edge at the opposite
endpoint, contradicting connectedness and $n\ge2$.
Consequently $F_c$ has multiplicity at least two at the origin.

Clear the denominators of $w$ to obtain a contracting $\mathbb G_m$
action. The germs along each nonzero orbit are isomorphic, and every
orbit contracts to the origin. Lower semicontinuity of minimal exponents
therefore makes the exponent at the origin the global minimum. The
matching-covered hypothesis ensures that this contraction has strictly
positive weights.

\subsection{A Newton calculation with zero weights allowed}
The Newton polyhedron need not meet every coordinate axis. The following
form of the Newton formula allows zero optimizing weights in that case.
A polynomial is Newton nondegenerate if every compact face polynomial
has no critical point on the variable torus.

\begin{lemma}\label{explore:newton-linear-program}
Let $f\in\mathbb C[x_1,\ldots,x_N]$ have multiplicity at least two at
the origin and be Newton nondegenerate. If $\mathcal A$ is its exponent
support, then
\[
 \widetilde\alpha_0(f)=
 L(\mathcal A):=
 \min\left\{\sum_i q_i:q_i\ge0,
                  \ \langle q,a\rangle\ge1\text{ for every }a\in\mathcal A\right\}.
\]
\end{lemma}

\begin{proof}
For arbitrarily large integers $D$, add general nonzero pure powers:
$f_D=f+\sum_i\gamma_i x_i^D$. A face containing no added power retains
a face polynomial of $f$. On each other face the linear system spanned
by the old face polynomial and the added monomials has no base points
on the torus. Bertini and the weighted Euler identity give
nondegeneracy for general $\gamma_i$, simultaneously on all faces.
The new Newton polyhedron is convenient, so $f_D$ has an isolated
singularity at the origin.

The isolated Newton formula identifies its minimal exponent with
\[
 L_D=\min\left\{\sum_iq_i:q_i\ge1/D,
                    \ \langle q,a\rangle\ge1\ (a\in\mathcal A)\right\}.
\]
If $q$ minimizes $L(\mathcal A)$, then $q+(1/D,\ldots,1/D)$ is
feasible for $L_D$. Hence
\[
 L(\mathcal A)\le L_D\le L(\mathcal A)+N/D.
\]
Musta\c{t}\u{a}--Popa's continuity estimate gives
\[
 |\widetilde\alpha_0(f)-\widetilde\alpha_0(f_D)|\le N/D.
\]
Since $\widetilde\alpha_0(f_D)=L_D$, letting $D$ tend to infinity
proves the formula. The two analytic
inputs are the isolated Newton formula recalled in
Kerr--Laza--Saito, Remark~1.4(iv)~\cite{KLS}, and
Musta\c{t}\u{a}--Popa, Proposition~6.6(2)~\cite{MP}.
\end{proof}

\subsection{Proper coefficient support}
For a face with vertex support $S'$, the logarithmic critical equations
are
\[
                    M_{S'}(c_v m_v)_{v\in S'}=0.
\]
When $S$ is proper, every $S'\subseteq S$ has independent columns.
All entries $c_vm_v$ are nonzero on the torus, so there is no critical
point. Lemma~\ref{explore:newton-linear-program} gives
\[
 \widetilde\alpha_0(F_c)
 =\min\left\{\sum_{e\in E}q_e:q_e\ge0,
                  \ \sum_{e\ni v}q_e\ge1\ (v\in S)\right\}.
\]
To compute the minimum, choose a maximum matching $P$ in $G[S]$.
It covers $2\nu(G[S])$ selected vertices with $\nu(G[S])$ edges. Add one
incident edge for each uncovered selected vertex. The resulting edge set
has at most
\[
 \nu(G[S])+(|S|-2\nu(G[S]))=|S|-\nu(G[S])
\]
edges. Giving these edges weight one and all other edges weight zero
proves the upper bound.

For the lower bound, K\H{o}nig's theorem gives an independent set
$A\subseteq S$ with $|A|=|S|-\nu(G[S])$. Since no edge meets two vertices
of $A$, every feasible fractional weight satisfies
\[
 |S|-\nu(G[S])=|A|
 \le\sum_{v\in A}\sum_{e\ni v}q_e
 \le\sum_{e\in E}q_e.
\]
The two bounds agree. Figure~\ref{fig:graph-edge-cover} illustrates both
certificates on a proper support of $K_{3,3}$.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.48\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 vertex/.style={circle,draw=inkBlue,fill=paleBlue,inner sep=3pt,font=\small},
 independent/.style={vertex,draw=softGreen,fill=paleGreen},
 every node/.style={font=\small}]
 \foreach \i in {1,2,3}{
  \coordinate (u\i) at (0,3-\i);
  \coordinate (v\i) at (3.5,3-\i);
 }
 \foreach \i in {1,2,3}{
  \foreach \j in {1,2,3}{
   \draw[mutedGray!30,line width=.55pt] (u\i)--(v\j);
  }
 }
 \draw[inkBlue,line width=1.5pt] (u1)--node[above] {$1$} (v1);
 \draw[inkBlue,line width=1.5pt] (u2)--node[above] {$1$} (v2);
 \draw[warmRed,line width=1.5pt] (u3)--node[below] {$1$} (v3);
 \foreach \i in {1,2,3}{
  \node[independent] at (u\i) {$u_{\i}$};
 }
 \foreach \j in {1,2}{
  \node[vertex] at (v\j) {$v_{\j}$};
 }
 \node[vertex,draw=mutedGray,fill=white,dashed] at (v3) {$v_3$};
 \draw[decorate,decoration={brace,mirror,amplitude=4pt},softGreen]
 (-.6,2.3)--node[left=6pt,align=center] {$A=U$} (-.6,-.3);
 \node[above,align=center] at (1.7,2.65)
 {$S=U\cup\{v_1,v_2\}$};
 \node[below,align=center,text width=6.5cm] at (1.5,-.65)
 {Blue: a maximum matching in $G[S]$.\\
 Red: an edge covering the remaining vertex.\\
 Every grey edge has weight $0$.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.48\linewidth}
\centering\small
\textbf{An integral optimizer}
\[
 (q_{u_i v_j})_{i,j=1}^3=
 \begin{pmatrix}1&0&0\\0&1&0\\0&0&1\end{pmatrix},
 \qquad\sum_{e\in E}q_e=3.
\]
Here $|S|=5$ and $\nu(G[S])=2$, so the upper bound is $5-2=3$.
\medskip

\textbf{A lower bound for every fractional cover}
\[
 3=|A|\le\sum_{u\in A}\sum_{e\ni u}q_e
       =\sum_{e\in E}q_e.
\]
All three vertices of $A$ are selected, and each edge meets $A$ once.
\end{minipage}
\caption{The edge-cover calculation for a proper coefficient support.
The vertex $v_3$ is outside $S$, so it imposes no covering constraint;
edges incident to it may still be used to cover selected vertices.
The maximum matching gives the upper bound, while the green independent
set gives the same lower bound. The six zero edge weights are allowed
in the Newton formula.}
\label{fig:graph-edge-cover}
\end{figure}

For $S=U\sqcup V$, a perfect matching gives an edge cover of weight $n$,
and the independent set $U$ gives the lower bound $n$. Thus the same
program has value $n$ on full support.

\subsection{The discriminant and its transverse quadratic form}
With full support, the only possible torus critical equations are
\[
 c_u m_u=t\quad(u\in U),\qquad
 c_v m_v=-t\quad(v\in V),\qquad t\ne0.
\]
Multiplying the equations on each side shows that they are compatible
if and only if $\Delta(c)=0$. The monomial map onto its image torus is
surjective; its character lattice has the primitive defining relation
$\varepsilon$. Thus the equations are also sufficient. The critical
locus is the inverse image of a one-dimensional subtorus translate,
so it is smooth of the stated dimension. Every critical point lies on
$F_c=0$, since the two sides have the same number of vertices.

If $\Delta(c)\ne0$, the full polynomial and all proper face polynomials
are nondegenerate. The preceding edge-cover calculation then gives
$\widetilde\alpha(F_c)=n$.

Suppose $\Delta(c)=0$. In logarithmic coordinates at a critical point,
the Hessian is
\[
              H=tM\operatorname{diag}(\varepsilon)M^{\mathsf T}.
\]
The image of $M^{\mathsf T}$ is $\varepsilon^\perp$. The radical of the
form $\operatorname{diag}(\varepsilon)$ restricted to this hyperplane
is the line spanned by $\mathbf1$: indeed,
\[
 \operatorname{diag}(\varepsilon)y\in\mathbb C\varepsilon
 \iff y\in\mathbb C\mathbf1,
 \qquad \langle\varepsilon,\mathbf1\rangle=n-n=0.
\]
Hence $\operatorname{rank}H=2n-2$. The analytic Morse--Bott lemma gives
an ordinary quadratic singularity in $2n-2$ transverse variables.
Its minimal exponent is $n-1$, proving the upper bound.

For the lower bound, choose an edge $uv$ in a perfect matching. Removing
its two endpoints leaves a graph with a perfect matching of size $n-1$.
The vector $\mathbf e_u+\mathbf e_v$ is orthogonal to $\varepsilon$,
so there is a rational edge-weight vector $h$ satisfying
\[
 M^{\mathsf T}h=\mathbf e_u+\mathbf e_v.
\]
Choose a rational $C$ large enough that $h+Cw$ is strictly positive. Then
\[
 M^{\mathsf T}(h+Cw)=C\mathbf1+\mathbf e_u+\mathbf e_v.
\]
The monomials $m_u,m_v$ have weight $C+1$, and every other monomial
has weight $C$. Thus the least-weight initial form is
\[
                   F_0=F_c-c_um_u-c_vm_v.
\]
It has proper support and minimal exponent
$(2n-2)-(n-1)=n-1$. The weighted degeneration to $F_0$ identifies every
nonzero fibre with $F_c$. Lower semicontinuity at the origin gives
$\widetilde\alpha_0(F_c)\ge n-1$. This finishes the proof of
Theorem~\ref{explore:graph-exponent}.

\Needspace{11\baselineskip}
\subsection{Consequences and the matrix family}
For $G=K_{n,n}$ write its edge variables as $z_{ij}$. The theorem gives
the minimal exponent of every member of the family
\[
 F_{\alpha,\beta}(Z)=
       \sum_{i=1}^n\alpha_i\prod_jz_{ij}
       +\sum_{j=1}^n\beta_j\prod_i z_{ij}.
\]
If $r$ row coefficients and $s$ column coefficients are nonzero and
$(r,s)\ne(n,n)$, its minimal exponent is $\max(r,s)$.
For full support it is $n$ off
$\prod\alpha_i=(-1)^n\prod\beta_j$ and $n-1$ on that hypersurface.
For $n=3$, the six coefficients vary independently. This includes the
cubic class-function family studied in the companion paper.

More generally, let $w$ be any positive matching weight as above and
let every monomial of $h$ have $w$-degree less than one. Every scalar
fibre $F_c+h-a$ has minimal exponent at least the value in the theorem.
To see this, clear the weight denominators and apply semicontinuity to
\[
 t^d\bigl(F_c(t^{-w}x)+h(t^{-w}x)-a\bigr)
\]
along the section $x=t^wz$ for a point $z$ of the given fibre, using
integer weights with $\deg_wF_c=d$.
In particular these fibres have rational singularities whenever the
displayed value exceeds one. The converse for the unperturbed zero
fibre follows from the criterion $\widetilde\alpha>1$.

\begin{remark}[The matching-covered hypothesis]
The four-vertex path has a perfect matching, but its middle edge belongs
to none. With successive edge variables $a,b,c$, its full-support
vertex polynomial is
\[
 c_1a+c_2ab+c_3bc+c_4c
   =(c_1+c_2b)a+(c_4+c_3b)c,
 \qquad c_1c_2c_3c_4\ne0.
\]
If $c_1c_3\ne c_2c_4$, the two derivatives with respect to $a$ and $c$
never vanish simultaneously, so every scalar fibre is smooth. Thus a
perfect matching alone does not imply the formula of
Theorem~\ref{explore:graph-exponent}. The contraction used in its proof
requires a positive average on every edge.
\end{remark}

\clearpage
\part{Apolar algebras}
\label{reader:part-apolar}
% Apolar matching blocks and their size-four specializations.
\section{Catalecticants of matching polynomials}
Let $k$ be any field, let $X=(x_{ij})$ be an
$n\times n$ matrix of independent variables, and put
\[
 f_a(X)=\sum_{\sigma\in S_n}a_\sigma\prod_{i=1}^n x_{i,\sigma(i)}.
\]
The coefficients are arbitrary. Write $D=k[\partial_{ij}]$ for the ring
of constant-coefficient differential operators. The \emph{apolar algebra}
and its degree-$q$ catalecticant are
\[
 A_f=D/\operatorname{Ann}(f),\qquad
 C_q(f):D_q\longrightarrow k[X]_{n-q},\quad P\longmapsto P(f).
\]
Thus $\dim_k(A_f)_q=\rank C_q(f)$. Every monomial of $f_a$ uses one
variable in each row and each column. This forces the differential matrix
to split according to the rows and columns selected by the derivative.

\begin{proposition}\label{explore:matching-catalecticant}
For $0\le q\le n$, the nonzero part of $C_q(f_a)$ is a direct sum of
$\binom nq^2$ blocks. The block indexed by sets $I,J\subseteq[n]$ of size $q$
has columns indexed by bijections $\alpha:I\to J$, rows indexed by bijections
$\beta:I^c\to J^c$, and entries
\[
 B_{I,J}(\beta,\alpha)=a_{\alpha\sqcup\beta}.
\]
In particular,
\[
 \dim_k(A_{f_a})_q=\sum_{|I|=|J|=q}\operatorname{rank}B_{I,J}.
\]
If $a_\sigma=\varphi(\sigma)$ for a class function $\varphi$ on $S_n$, set
$H=S_q\times S_{n-q}$. For
$\max(0,2q-n)\le r\le q$, choose the permutation $g_r$ which exchanges
$q-r$ elements of $[q]$ with $q-r$ elements of its complement and fixes
the remaining elements. Define
\[
 M_{q,r}(\beta,\alpha)=\varphi\bigl(g_r(\alpha\times\beta)\bigr),
 \qquad \alpha\in S_q,\quad \beta\in S_{n-q}.
\]
Then
\begin{equation}\label{explore:class-catalecticant}
 \dim_k(A_{f_\varphi})_q
 =\binom nq\sum_{r=\max(0,2q-n)}^q
   \binom qr\binom{n-q}{q-r}\operatorname{rank}M_{q,r}.
\end{equation}
\end{proposition}

\begin{proof}
Any differential monomial which repeats a row or a column annihilates $f_a$.
The remaining differential monomials are precisely the partial matchings
$\alpha:I\to J$. Differentiating by such a partial matching leaves
\[
 \sum_{\beta:I^c\to J^c}a_{\alpha\sqcup\beta}
       \prod_{i\in I^c}x_{i,\beta(i)}.
\]
The output has row degrees $\mathbf1_{I^c}$ and column degrees
$\mathbf1_{J^c}$. These multidegrees distinguish the pairs $(I,J)$, so
\[
 \operatorname{im}C_q(f_a)
 =\bigoplus_{|I|=|J|=q}\operatorname{im}B_{I,J}.
\]
Figure~\ref{fig:apolar-matching-block} illustrates one block.

For the class-function assertion, choose permutations $p_I,p_J$ carrying
$[q]$ to $I,J$, respectively. The coefficient of a completed matching is
\[
 \varphi\bigl(p_J(\alpha\times\beta)p_I^{-1}\bigr)
 =\varphi\bigl(p_I^{-1}p_J(\alpha\times\beta)\bigr).
\]
Replacing $p_I$ or $p_J$ by another such choice permutes the rows and columns
of the block. The double coset of $p_I^{-1}p_J$ in $H\backslash S_n/H$ is
determined by $r=|I\cap J|$. There are
$\binom nq\binom qr\binom{n-q}{q-r}$ ordered pairs $(I,J)$ with this
intersection size, which proves~\eqref{explore:class-catalecticant}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.34\linewidth}
\centering
\begin{tikzpicture}[x=.78cm,y=.78cm, every node/.style={font=\small}]
 \fill[paleBlue] (2,2) rectangle (4,4);
 \fill[paleGreen] (0,0) rectangle (2,2);
 \draw[mutedGray!60,step=1] (0,0) grid (4,4);
 \foreach \i in {1,...,4}{
  \node[above] at (\i-.5,4) {$\i$};
  \node[left] at (0,4.5-\i) {$\i$};
 }
 \node[text=inkBlue] at (2.5,3.5) {$x_{13}$};
 \node[text=inkBlue] at (3.5,2.5) {$x_{24}$};
 \node[text=softGreen] at (.5,1.5) {$x_{31}$};
 \node[text=softGreen] at (1.5,.5) {$x_{42}$};
 \node[below,align=center,text width=4.7cm] at (2,-.35)
 {$I=\{1,2\}$, $J=\{3,4\}$\\
 \textcolor{inkBlue}{differentiate on $I\times J$}\\
 \textcolor{softGreen}{retain $I^c\times J^c$}};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.63\linewidth}
\centering
\small
\[
\renewcommand{\arraystretch}{1.5}
\begin{array}{c|cc}
 &\color{inkBlue}\partial_{13}\partial_{24}
 &\color{inkBlue}\partial_{14}\partial_{23}\\\hline
 \color{softGreen}x_{31}x_{42}&a_{(13)(24)}&a_{(1423)}\\
 \color{softGreen}x_{32}x_{41}&a_{(1324)}&a_{(14)(23)}
\end{array}
\]
For a class function, this becomes
\[
 W=\begin{pmatrix}c&e\\e&c\end{pmatrix},
 \qquad c=\varphi(2^2),\quad e=\varphi(4).
\]
The two columns are the two matchings $I\to J$;
the two rows are the complementary matchings.
\end{minipage}
\caption{A block of the second catalecticant in size four. Completing a
blue partial matching with a green one determines a permutation and hence
the corresponding coefficient. Different choices of $(I,J)$ have different
output multidegrees, which is why the blocks contribute their ranks
independently.}
\label{fig:apolar-matching-block}
\end{figure}

\subsection{The size-four class-function family}
Assume characteristic zero for the character specializations in this subsection.
Let $a,b,c,d,e$ be the values of $\varphi$ on cycle types
$1^4,\,2\,1^2,\,2^2,\,3\,1,\,4$, respectively. Applying the proposition
with $n=4$ and $q=2$ gives, up to row and column permutations, the three
matrices
\[
 U=\begin{pmatrix}a&b\\b&c\end{pmatrix},\qquad
 V=\begin{pmatrix}b&d\\d&e\end{pmatrix},\qquad
 W=\begin{pmatrix}c&e\\e&c\end{pmatrix}.
\]
Their multiplicities are $6$, $24$, and $6$. These correspond to
$|I\cap J|=2,1,0$, respectively. For every choice of the five coefficients,
\begin{equation}\label{explore:quartic-catalecticant}
 \dim_k(A_{f_\varphi})_2
 =6\operatorname{rank}U+24\operatorname{rank}V+6\operatorname{rank}W.
\end{equation}
In particular, the maximal possible value is $72$, and it occurs precisely
when
\[
 (ac-b^2)(be-d^2)(c^2-e^2)\ne0.
\]
The same formula applies at the points where one or more blocks lose
rank. Substituting the five irreducible characters gives the following
Hilbert functions.

\begin{corollary}\label{explore:quartic-immanant-apolar}
Writing $h_q=\dim_k(A_{\operatorname{Imm}_\lambda})_q$, the apolar
Hilbert functions of the five size-four immanants are
\[
\begin{array}{c|c|c}
 \lambda&\chi^\lambda(1^4,2\,1^2,2^2,3\,1,4)
       &(h_0,h_1,h_2,h_3,h_4)\\\hline
 (4)&(1,1,1,1,1)&(1,16,36,16,1)\\
 (3,1)&(3,1,-1,0,-1)&(1,16,66,16,1)\\
 (2,2)&(2,0,2,-1,0)&(1,16,72,16,1)\\
 (2,1,1)&(3,-1,-1,0,1)&(1,16,66,16,1)\\
 (1,1,1,1)&(1,-1,1,1,-1)&(1,16,36,16,1).
\end{array}
\]
\end{corollary}

\begin{proof}
Substitution in~\eqref{explore:quartic-catalecticant} gives the middle
dimensions. Every first partial derivative is nonzero: the identity
coefficient covers diagonal entries; transpositions cover off-diagonal
entries for all characters except $(2,2)$, where double transpositions
have coefficient $2$. The sixteen derivatives have distinct row and column
multidegrees, hence are linearly independent. The apolar algebra of a
nonzero quartic is Gorenstein with socle degree four, so its Hilbert function
is symmetric and begins and ends in $1$.
\end{proof}

\subsection{A symmetric border-rank separation}
For a degree-$d$ form $f$ over an algebraically closed field of characteristic
zero, write $\underline{\operatorname{R}}_{\mathrm{sym}}(f)$ for its
symmetric border rank, the least $r$ such that $f$ is a limit of sums of
$r$ $d$th powers of linear forms. Write $\operatorname{R}_{\mathrm{sym}}(f)$
for its Waring rank.

\begin{corollary}\label{explore:quartic-rank-separation}
Over every algebraically closed field of characteristic zero,
\[
 \underline{\operatorname{R}}_{\mathrm{sym}}(\operatorname{Imm}_{(2,2)})\ge72,
 \qquad
 \underline{\operatorname{R}}_{\mathrm{sym}}(\operatorname{Imm}_{(3,1)}),
 \underline{\operatorname{R}}_{\mathrm{sym}}(\operatorname{Imm}_{(2,1,1)})\ge66,
\]
whereas
\[
 \operatorname{R}_{\mathrm{sym}}(\operatorname{per}_4)\le64.
\]
Each of these three non-one-dimensional immanants is consequently outside
the $\mathrm{GL}_{16}$ orbit closure of $\operatorname{per}_4$.
\end{corollary}

\begin{proof}
The order-two catalecticant of a fourth power has rank one. Hence that of
a sum of $r$ fourth powers has rank at most $r$. This rank inequality is
defined by minors and survives limits. The lower bounds therefore follow
from the preceding corollary.

The Glynn and polarization identities give
\[
 \operatorname{per}_4(X)
 =\frac1{2^6\,4!}
 \sum_{\substack{\delta,\epsilon\in\{\pm1\}^4\\
                  \delta_1=\epsilon_1=1}}
 \left(\prod_i\delta_i\right)\left(\prod_j\epsilon_j\right)
 \left(\sum_{i,j}\delta_i\epsilon_jx_{ij}\right)^4.
\]
There are $64$ summands. Expanding the signs first in $\epsilon$ selects
the product of the four column linear forms; expanding in $\delta$ then
selects the permutations. The scalar factors are $2^3\,4!$ and
$2^3$, respectively. This proves the upper bound.

The catalecticant rank of $\operatorname{per}_4$ is $36$, is invariant
under invertible linear changes of its sixteen variables, and cannot
increase on the orbit closure. The three immanants have catalecticant
ranks $66,72,66$, proving the last assertion directly.
\end{proof}

\paragraph{Attribution.}
The permanent upper bound $\operatorname{R}_{\mathrm{sym}}(\per_n)
\le2^{2n-2}$ follows from the classical Glynn and polarization identities;
see Boij--Teitler~\cite[Section~2.4, equation~(3)]{BT}.
The block calculation also applies in arbitrary size. The next section
classifies the quadratic kernels by determining the ranks of its
two-column blocks.

% Uniform quadratic apolar classification.
\section{Quadratic apolar relations of immanants}
\label{seqchar:quadratic-section}
Let $n\ge4$, and let $k$ have characteristic zero or characteristic
$p\ge n-1$. Ordinary irreducible characters of $S_n$ take integer values;
in positive characteristic we reduce those values in $k$. Put
\[
 I_\lambda(X)=\sum_{\sigma\in S_n}\chi^\lambda(\sigma)
                      \prod_{i=1}^n x_{i,\sigma(i)},\qquad
 T=k[y_{ij}:1\le i,j\le n],\qquad
 A_\lambda=T/\operatorname{Ann}(I_\lambda),
\]
where $y_{ij}$ acts as $\partial/\partial x_{ij}$. Write $Q_0\subset T_2$
for the span of all products whose two factors occupy the same row or
column, including the squares. These quadratic operators annihilate
every matching polynomial.

\Needspace{26\baselineskip}
\begin{theorem}\label{seqchar:quadratic-classification}
Put $N=\binom n2$. Then $\dim_k(A_\lambda)_1=n^2$, and
\[
 \dim_k(A_\lambda)_2=
 \begin{cases}
 N^2,&\lambda=(n)\text{ or }(1^n),\\
 N(N+2n-3),&\lambda=(n-1,1)\text{ or }(2,1^{n-2}),\\
 2N^2-N,&\lambda=(t,t-1,\ldots,1),\quad t\ge3,\\
 2N^2,&\text{otherwise}.
 \end{cases}
\]
More precisely, apart from $Q_0$, all quadratic annihilators are as follows:
\begin{enumerate}
\item For $\lambda=(n)$, they are the $2\times2$ minors
$y_{ij}y_{kl}-y_{il}y_{kj}$, with $i\ne k$ and $j\ne l$.
For $\lambda=(1^n)$, replace the minus sign by a plus sign.
\item For $\lambda=(n-1,1)$, retain just these minors for which
$\{i,k\}\cap\{j,l\}=\varnothing$.
For $\lambda=(2,1^{n-2})$, retain the corresponding sums.
\item For a staircase $\lambda=(t,t-1,\ldots,1)$, the additional
annihilators are the monomials $y_{ij}y_{ji}$, $i<j$.
\item Every remaining partition has
$\operatorname{Ann}(I_\lambda)_2=Q_0$.
\end{enumerate}
Each displayed list is a basis modulo $Q_0$.
\end{theorem}

The proof separates the three possible intersection sizes of a two-element
row set and column set. We first find a character value on a derangement
that survives the stated characteristics. This guarantees that the block
with disjoint row and column sets is nonzero.

\subsection{Character values and the disjoint block}

\begin{lemma}\label{seqchar:derangement-value}
For every partition $\lambda\vdash n$ with $n\ge2$, there is a cycle type
$\mu$ having no part equal to one such that
$\chi^\lambda(\mu)\in\{1,-1,2,-2\}$.
\end{lemma}
\begin{proof}
Let $h_1>\cdots>h_d$ be the principal hook lengths. Successive maximal
rim-hook removals are unique, and their character value on
$(h_1,\ldots,h_d)$ is $\pm1$. If $h_d>1$, this is the required type.
Otherwise $d\ge2$. Remove the first $d-2$ principal hooks. The remaining
partition has the form $\eta=(a,2,1^b)$, with $a\ge2$ and $b\ge0$.
The rank-two Giambelli identity is
\[
 s_{(a,2,1^b)}=p_1s_{(a,1^{b+1})}-h_a e_{b+2}.
\]
On a class without fixed points, the first term has character value zero.
The second term is the character induced from the trivial character of
$S_a$ and the sign character of $S_{b+2}$. At cycle type $(a,b+2)$ it has
value $(-1)^{b+1}$ if $a\ne b+2$, and twice that value if $a=b+2$:
an invariant subset of size $a$ must be one of the indicated cycles.
Thus $\chi^\eta(a,b+2)$ is $\pm1$ or $\pm2$.
The two new parts are smaller than the removed principal hooks, so
Murnaghan--Nakayama first removes those hooks uniquely. It follows that
\[
 \mu=(h_1,\ldots,h_{d-2},a,b+2)
\]
has the asserted value and has no fixed point.
\end{proof}

For $r=0,1,2$, let $b_r$ be the rank of a second-catalecticant block
indexed by two-element row and column sets $I,J$ with $|I\cap J|=r$.
The block has two columns. Its rows are the complementary matchings, and
its entries are the character values of the two completed permutations.
Each fixed row set has $\binom{n-2}{2}$ disjoint column sets,
$2(n-2)$ column sets meeting it once, and one equal column set. Hence
\begin{equation}\label{seqchar:rank-sum}
 \dim_k(A_\lambda)_2
 =N\left[\binom{n-2}{2}b_0+2(n-2)b_1+b_2\right].
\end{equation}

\begin{lemma}\label{seqchar:disjoint-block}
The rank $b_0$ is one precisely for
\[
 (n),\quad(n-1,1),\quad(2,1^{n-2}),\quad(1^n).
\]
It is two for every other partition.
\end{lemma}
\begin{proof}
Lemma~\ref{seqchar:derangement-value} gives a nonzero derangement value
in $k$. A derangement on at least four points has two directed edges with
disjoint endpoints, so $b_0>0$.
Take $I=\{1,2\}$ and $J=\{3,4\}$. Conjugation by $(12)$ exchanges
the two columns and permutes the rows. Consequently, if $b_0=1$, both
columns are nonzero and their ratio is $\varepsilon\in\{1,-1\}$.
Tensoring the character with the sign character changes $\varepsilon$
to $-\varepsilon$, because switching two matching edges changes the
sign of a completed permutation. We may therefore assume
$\varepsilon=1$.

Choose one edge in each of two nontrivial cycles. Their four endpoints
are distinct, so exchanging the two final vertices is a switch inside
a disjoint block. The equal-column relation gives
\[
 \chi^\lambda(a,b,\nu)=\chi^\lambda(a+b,\nu),\qquad a,b\ge2.
\]
The switch joins the two cycles and leaves all fixed points unchanged;
see Figure~\ref{fig:apolar-cycle-switch}. Iterating it gives
\[
 \chi^\lambda(\mu)=\chi^\lambda(n)
 \quad\text{for every derangement cycle type }\mu.
\]
A nonhook character vanishes on an $n$-cycle, contradicting
Lemma~\ref{seqchar:derangement-value}.

Write $\lambda=(n-r,1^r)$. The hook character series on cycle type
$(2,n-2)$ is
\[
 \sum_{r=0}^{n-1}\chi^{(n-r,1^r)}(2,n-2)z^r
 =\frac{(1-z^2)(1-(-z)^{n-2})}{1+z}
 =(1-z)(1-(-z)^{n-2}).
\]
The value on an $n$-cycle is $(-1)^r$. For $2\le r\le n-3$,
the displayed coefficient is zero; for $r=n-2,n-1$, it is the negative
of $(-1)^r$. Since $\operatorname{char}k\ne2$, equality on derangements
leaves only $r=0,1$. Restoring the possible sign twist gives the four
partitions in the statement.

Conversely, the standard character is the number of fixed points minus
one. In a block with $I\cap J=\varnothing$, changing the matching
$I\to J$ changes no fixed point, so its two columns agree. Their sign
twist has opposite columns. The trivial and sign characters also give
rank one.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 point/.style={circle,draw=mutedGray,fill=white,inner sep=2.5pt,font=\small},
 selected/.style={->,line width=1.2pt,inkBlue},
 rest/.style={->,line width=.8pt,mutedGray},
 every node/.style={font=\small}]
 \begin{scope}
  \node[point] (a) at (0,1.8) {$i_1$};
  \node[point] (b) at (0,0) {$j_1$};
  \node[point] (c) at (2.4,1.8) {$i_2$};
  \node[point] (d) at (2.4,0) {$j_2$};
  \draw[selected] (a)--(b);
  \draw[selected] (c)--(d);
  \draw[rest] (b) to[bend left=65] node[left] {$\cdots$} (a);
  \draw[rest] (d) to[bend right=65] node[right] {$\cdots$} (c);
  \node[above] at (1.2,2.25) {two cycles, lengths $a,b$};
  \node[below] at (1.2,-.4) {$\sigma$};
 \end{scope}
 \draw[->,thick] (3.7,.9)--node[above,align=center] {exchange\\final vertices} (6,.9);
 \begin{scope}[xshift=7.3cm]
  \node[point] (aa) at (0,1.8) {$i_1$};
  \node[point] (bb) at (0,0) {$j_1$};
  \node[point] (cc) at (2.4,1.8) {$i_2$};
  \node[point] (dd) at (2.4,0) {$j_2$};
  \draw[selected] (aa)--(dd);
  \draw[selected] (cc)--(bb);
  \draw[rest] (bb) to[bend left=65] node[left] {$\cdots$} (aa);
  \draw[rest] (dd) to[bend right=65] node[right] {$\cdots$} (cc);
  \node[above] at (1.2,2.25) {one cycle, length $a+b$};
  \node[below] at (1.2,-.4) {$\sigma'$};
 \end{scope}
 \node[below,align=center] at (4.85,-1)
 {$\{i_1,i_2\}\cap\{j_1,j_2\}=\varnothing$
 \qquad and\qquad $\chi^\lambda(\sigma)=\chi^\lambda(\sigma')$.};
\end{tikzpicture}
\caption{The switch used in Lemma~\ref{seqchar:disjoint-block}. The grey
paths remain fixed, while the two choices of blue edges index the columns
of the same matching block. After a possible sign twist, a rank-one block has equal
columns. The switch therefore preserves the character value and merges
two nontrivial cycles. Repeating it reduces every derangement to an
$n$-cycle.}
\label{fig:apolar-cycle-switch}
\end{figure}

\subsection{Intersecting row and column sets}

\begin{lemma}\label{seqchar:one-intersection-block}
The rank $b_1$ equals two for every partition other than $(n)$ and
$(1^n)$. For those two partitions it equals one.
\end{lemma}
\begin{proof}
Use $I=\{1,2\}$ and $J=\{1,3\}$, with columns
\[
 (1\mapsto1,\ 2\mapsto3),\qquad
 (1\mapsto3,\ 2\mapsto1).
\]
For each $2\le k\le n-1$, completing the first column by the cycle
$(2\,3\,\cdots\,k+1)$ gives the row
\[
 v_k=\bigl(\chi^\lambda(k,1^{n-k}),
           \chi^\lambda(k+1,1^{n-k-1})\bigr).
\]
Suppose first that $\lambda$ is not a hook. Its largest hook length
$h=\lambda_1+\ell(\lambda)-1$ satisfies $3\le h<n$.
There is no removable rim hook of length $h+1$, whereas the removable
rim hook of length $h$ is unique. Thus
\[
 a:=\chi^\lambda(h,1^{n-h})=\pm\dim S^\nu\ne0,
 \qquad \chi^\lambda(h+1,1^{n-h-1})=0,
\]
where $|\nu|=n-h$. The nonvanishing also holds in the stated positive
characteristics, since every prime factor of $\dim S^\nu$ is at most
$n-h<n-1$. The two rows $v_h=(a,0)$ and $v_{h-1}=(*,a)$ are independent.

It remains to consider a hook $(n-r,1^r)$ with $1\le r\le n-2$.
The hook series gives
\[
 v_{n-1}=(0,(-1)^r).
\]
We show that the first column is nonzero. Its vanishing would mean that
$\chi^\lambda$ vanishes on every nonidentity permutation having a fixed
point. In characteristic zero, or when $p\ge n$, its restriction to
$S_{n-1}$ would then be a scalar multiple of the regular character.
The branching rule expresses this restriction as a nonempty sum of
distinct irreducible characters. At least one of the trivial and sign
characters of $S_{n-1}$ is absent: a partition of size $n\ge4$ cannot
cover both $(n-1)$ and $(1^{n-1})$. Its coefficient forces the scalar
multiple to be zero, contradicting the branching rule. Character
orthogonality remains valid over $k$ here because $(n-1)!$ is invertible.

The remaining case is $p=n-1$. The transposition value is
\[
 \chi^{(n-r,1^r)}(2,1^{n-2})
 =\binom{p-1}{r}-\binom{p-1}{r-1}
 \equiv2(-1)^r\pmod p,
\]
which is nonzero. Hence in every case a row has nonzero first entry,
and it is independent of $v_{n-1}$. The one-dimensional characters
have rank one directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{seqchar:quadratic-classification}]
For $I=J=\{1,2\}$, the two differential columns are
$y_{11}y_{22}$ and $y_{12}y_{21}$. Restriction to $S_2\times S_{n-2}$
separates the trivial and sign representations of $S_2$. Thus the columns
are $H+V$ and $H-V$, where Pieri's rule gives
\[
 H=\sum_{\lambda/\nu\text{ a horizontal two-strip}}\chi^\nu,
 \qquad
 V=\sum_{\lambda/\nu\text{ a vertical two-strip}}\chi^\nu.
\]
The characters of $S_{n-2}$ are linearly independent over $k$, since
$(n-2)!$ is invertible. For a partition which is neither a row nor a
column, both sums are nonzero. A removable horizontal or vertical domino
gives a constituent in exactly one of them, so they are independent.
A partition has no removable horizontal or vertical domino if and only if
it is a staircase. Then every removable two-strip has its boxes in distinct
rows and distinct columns, so
\[
 H=V\ne0,\qquad (H+V,H-V)=(2H,0).
\]
The zero column gives the relation $y_{12}y_{21}$. Hence $b_2=1$ for
staircases and the two one-dimensional characters, while $b_2=2$ in
all other cases.

\Needspace{10\baselineskip}
The three block ranks are therefore
\[
\begin{array}{c|ccc}
\lambda&b_0&b_1&b_2\\\hline
(n),(1^n)&1&1&1\\
(n-1,1),(2,1^{n-2})&1&2&2\\
\text{staircase of size at least six}&2&2&1\\
\text{all other shapes}&2&2&2
\end{array}
\]
by Lemmas~\ref{seqchar:disjoint-block} and
\ref{seqchar:one-intersection-block}. Substitution in
\eqref{seqchar:rank-sum} gives the four values of
$\dim(A_\lambda)_2$. Each block has two columns, so the
same rank calculation gives all its kernel relations. The equal or
opposite columns for the four exceptional hook characters give the
stated minors or sums. The zero column for a staircase gives precisely
the reverse-pair monomials. The row and column multidegrees of distinct
blocks are distinct, so no relations join different blocks.

It remains to prove the degree-one assertion. The
nonzero derangement value in Lemma~\ref{seqchar:derangement-value},
together with simultaneous relabelling, covers every off-diagonal
variable. For a nonhook partition, the maximal-hook value used above
has a fixed point and covers every diagonal variable. For a nontrivial
hook, the nonzero first column in the preceding proof provides such a
value; the one-dimensional characters use the identity coefficient.
The first partials have distinct row and column multidegrees and are
therefore independent. This proves $\dim(A_\lambda)_1=n^2$.
\end{proof}

\subsection{Quadratic generation and orbit closures}

\begin{corollary}\label{seqchar:nonquadratic}
Under the same hypotheses, the apolar algebra of every immanant with
$\lambda\notin\{(n),(1^n)\}$ has a minimal defining relation of degree
at least three. In particular it is not Koszul.
\end{corollary}
\begin{proof}
Let $J$ be the ideal generated by
$\operatorname{Ann}(I_\lambda)_2$. We exhibit two linearly independent
degree-$n$ matching polynomials annihilated by $J$. If the quadratic
annihilator is just $Q_0$, any two permutation monomials suffice. For a
staircase, the identity monomial and an $n$-cycle monomial are both
annihilated by $Q_0$ and by all $y_{ij}y_{ji}$.
For the standard character, both $I_{(n-1,1)}$ and the permanent are
annihilated by the listed disjoint minors; they are independent because
the identity and transposition character values differ by two.
For the sign-standard character, use its immanant and the determinant.

Coefficient extraction pairs distinct permutation monomials perfectly
with their matching differential monomials, in every characteristic.
The two polynomials therefore give independent linear functionals on
$(T/J)_n$, so this space has dimension at least two. On the other hand,
$(A_\lambda)_n$ has dimension one. Hence $J$ is strictly smaller than
$\operatorname{Ann}(I_\lambda)$. There are no linear annihilators by the
theorem, so a minimal relation has degree at least three. A Koszul
standard graded algebra has all minimal relations in degree two,
because its $\operatorname{Tor}_2^A(k,k)$ is concentrated in internal
degree two. The apolar algebra is therefore not Koszul.
\end{proof}

\begin{remark}\label{seqchar:koszul-classification}
The determinant and permanent provide the Koszul cases. Their familiar
quadratic annihilators, established by Shafiei~\cite[Theorems~2.12--2.13]{Shafiei},
also admit a direct Gr\"obner argument. Order the variables by increasing
row and decreasing column, and use lexicographic order. The leading
term of each displayed minor or sum is its crossing matching.
Together with $Q_0$, these leading monomials leave exactly one standard
monomial for each pair of equally sized row and column sets, namely the
increasing matching. In degree $q$ there are $\binom nq^2$ such monomials,
which equals the determinant or permanent catalecticant rank.
The quadratic operators consequently form a Gr\"obner basis for the
whole apolar ideal. A quadratic Gr\"obner basis implies Koszulness.
Thus under the characteristic hypotheses of the theorem, the Koszul
immanant apolar algebras are exactly the determinant and permanent cases.
This argument for those two cases works over every field.
\end{remark}

\begin{remark}\label{seqchar:cubic-nonkoszul}
The nonquadratic conclusion also holds for the remaining size-three
partition $(2,1)$ over every field. Its polynomial is
\[
 2x_{11}x_{22}x_{33}-x_{12}x_{23}x_{31}-x_{13}x_{21}x_{32},
\]
a sum of three products on disjoint sets of variables, or two such
products in characteristic two. After removing the variables absent in
characteristic two, every quadratic annihilator kills each surviving
product separately. Their span has dimension at least two, whereas the
top apolar quotient has dimension one. Hence a cubic minimal relation
is necessary. In particular, in characteristic zero every immanant
associated with a character of dimension greater than one has a
non-Koszul apolar algebra, in every matrix size.
\end{remark}

\begin{corollary}\label{seqchar:exact-orbit-obstruction}
Over an algebraically closed field of characteristic zero or
$p\ge n-1$, every irreducible-character immanant of size $n\ge4$ other
than the determinant and permanent is outside both of their
$\mathrm{GL}_{n^2}$ orbit closures in the space of degree-$n$ forms.
\end{corollary}
\begin{proof}
The rank in the theorem is strictly greater than $N^2$ in every
listed non-one-dimensional case. Catalecticant rank is invariant under
invertible linear changes and cannot increase on a Zariski orbit
closure, since its upper bounds are defined by minors.
\end{proof}

\begin{remark}\label{seqchar:small-prime-boundary}
For $n=5$, the hook $(3,1,1)$ has character values $6,-2,1$ on
$1^5,2^2 1,5$, respectively, and zero on all other classes.
The disjoint and one-intersection blocks contain, respectively, the rows
\[
 \begin{pmatrix}-2&0\\0&-2\end{pmatrix},\qquad
 \begin{pmatrix}-2&0\\0&1\end{pmatrix}.
\]
Both have rank two in characteristic three. For the equal-set block,
Pieri's rule gives
\[
 H=\chi^{(2,1)}+\chi^{(1^3)},\qquad
 V=\chi^{(3)}+\chi^{(2,1)}.
\]
Modulo three, $H+V=0$ and $H-V\ne0$. Hence
\[
 (b_0,b_1,b_2)=(2,2,1),\qquad
 \dim(A_{(3,1,1)})_2=10(3\cdot2+6\cdot2+1)=190.
\]
Its characteristic-zero value is $200$. Thus lowering the characteristic
bound by one would change both the rank formula and the quadratic
annihilator.
\end{remark}

% The fixed-point coefficient family and its apolar base change.
\section{Apolar Hilbert functions and base change}
\label{seqchar:standard-section}
For $\sigma\in S_n$, let $\operatorname{fix}(\sigma)$ be its number of
fixed points. Consider the two-parameter family
\[
 F_{a,b}(X)=\sum_{\sigma\in S_n}
       \bigl(a+b\operatorname{fix}(\sigma)\bigr)
       \prod_i x_{i,\sigma(i)}.
\]
Its points $(a,b)=(1,0)$ and $(-1,1)$ give the permanent and the standard
immanant. On the chart $b\ne0$, scalar multiplication reduces the family
to $F_t:=F_{t,1}$, with $t=a/b$. The point $t=0$ is the immanant of the
natural permutation character:
\[
 F_0=\sum_{i=1}^n x_{ii}\operatorname{per}(X_{\widehat i,\widehat i}).
\]
The permanent is the point $[a:b]=[1:0]$ of the projective coefficient line.

\begin{lemma}\label{seqchar:sign-twist-hilbert}
Over every field, an irreducible-character immanant and the immanant of
the conjugate partition have the same apolar Hilbert function.
\end{lemma}
\begin{proof}
The identity $\chi^{\lambda'}(\sigma)=\operatorname{sgn}(\sigma)
\chi^\lambda(\sigma)$ multiplies each matching block by a sign on each
row and a sign on each column. Indeed, for fixed row and column sets,
the sign of a completed permutation is a constant shuffle sign times
the signs of its two partial matchings. These diagonal changes preserve
every block rank in every characteristic.
\end{proof}

\subsection{Hilbert functions from fixed-point counts}

\begin{theorem}\label{seqchar:standard-hilbert}
Let $n\ge4$, and let $k$ be any field. The standard and sign-standard
immanants have the same apolar Hilbert function $(h_0,\ldots,h_n)$.
Its outer values are
\[
 h_0=h_n=1,\qquad h_1=h_{n-1}=n^2.
\]
For $2\le q\le n-2$, put $k_q=\min(q,n-q)$. Then
\[
 h_q=2\binom n{k_q}^{\!2}
       -\binom n{k_q}\binom{n-k_q}{k_q}
       -\epsilon_q\binom n2,
 \qquad
 \epsilon_q=
 \begin{cases}
 1,&\operatorname{char}k=2\text{ and }k_q=2,\\
 0,&\text{otherwise}.
 \end{cases}
\]
For $F_{a,b}$ with $(a,b)\ne(0,0)$, the Hilbert functions are as follows. If $b=0$, the Hilbert function is $\binom nq^2$. If $b\ne0$
and $a\ne0$, it is the displayed standard-immanant function. If
$b\ne0$ and $a=0$, only the middle degree can differ: when $n$ is even,
subtract $\binom n{n/2}$ in degree $n/2$, except that for $n=4$ in
characteristic two one subtracts $2\binom42=12$. For odd $n$ there is
no additional change.
\end{theorem}

\begin{proof}
Fix row and column sets $I,J$ of size $q$, and put
\[
 r=|I\cap J|,\qquad s=|I^c\cap J^c|=n-2q+r.
\]
For a partial matching $\alpha:I\to J$, let $u_\alpha$ be its number
of fixed points; define $v_\beta$ similarly for $\beta:I^c\to J^c$.
The block of the $q$th catalecticant of $F_t$ is
\begin{equation}\label{seqchar:fixed-point-block}
 B_{I,J}(\beta,\alpha)=t+u_\alpha+v_\beta.
\end{equation}
It is a sum of two matrices of rank at most one:
\[
 B_{I,J}=\mathbf1\,(t+u_\alpha)_\alpha
                +(v_\beta)_\beta\,\mathbf1^{\mathsf T}.
\]
The rank depends on whether each fixed-point function varies among its
partial matchings.

For two sets of common size $d\ge2$ with intersection of size $e$, the
fixed-point function on their bijections is constant zero if $e=0$.
When $d=e=2$, its values are zero and two. In every other case with
$e>0$, both zero and one occur. To see this, arrange the common elements
first in the two ordered sets. A cyclic matching has no fixed point.
After fixing one common element, cyclically match the remaining elements;
if the sets coincide, their remaining size is at least two. This gives
exactly one fixed point. When the remaining size is one, the noncommon
entries are necessarily distinct.

Thus, in odd characteristic, each of the two functions in
\eqref{seqchar:fixed-point-block} varies exactly when its intersection
is nonempty. In characteristic two there is the single extra constant
case $d=e=2$. For two rows and two columns, elementary operations give
\[
 \begin{pmatrix}
 t+u_0+v_0&t+u_1+v_0\\
 t+u_0+v_1&t+u_1+v_1
 \end{pmatrix}
 \ \sim\
 \begin{pmatrix}
 t+u_0+v_0&u_1-u_0\\
 v_1-v_0&0
 \end{pmatrix}.
\]
Its determinant is $-(u_1-u_0)(v_1-v_0)$. The three possibilities are
\[
\begin{array}{c|c}
\text{fixed-point functions}&\rank B_{I,J}\\\hline
\text{both vary}&2\\
\text{one varies}&1\\
\text{both are zero}&1\text{ if }t\ne0,\quad0\text{ if }t=0.
\end{array}
\]

Assume first $q\le n/2$, so $k_q=q$. Outside characteristic two, the
rank-one blocks for $t\ne0$ are exactly those with $I\cap J=\varnothing$.
There are $\binom nq\binom{n-q}q$ of them among $\binom nq^2$ blocks.
All the others have rank two. In characteristic two, there is one
additional rank-one block for each $I=J$ when $q=2$, giving the extra
subtraction $\binom n2$. Both fixed-point functions are constant only
when $q=n/2$ and $I\cap J=\varnothing$, with the further possibility
$q=2$, $I=J$ in characteristic two when $n=4$. These are exactly the
additional drops at $t=0$.

The apolar pairing of a nonzero multiaffine form is perfect in complementary
degrees over every field: a nonzero differential output has a squarefree
monomial whose complementary derivative extracts its nonzero coefficient.
Thus $h_q=h_{n-q}$ determines the remaining interior degrees.
For $q=1$, every block has rank one. A diagonal partial derivative has
completions with differing fixed-point counts on $S_{n-1}$, since
$n-1\ge3$; an off-diagonal partial has completions with zero and one
fixed points. Hence no first partial vanishes for any $t$. Their distinct
row and column multidegrees give $h_1=n^2$. The outer values and the
case $b=0$ follow directly. The sign-standard case follows from
Lemma~\ref{seqchar:sign-twist-hilbert}.
\end{proof}

\begin{remark}\label{seqchar:standard-length}
In characteristic different from two, let
\[
 T_n=[z^0](z+1+z^{-1})^n
     =\sum_{j=0}^{\lfloor n/2\rfloor}\binom nj\binom{n-j}j
\]
be the central trinomial coefficient. Summing the theorem gives
\[
 \dim_k A_{(n-1,1)}
 =2\binom{2n}n-2T_n-2n
      +\begin{cases}\binom n{n/2},&n\text{ even},\\0,&n\text{ odd}.
        \end{cases}
\]
For example, the size-six Hilbert function is
$(1,36,360,780,360,36,1)$, of total dimension $1574$.
\end{remark}

\subsection{The obstruction to base change}
The exceptional coefficient is visible before selecting a parameter
value. Let
\[
 R=k[t],\qquad
 \mathcal A=R[y_{ij}]/\operatorname{Ann}_R(F_t).
\]
Here the coefficient parameter is central and the differential operators
act only on the matrix variables. For an $R$-algebra $B$, there is a
natural surjection
\[
 \theta_B:\mathcal A\otimes_R B\longrightarrow
 B[y_{ij}]/\operatorname{Ann}_B(F_t).
\]
The source first forms the relative apolar algebra and then changes
coefficients. The target takes the annihilator after changing coefficients.
A differential operator can acquire a new annihilating relation on the
special fibre, and $\ker\theta_B$ measures those new relations.

\begin{theorem}\label{seqchar:apolar-basechange}
The algebra $\mathcal A$ is finite and free as an $R$-module.
If $n$ is odd, $\theta_B$ is an isomorphism for every $R$-algebra $B$.
If $n$ is even, put $q=n/2$ and
\[
 d=\begin{cases}
 12,&n=4\text{ and }\operatorname{char}k=2,\\
 \binom nq,&\text{otherwise}.
 \end{cases}
\]
Then $\ker\theta_B$ is concentrated in degree $q$, where it is
isomorphic as a $B$-module to
\[
 \{b\in B:tb=0\}^{\oplus d}.
\]
In particular the special fibre at $t=0$ fits into
\[
 0\longrightarrow k^{\oplus d}(-q)
 \longrightarrow\mathcal A/(t)
 \longrightarrow A_{F_0}\longrightarrow0.
\]
Its kernel is contained in the socle and has square zero. The socle of
$\mathcal A/(t)$ has dimension $d+1$, with $d$ dimensions in degree $q$
and one in degree $n$.
\end{theorem}

\begin{proof}
Each graded piece of $\mathcal A$ is the image of a finite differential
matrix over the principal ideal domain $R$, so it is finite free. There
are no pieces above degree $n$.

The row and column operations used above work over $R$. They give the
nonzero Smith factors
\[
\begin{array}{c|c}
\text{fixed-point functions}&\text{nonzero Smith factors}\\\hline
\text{both vary}&1,1\\
\text{one varies}&1\\
\text{both are zero}&t.
\end{array}
\]
Indeed, a nonzero difference can be chosen to be $1$, or $2$ when $2$
is invertible. If only one function varies, two entries differ by a unit,
so their ideal is $R$. In degrees $0,1,n-1,n$, the coefficient lists
also contain two entries differing by a unit. Their nonzero Smith factors
are therefore units as well.

For odd $n$, all nonzero Smith factors are units. For even $n$, the $d$
blocks identified in Theorem~\ref{seqchar:standard-hilbert} contribute
one factor $t$ each, all in degree $q$; every other nonzero factor is a unit.

To see what a factor $t$ does, write $M_j=\operatorname{im}C_j(F_t)$
and let $E_j$ be the free module of polynomial outputs. Tensoring
$0\to M_j\to E_j\to\operatorname{coker}C_j\to0$ with $B$ gives
\[
 \ker(M_j\otimes_R B\longrightarrow E_j\otimes_R B)
 \simeq\operatorname{Tor}_1^R(\operatorname{coker}C_j,B).
\]
A zero Smith factor contributes a free summand to the cokernel and a
unit contributes zero. A factor $t$ contributes
\[
 \operatorname{Tor}_1^R(R/(t),B)
 =\ker(t:B\longrightarrow B)
 =\operatorname{Ann}_B(t).
\]
Since $\mathcal A_j\simeq M_j$, these are precisely the degree-$j$
kernels of $\theta_B$. Figure~\ref{fig:apolar-flat-specialization}
shows the comparison in size four.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.46\linewidth}
\centering\small
\textbf{One Smith factor $t$}
\medskip

\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 arrow/.style={->,thick,inkBlue}]
 \node (M) at (0,1.4) {$tR$};
 \node (E) at (3.1,1.4) {$R$};
 \node (Mk) at (0,0) {$tR/t^2R\simeq k$};
 \node (Ek) at (3.1,0) {$k$};
 \draw[arrow] (M)--node[above] {inclusion} (E);
 \draw[arrow] (M)--node[left] {$\otimes_R k$} (Mk);
 \draw[arrow] (E)--node[right] {$\otimes_R k$} (Ek);
 \draw[->,thick,warmRed] (Mk)--node[above] {$0$} (Ek);
 \node[below,align=center,text width=6cm] at (1.5,-.6)
 {The class of $t$ survives in $tR/t^2R$;\\
 its image in $R/(t)$ is zero.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.5\linewidth}
\centering\small
\textbf{The size-four apolar algebra}
\medskip

\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 box/.style={draw=inkBlue,fill=paleBlue,rounded corners=2pt,
 text width=6.6cm,inner sep=6pt,align=center}]
 \node[box] (A) at (0,1.2)
 {$\mathcal A/(t)$: the flat limit\\
 Hilbert function $(1,16,\textcolor{warmRed}{66},16,1)$};
 \node[box,fill=paleGreen,draw=softGreen] (B) at (0,-1.2)
 {$A_{F_0}$: apolar algebra after specialization\\
 Hilbert function $(1,16,\textcolor{softGreen}{60},16,1)$};
 \draw[->,thick,inkBlue] (A)--node[right,align=left]
 {$\theta_k$\\$\ker\theta_k=k^6(-2)$} (B);
\end{tikzpicture}
\end{minipage}
\caption{Apolar formation under specialization, with $R=k[t]$ and
$k=R/(t)$. The left square explains the contribution of a Smith factor
$t$ to the comparison kernel. In size four, over a field of characteristic
different from two, six such factors add six degree-two socle classes to
the flat limit. Its quotient by those classes is the Gorenstein apolar
algebra of $F_0$.}
\label{fig:apolar-flat-specialization}
\end{figure}

For $B=k=R/(t)$, the kernel is an ideal supported only in degree $q$.
Every element of positive degree therefore annihilates it. The quotient
$A_{F_0}$ is Gorenstein of socle degree $n$ by the multiaffine apolar
pairing. Any socle element of $\mathcal A/(t)$ in lower degree must map
to zero in that quotient, and hence must lie in the displayed kernel.
The one-dimensional degree-$n$ piece is already in the socle. This
proves the final assertion.
\end{proof}

\begin{remark}\label{seqchar:explicit-socle}
Except for the additional characteristic-two blocks in size four, the
extra socle classes are indexed by subsets $I\subset[n]$ of size $n/2$.
Choose any matching $I\to I^c$ and take the class of its differential
monomial. Its relative derivative is $t$ times the complementary
permanent, so its class is nonzero in the flat family but vanishes upon
recomputing the apolar algebra at $t=0$. The column relations identify
all choices of matching for that fixed pair of row and column sets.
In size four and characteristic different from two, the surviving
$72\times72$ catalecticant has Smith factors
\[
 1^{60},\qquad t^6,\qquad 0^6.
\]
The six factors $t$ correspond to the six subsets $I\subset[4]$ of size
two. They explain the middle-degree drop from $66$ to $60$ at $t=0$.
\end{remark}

\clearpage
\addtocontents{toc}{\protect\newpage}
\part{Generalized jets and normalization}
\label{reader:part-sources}
% Research continuation. The frozen immanant manuscript is unchanged.
% This module uses standard amsmath/amssymb and theorem environments.
\section{Several tangent directions and the normality threshold}
\label{exploregeom:section}

For a field $k$ and an integer $r\geq1$, put
\[
 A_r=k[\epsilon_1,\ldots,\epsilon_r]/(\epsilon_1,\ldots,\epsilon_r)^2.
\]
The maximal ideal of $A_r$ has square zero: every product
$\epsilon_i\epsilon_j$ vanishes. Thus an $A_r$-valued point of an affine
scheme $X$ consists of a base point together with $r$ tangent vectors at
that point. We write
\[
 T_r(X)=J_{A_r}(X)
       =\underbrace{T(X)\times_X\cdots\times_X T(X)}_{r\text{ factors}},
 \qquad \pi:T_r(X)\longrightarrow X.
\]
The fibres of $\pi$ grow where the tangent space of $X$ grows. The first
result compares this increase with the codimension of the singular locus.
For integral $X$, the closure of $\pi^{-1}(X_{\rm sm})$ is called the
principal component.

We make geometric component and singularity calculations after algebraic
closure. A geometric property holds after every field extension. In
particular, ``not geometrically reduced'' means that nonreducedness occurs
after algebraic closure; over an imperfect ground field it need not occur
before that extension.

\subsection{The singular-codimension threshold}

\begin{theorem}\label{exploregeom:threshold}
Let $X=\{f=0\}\subseteq\mathbb A^N_k$ be a geometrically integral,
singular hypersurface, and set $d=N-1$. Over an algebraic closure let
$S_i$ be the irreducible components of $\operatorname{Sing}X$, with
\[
 c_i=\operatorname{codim}_X S_i,\qquad c=\min_i c_i,
 \qquad E=(r+1)d.
\]
The irreducible components of $T_r(X)$ are its principal component,
of dimension $E$, and
\[
 D_i=S_i\times\mathbb A^{rN}\quad\text{for exactly those }i
 \text{ with }c_i\leq r.
\]
The latter has dimension $E+r-c_i$. In particular:
\begin{enumerate}
\item If $r<c$, then $T_r(X)$ is a geometrically integral complete
intersection. It is geometrically normal if and only if $r\leq c-2$.
\item If $r=c$, then $T_r(X)$ is an equidimensional, reducible complete
intersection. Every component $D_i$ with $c_i=c$ is generically
nonreduced after algebraic closure.
\item If $r>c$, then $T_r(X)$ is not equidimensional.
\item For every $r\geq c$, the scheme $T_r(X)$ is not geometrically
reduced.
\end{enumerate}
If $X$ is smooth, every $T_r(X)$ is smooth.
\end{theorem}

\begin{proof}
Writing the universal point as $x+\sum_i\epsilon_i v_i$ gives the
equations
\begin{equation}\label{exploregeom:tangent-equations}
 f(x)=0,\qquad
 \sum_{j=1}^N f_{x_j}(x)v_{ij}=0\quad(1\leq i\leq r).
\end{equation}
Over $X_{\rm sm}$ these define a vector bundle of rank $rd$, so this
open is integral of dimension $E$. At a singular point each tangent vector
gains one coordinate, because its one linear equation vanishes. Hence
\[
 \dim\pi^{-1}(X_{\rm sm})=E,\qquad
 \dim D_i=(d-c_i)+rN=E+r-c_i.
\]
Every component of a scheme cut out by $r+1$ equations in
$\mathbb A^{(r+1)N}$ has dimension at least $E$. Hence $D_i$ cannot be
a component when $c_i>r$. When $c_i\leq r$, its dimension is at least
$E$, so it cannot be contained in the principal component, which meets
$X_{\rm sm}$. It cannot be contained in another cylinder either.
This proves the component list.

If $r<c$, the equations have height $r+1$ and form a regular sequence.
The resulting Cohen--Macaulay scheme is irreducible and generically
smooth, hence reduced. The same dimension calculation gives a complete
intersection when $r=c$. In the range $r<c$, the nonsmooth locus is
exactly the inverse image of $\operatorname{Sing}X$: at a singular base
point the first Jacobian row in~\eqref{exploregeom:tangent-equations}
is zero, so the rank is smaller than the codimension $r+1$. Its
codimension is $c-r$. Serre's criterion proves the normality assertion.
When $r=c$, this rank deficiency occurs at the generic point of each
$D_i$ with $c_i=c$. A generically reduced component over the perfect
algebraically closed field would be generically smooth. Thus these
components are generically nonreduced.

Finally, forgetting the last $r-c$ tangent vectors has the section
which sets them to zero. Consequently the coordinate ring of $T_c(X)$
is an algebra retract of that of $T_r(X)$. Its nonzero nilpotents remain
nonzero. All arguments apply after algebraic closure, and therefore give
the stated geometric assertions.
\end{proof}

\begin{corollary}\label{exploregeom:binomial-components}
Let $n\geq2$ and
\[
 B_n=\{u_1\cdots u_n=v_1\cdots v_n\}\subseteq\mathbb A^{2n}_k.
\]
Then $T_1(B_n)$ is geometrically normal and integral, whereas $T_2(B_n)$
is a geometrically integral complete intersection which is nonnormal in
codimension one. For every $r\geq3$, its underlying space has exactly
\[
 1+\binom n2^2
\]
irreducible components: the principal component has dimension
$(r+1)(2n-1)$, and every vertical component has dimension
$(r+1)2n-4$.

For $r=3$ the whole scheme is a complete intersection; every vertical
component has generic multiplicity two, and the reduced principal
component has degree
\begin{equation}\label{exploregeom:principal-degree}
 n^4-2\binom n2^2.
\end{equation}
For $r\geq4$ all irreducible components are generically reduced, while
the whole scheme has nonzero nilpotents and hence embedded associated
primes. These statements hold over every field.
\end{corollary}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \node[anchor=west,font=\bfseries\small] at (.25,2.85)
   {The codimension-three threshold for $B_n$};
 \fill[paleBlue] (.85,-1.95) rectangle (1.75,1.95);
 \fill[paleGreen] (2.25,-1.95) rectangle (3.15,1.95);
 \draw[->,mutedGray] (.5,-1.95)--(.5,2.05)
   node[above] {$\dim-E$};
 \draw[->,mutedGray] (.5,-1.95)--(7.4,-1.95) node[right] {$r$};
 \foreach \r/\xx in {1/1.3,2/2.7,3/4.1,4/5.5,5/6.9}{
   \draw[mutedGray] (\xx,-1.95)--(\xx,-2.04);
   \node[below] at (\xx,-2.04) {$\r$};
 }
 \foreach \yy/\lab in {-1.6/-2,-.8/-1,0/0,.8/1,1.6/2}{
   \draw[mutedGray] (.43,\yy)--(.5,\yy);
   \node[left] at (.43,\yy) {$\lab$};
 }
 \draw[inkBlue,line width=1.3pt] (.7,0)--(7.1,0);
 \node[inkBlue,anchor=south west] at (.8,.06) {principal component};
 \draw[warmRed,dashed,line width=1.2pt] (1.3,-1.6)--(4.1,0);
 \draw[warmRed,line width=1.3pt] (4.1,0)--(6.9,1.6);
 \foreach \xx/\yy in {1.3/-1.6,2.7/-.8,4.1/0,5.5/.8,6.9/1.6}
   \fill[warmRed] (\xx,\yy) circle (2pt);
 \node[warmRed,anchor=south east] at (6.95,1.72) {$\dim D_i-E=r-3$};
 \node[align=center,text=inkBlue] at (1.3,-2.73) {normal};
 \node[align=center,text=softGreen] at (2.85,-2.73) {integral,\\nonnormal};
 \node[align=center,text=warmRed] at (5.65,-2.73) {vertical components\\appear at $r=3$};
 \draw[fill=paleBlue,draw=inkBlue!35,rounded corners=3pt]
   (8.0,-2.35) rectangle (14.5,2.45);
 \node[anchor=north west,font=\bfseries\small] at (8.25,2.2)
   {Generic transverse equation};
 \node[anchor=west] at (8.3,1.5) {$ad-bc=0$};
 \node[anchor=west,text=warmRed] at (8.3,.8) {$r=3:$ three tangent equations};
 \node[anchor=west] at (8.3,.18)
   {$a=d=b+c=0\quad\Longrightarrow\quad b^2=0$.};
 \node[anchor=west] at (8.3,-.38) {The vertical multiplicity is two.};
 \node[anchor=west,text=warmRed] at (8.3,-1.05)
   {$r\geq4:$ four independent forms};
 \node[anchor=west] at (8.3,-1.65)
   {eliminate $a,b,c,d$ at the generic point.};
\end{tikzpicture}
\caption{For $B_n$, every singular component has codimension three.
Each added tangent direction raises $\dim D_i-E$ by one. Below the
intersection with the blue line, $D_i$ lies in the principal component;
at and above it, $D_i$ is a component. The transverse calculation explains
the multiplicity at the boundary. For $r\geq4$, nilpotents persist by
retraction, although every component is generically reduced.}
\label{fig:sequel-source-threshold}
\end{figure}

\begin{proof}
The singular locus consists of the $\binom n2^2$ coordinate spaces
obtained by setting two $u$-coordinates and two $v$-coordinates equal
to zero. Each has codimension three inside $B_n$, so the component and
dimension statements follow from Theorem~\ref{exploregeom:threshold}.
Figure~\ref{fig:sequel-source-threshold} shows this comparison together
with the transverse calculation that determines the boundary multiplicity.

At the generic point of such a coordinate space, the remaining
coordinates are invertible. Rescaling two coordinates identifies the
transverse equation with $ad-bc=0$. Three generic tangent equations
eliminate three of $a,b,c,d$, leaving a nonzero quadratic in the last
coordinate. This nonvanishing is valid in every characteristic: the
three tangent forms $a,d,b+c$ leave the equation $b^2=0$. Thus the
local length is two. Four generic tangent forms eliminate all four
coordinates, proving generic reducedness of the vertical components
when $r\geq4$. Generic reducedness of the principal component follows
from its smooth open. The retraction argument in the theorem retains
nilpotents for every $r\geq3$.

For $r=3$ the four equations are homogeneous of degree $n$, and their
complete intersection has degree $n^4$. Every vertical component is a
linear space of degree one and multiplicity two, while the principal
component has multiplicity one. Additivity of degree gives
\eqref{exploregeom:principal-degree}.
\end{proof}

\begin{corollary}\label{exploregeom:permanent-threshold}
Let $n\geq3$ and $\operatorname{char}k\ne2$. For
$P_n=\{\operatorname{per}_n=0\}$, the scheme $T_r(P_n)$ is geometrically
normal and integral for $r\leq2n-3$, and is a geometrically integral
nonnormal complete intersection for $r=2n-2$. It is a reducible complete
intersection for $r=2n-1$, and is not equidimensional for $r\geq2n$.
It is not geometrically reduced for every $r\geq2n-1$.

Every fibre of the $A_r$-valued permanent map over a nonzero element of
$A_r$ is smooth, for arbitrary $r$. In characteristic two the corresponding
threshold is $c=3$, because the permanent equals the determinant.
\end{corollary}

\begin{proof}
Xie's dimension theorem gives ambient critical codimension $2n$ for the
permanent in characteristic different from two. A row Euler identity
puts the critical locus inside $P_n$, so its codimension there is
$c=2n-1$. Apply Theorem~\ref{exploregeom:threshold}. For a target
$a_0+\sum_i a_i\epsilon_i$, the equations are
\[
 \operatorname{per}_n(x)=a_0,\qquad
 d\operatorname{per}_n(x)(v_i)=a_i.
\]
A critical base point forces every $a_i$, including $a_0$, to vanish.
Every other fibre therefore lies over the smooth locus, where its
Jacobian has full rank. In characteristic two the determinant's critical
locus has ambient codimension four, hence codimension three in its zero
hypersurface.
\end{proof}

\paragraph{Attribution.}
The permanent input is Y.~Xie, \emph{Dimensions of permanental varieties
in arbitrary size}, arXiv:2609.27320, Theorem~1.1 and Corollary~1.2.
The source thresholds follow from~\eqref{exploregeom:tangent-equations}.

\subsection{Normalization at the first nonnormal threshold}

Identify $B_2$ with the determinant hypersurface of two-by-two matrices.
For such matrices put
\[
 B(U,V)=\det(U+V)-\det U-\det V.
\]
Then
\[
 T_2(B_2)=\{(X,Y,Z):\det X=B(X,Y)=B(X,Z)=0\}.
\]
On the open subset $\det Y\ne0$, the extra coordinate in the normalization
records an eigenvalue of $Y^{-1}Z$. This chart makes the conductor visible;
Section~\ref{sequelgeom:global-section} extends the construction to the
whole tangent scheme.

\begin{theorem}\label{exploregeom:scroll-normalization}
Over every field, the substitutions
\[
 A=Y^{-1}X,\qquad C=Y^{-1}Z,\qquad
 A=\begin{pmatrix}x&y\\z&-x\end{pmatrix},\qquad
 C=\begin{pmatrix}a&b\\c&a+D\end{pmatrix}
\]
identify this open subset with $\operatorname{GL}_2\times\operatorname{Spec}R$,
where
\[
 R=k[a,b,c,D,x,y,z]/(x^2+yz,-Dx+cy+bz).
\]
Its normalization is $\operatorname{GL}_2\times\operatorname{Spec}\overline R$,
with
\begin{align*}
 \overline R
 &=k[a,su,tu,sv,tv,s^2w,stw,t^2w]\\
 &=R[\tau],\qquad \tau^2-D\tau-bc=0,
\end{align*}
where
\[
 b=su,\quad c=tv,\quad D=tu-sv,\quad
 x=-stw,\quad y=s^2w,\quad z=-t^2w,\quad \tau=tu.
\]
The ring $\overline R$ is the tensor product with $k[a]$ of the coordinate
ring of the affine cone over the rational normal scroll $S(1,1,2)$.
Its presentation is given by the two-by-two minors of
\begin{equation}\label{exploregeom:scroll-matrix}
 \begin{pmatrix}
 b&\tau-D&y&-x\\
 \tau&c&-x&-z
 \end{pmatrix}.
\end{equation}
The conductor and the normalization quotient are
\begin{equation}\label{exploregeom:conductor}
 \operatorname{Ann}_R(\overline R/R)=(x,y,z),\qquad
 \overline R/R\simeq R/(x,y,z).
\end{equation}
Moreover $R$ is geometrically weakly normal, and hence geometrically
seminormal.
\end{theorem}

\begin{proof}
The identities
\[
 B(A,I)=\operatorname{tr}A,\qquad
 B(A,C)=\operatorname{tr}A\operatorname{tr}C-\operatorname{tr}(AC)
\]
show that the original equations become
$\det A=\operatorname{tr}A=\operatorname{tr}(AC)=0$.
Their elimination gives the displayed presentation of $R$. The inverse
coordinate change is $X=YA$, $Z=YC$. These are integral polynomial
identities after adjoining $(\det Y)^{-1}$, so characteristic two is
included. Corollary~\ref{exploregeom:binomial-components} shows that
$R$ is a domain of dimension five.

Give $s,t,u,v,w,a$ the respective weights $1,1,-1,-1,-2,0$.
The invariant monomials are generated by
\[
 a,\ su,\ tu,\ sv,\ tv,\ s^2w,\ stw,\ t^2w.
\]
Indeed each factor $u$ or $v$ can be paired with one factor $s$ or $t$,
and each factor $w$ with two such factors. The resulting invariant ring
is normal: an element of its fraction field which is integral over it
lies in the ambient normal polynomial ring and is still invariant.
This argument works for the diagonalizable group scheme over every
field.

The displayed substitution first defines a homomorphism
$R\to\overline R$. All invariant generators belong to the image with
$\tau$ adjoined, and direct multiplication gives
\begin{equation}\label{exploregeom:integral-generator}
 \tau^2-D\tau-bc=0,\qquad
 \tau y=-bx,\quad \tau x=bz,\quad \tau z=Dz+cx.
\end{equation}
These identities make $\overline R$ finite over the image of $R$.
The exponent vectors of its monomial generators have rank four, and $a$
is independent, so that image has dimension five. Since $R$ is a
five-dimensional domain, the homomorphism is injective. Thus
$\overline R=R[\tau]$ is finite and birational over $R$, with
$\tau=-bx/y$ in its fraction field, and is its normalization. The monomial strings of lengths two, two and three give
the standard $S(1,1,2)$ scroll presentation
\eqref{exploregeom:scroll-matrix}; alternatively its six relations follow
by eliminating $s,t,u,v,w$ from the displayed parameterization.

Let $I=(x,y,z)$. Equations~\eqref{exploregeom:integral-generator} show
that $I$ annihilates $\overline R/R$, which is generated by the class of
$\tau$. On the other hand,
\[
 R/I=P:=k[a,b,c,D],\qquad
 \overline R/I\overline R
 =Q:=P[\tau]/(\tau^2-D\tau-bc).
\]
The ring $Q$ is free on $1,\tau$ over $P$. Thus no nonzero element of
$P$ annihilates the class of $\tau$ modulo $P$. This proves both
statements in~\eqref{exploregeom:conductor}, and also gives
$I\overline R=I$ as ideals inside the common fraction field.

For weak normality, first note that $R$ is precisely the inverse image
of $P$ under $\overline R\to Q$. Both $P$ and $Q$ are domains, $P$ is
normal, and $\operatorname{Frac}Q/\operatorname{Frac}P$ is separable
quadratic in every characteristic; in characteristic two its derivative
is $D\ne0$. Suppose $z_0\in\operatorname{Frac}R$ satisfies
$z_0^2,z_0^3\in R$. It is integral, hence lies in $\overline R$.
Its image $\bar z_0\in Q$ has square and cube in $P$. If nonzero, it
belongs to $\operatorname{Frac}P$ because
$\bar z_0=\bar z_0^3/\bar z_0^2$, and normality of $P$ puts it in $P$.
Thus $z_0\in R$, proving seminormality.

In characteristic $p$, if $z_0^p\in R$, its image in $Q$ has $p$th
power in $P$. Separability forces that image into
$\operatorname{Frac}P$, and normality again puts it in $P$.
Hence $z_0\in R$. Seminormality together with this root-closure condition
is the weak-normality criterion; in characteristic zero the additional
prime-power condition is automatic. The same proof works over every
field extension.
\end{proof}

\begin{corollary}\label{exploregeom:canonical-module}
The normalization $\overline R$ is Cohen--Macaulay. As an ungraded module,
its canonical module is the conductor
\[
 \omega_{\overline R}\simeq I=(s^2w,stw,t^2w).
\]
Multiplication by $w$ identifies the character-two module generated by
$s^2,st,t^2$ with this canonical module. The Cohen--Macaulay type along
the vertex line is three, so the normalization is not Gorenstein.
For the standard grading in which $a,b,c,D,x,y,z,\tau$ have degree one,
the precise graded identification is
\[
 \omega_{\overline R}\simeq I(-3).
\]
\end{corollary}

\begin{proof}
The two-by-four determinantal presentation has the expected height
three. Its Eagon--Northcott resolution proves Cohen--Macaulayness.
Because $R$ is a complete intersection and $\overline R$ is finite over
it with the same dimension, finite duality gives, without grading,
\[
 \omega_{\overline R}
 \simeq\operatorname{Hom}_R(\overline R,R).
\]
Inside the common fraction field, this Hom module is
$\{q:q\overline R\subseteq R\}$, which is exactly the conductor.
Multiplication by $w$ identifies the displayed character module with
that ideal. Its three linear generators remain independent modulo the
homogeneous maximal ideal times $I$, so they are minimal and the type
is three. Finally $R$ is the quotient of seven degree-one variables by
two quadrics, whence $\omega_R=R(-3)$. The same finite-duality formula
with this grading gives $I(-3)$.
\end{proof}

\begin{remark}\label{exploregeom:branch}
Above the conductor the normalization is the quadratic cover
\[
 \operatorname{Spec}P[\tau]/(\tau^2-D\tau-bc)
 \longrightarrow\operatorname{Spec}P.
\]
The corresponding eigenvalue of $C$ is $a+\tau$. Its discriminant is
$D^2+4bc$. In characteristic different from two the cover is \'etale
away from this discriminant. In characteristic two it is \'etale exactly
on $D\ne0$, and its restriction to $D=0$ is the purely inseparable
quadratic equation $\tau^2=bc$. Thus the generic conductor cover is
separable in characteristic two, although its restriction to the branch
has become inseparable. At every geometric branch point its fibre is a
double point.

On $b\ne0$ in characteristic different from two, put
$U=2bx+Dy$ and $\delta=D^2+4bc$. Eliminating $z$ gives
\[
 U^2=\delta y^2.
\]
Because $c=(\delta-D^2)/(4b)$, this is the ordinary pinch point times
the smooth parameters $a,b^{\pm1},D$. Its normalization is
$U=\theta y$, $\delta=\theta^2$.
\end{remark}

\paragraph{References for the identifications.}
The weak-normality criterion is the Stacks Project, Tag~0H3T;
seminormality is defined in Tags~0EUK and~0EUL. The scroll convention
is that of A.~Kustin, C.~Polini and B.~Ulrich,
\emph{Divisors on Rational Normal Scrolls}, arXiv:0811.1069.
The parameterization and normalization proof above do not require a
classification of scrolls.

\subsection{Frobenius purity of the tangent fibre powers}

\begin{proposition}\label{exploregeom:frobenius}
Let $n\geq2$, $r\geq1$, and $\operatorname{char}k=p>0$.
The scheme $T_r(B_n)$ is geometrically Frobenius pure if and only if
\[
 r=1\quad\text{or}\quad(n,r)=(2,2).
\]
In these cases it is Frobenius split after base change to an algebraic
closure. For $r=2,n\geq3$, Frobenius purity fails at every point above
the origin of $B_n$. For $r\geq3$, it fails because the scheme is
nonreduced. The ring $R$ in Theorem~\ref{exploregeom:scroll-normalization}
is Frobenius split in every positive characteristic.
\end{proposition}

\begin{proof}
We use the polynomial Cartier trace, which sends a monomial to zero
unless every exponent is congruent to $p-1$ modulo $p$. For a complete
intersection with equations $F_0,\ldots,F_r$, multiplication by
$(F_0\cdots F_r)^{p-1}$ followed by this trace descends to the quotient.
A complementary monomial which makes the trace equal to one gives a
splitting. These constructions can be carried out over $\mathbb F_p$
and then after every perfect field extension.

For $r=1$, select $u_1\cdots u_n$ from $F_0$, and select
$-\dot v_n v_1\cdots v_{n-1}$ from $F_1$. Their product is squarefree.
In $(F_0F_1)^{p-1}$ its $(p-1)$st power occurs uniquely, because the
$\dot v_n$ exponent forces the indicated term in every factor $F_1$.
Multiplying by the $(p-1)$st powers of all unused variables gives trace
one: total degree excludes every nonconstant trace output.

For $(n,r)=(2,2)$ the equations are
\[
 F_0=ad-bc,\quad F_1=ah+de-bg-cf,\quad
 F_2=al+di-bk-cj.
\]
The coefficient of $(abcdgj)^{p-1}$ in
$(F_0F_1F_2)^{p-1}$ is one. The exponents of $g$ and $j$ force
$-bg$ and $-cj$, after which the term from $F_0$ must be $ad$.
Multiplying by the $(p-1)$st powers of the six unused variables again
gives trace one. This proves a splitting of the entire scheme, including
its nonnormal divisor.

For $r=2,n\geq3$, grade only the $2n$ constant coefficients. The three
equations have respective degrees $n,n-1,n-1$. Every monomial of their
Fedder product has constant-coefficient degree
\[
 (3n-2)(p-1)>2n(p-1).
\]
Some constant coefficient therefore has exponent at least $p$, and the
product lies in the ideal generated by their $p$th powers. At every
point over the origin this implies the failure of Fedder's criterion.
The assertion for $r\geq3$ follows from
Corollary~\ref{exploregeom:binomial-components}.

Finally, for $R$, use $q=x^2+yz$ and $L=-Dx+cy+bz$.
The coefficient of $(Dxyz)^{p-1}$ in $(qL)^{p-1}$ is
$(-1)^{p-1}=1$. Multiplication by $(abc)^{p-1}$ and the trace gives
one, by the same degree argument.
\end{proof}

\paragraph{Transverse models in higher size.}
The normalization theorem is stated on $\det Y\ne0$. For $B_n$, the
same calculation applies near the generic point of every largest
singular stratum after removing the smooth torus factors and choosing an
invertible transverse tangent matrix. Theorem~\ref{sequelgeom:global-normalization}
gives the global normalization for $n=2$; the remaining charts for $n\ge3$
require further work. The source thresholds concern the algebras $A_r$
defined above, whose maximal ideals have square zero. General finite
local algebras of embedding dimension $r$ require additional information
about multiplication in their maximal ideals.

% Interpretation of the native covariant-duality return.
\section{The canonical trace on the scroll normalization}
\label{sequelgeom:trace-section}

The scroll chart of Theorem~\ref{exploregeom:scroll-normalization} has
coordinate ring
\[
 B=k[a,su,tu,sv,tv,s^2w,stw,t^2w].
\]
Let $T=k[a,s,t,u,v,w]$ with weights $(0,1,1,-1,-1,-2)$.
Its weight-zero subring is $B$, and $T_j$ denotes the module of
polynomials of weight $j$.
Corollary~\ref{exploregeom:canonical-module} identifies $\omega_B$, without its
grading shift, with $T_2$: multiplication by $w$ maps this module
isomorphically to the conductor $(s^2w,stw,t^2w)$.

The canonical module needs three generators along the vertex line.
Its trace ideal records the scheme structure where it fails to be free.
For a finite module $M$, the trace is
\[
 \operatorname{tr}_B(M)=\sum_{\phi\in\operatorname{Hom}_B(M,B)}\phi(M).
\]
It is the image of the evaluation map $M\otimes_B M^*\to B$.

\begin{proposition}\label{sequelgeom:canonical-trace}
Over every field, multiplication gives
\begin{align}
 \operatorname{Hom}_B(T_2,B)&=T_{-2},\notag\\
 T_2&=B\langle s^2,st,t^2\rangle,&
 T_{-2}&=B\langle w,u^2,uv,v^2\rangle,\notag\\
 \operatorname{tr}_B(\omega_B)
   &=(s^2w,stw,t^2w)+(su,tu,sv,tv)^2.\label{sequelgeom:trace-ideal}
\end{align}
The scheme defined by this trace ideal is
\begin{equation}\label{sequelgeom:trace-scheme}
 \operatorname{Spec}\bigl(k[a]\otimes_k
       k[z_1,z_2,z_3,z_4]/(z_1,z_2,z_3,z_4)^2\bigr).
\end{equation}
Thus it is a square-zero thickening of the vertex line, finite free
of rank five over that line.  The set where $B$ is not Gorenstein is
exactly this line.
\end{proposition}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \node[anchor=west,font=\bfseries\small] at (.3,3.15)
   {The evaluation map $T_2\otimes_B T_{-2}\longrightarrow B$};
 \fill[paleBlue,rounded corners=2pt] (2.05,-.82) rectangle (4.4,2.23);
 \fill[paleGreen,rounded corners=2pt] (4.5,-.82) rectangle (13.3,2.23);
 \node[text=inkBlue] at (3.2,2.6) {$w$};
 \node[text=softGreen] at (6.1,2.6) {$u^2$};
 \node[text=softGreen] at (9,2.6) {$uv$};
 \node[text=softGreen] at (11.9,2.6) {$v^2$};
 \node at (1.1,1.7) {$s^2$};
 \node at (1.1,.7) {$st$};
 \node at (1.1,-.3) {$t^2$};
 \node at (3.2,1.7) {$s^2w$};
 \node at (3.2,.7) {$stw$};
 \node at (3.2,-.3) {$t^2w$};
 \node at (6.1,1.7) {$(su)^2$};
 \node at (9,1.7) {$(su)(sv)$};
 \node at (11.9,1.7) {$(sv)^2$};
 \node at (6.1,.7) {$(su)(tu)$};
 \node at (9,.7) {$(su)(tv)$};
 \node at (11.9,.7) {$(sv)(tv)$};
 \node at (6.1,-.3) {$(tu)^2$};
 \node at (9,-.3) {$(tu)(tv)$};
 \node at (11.9,-.3) {$(tv)^2$};
 \node[text=inkBlue,align=center] at (3.2,-1.23) {conductor generators};
 \node[text=softGreen,align=center] at (8.9,-1.23)
   {quadratic products, with $(su)(tv)=(sv)(tu)$};
 \draw[mutedGray] (.4,-1.7)--(13.25,-1.7);
 \node[align=center] at (6.8,-2.28)
   {$B/\operatorname{tr}_B(\omega_B)
       =k[a]\langle 1,su,tu,sv,tv\rangle,\qquad
       (su,tu,sv,tv)^2=0$.};
\end{tikzpicture}
\caption{The three generators of the canonical module pair with the four
generators of its dual. Their products generate the trace ideal. The blue
column kills the conductor, while the green columns kill every quadratic
product of the four remaining generators. Thus the trace retains four
independent square-zero directions along the vertex line.}
\label{fig:sequel-canonical-trace}
\end{figure}

\begin{proof}
A weight-two monomial has at least two factors from $s,t$, so it is
an invariant monomial times one of $s^2,st,t^2$.  A weight-minus-two
monomial either contains $w$, or contains at least two factors from
$u,v$.  This proves both generator lists.

Let $\phi\colon T_2\to B$ be any $B$-linear map.  The relations
\[
 (tu)s^2=(su)st,\qquad (tu)st=(su)t^2
\]
show in $\operatorname{Frac}T$ that $\phi$ is multiplication by
$h=\phi(s^2)/s^2$.  Since $hs^2$ and $ht^2$ are polynomials and
$s^2,t^2$ are coprime in the polynomial ring $T$, $h$ is a polynomial.
Its weight is $-2$, since $hs^2$ has weight zero.  Conversely every
weight-minus-two polynomial maps $T_2$ into $B$.  This proves the
duality, including in characteristic two.

The products in Figure~\ref{fig:sequel-canonical-trace} give
\eqref{sequelgeom:trace-ideal}. After setting the three $w$-generators
to zero, the remaining scroll relation is
$(su)(tv)=(sv)(tu)$; it is already killed by the square of the ideal
of the four remaining generators.  They have no linear relation.
This gives~\eqref{sequelgeom:trace-scheme}.

Finally, a rank-one canonical module over a local domain is free if
and only if its trace contains a unit.  In one direction this is
immediate.  In the other, one summand in an expression for a unit
has a unit value, so the corresponding map splits off a free rank-one
summand of the canonical module; its remaining summand is torsion
and hence zero.  The radical of~\eqref{sequelgeom:trace-ideal} is the
ideal of the vertex line, proving the final assertion.
\end{proof}

% Sequel module.  The frozen immanant manuscript is unchanged.
\section{The global normalization for two tangent directions}
\label{sequelgeom:global-section}

For two $2\times2$ matrices put
\[
 B(U,V)=\det(U+V)-\det U-\det V.
\]
Let $X,Y,Z$ be matrices of independent variables.  Over an arbitrary field
$k$, the scheme of points of $\{\det X=0\}$ with values in
$k[\epsilon,\eta]/(\epsilon,\eta)^2$ has coordinate ring
\begin{equation}\label{sequelgeom:global-ring}
 R=k[X,Y,Z]/(\det X,B(X,Y),B(X,Z)).
\end{equation}
Set
\[
 I=(X_{11},X_{12},X_{21},X_{22}),\qquad P=R/I=k[Y,Z],
 \qquad K=Z\operatorname{adj}(Y),\qquad t=B(Y,Z).
\]
The ring $R$ is a geometrically integral, nine-dimensional complete
intersection, by Theorem~\ref{exploregeom:threshold}.  The inverse image
of the vertex $X=0$ is its codimension-one nonsmooth locus.
The normalization separates this divisor by a quadratic cover. Away from
the divisor, the added coordinate is the eigenvalue by which
$K=Z\operatorname{adj}(Y)$ acts on the image of the rank-one matrix $X$.

\begin{theorem}\label{sequelgeom:global-normalization}
There is an element $q\in\operatorname{Frac}(R)$ for which the geometric
normalization of $R$ is $S=R[q]$.  A presentation, valid in every
characteristic, is
\begin{equation}\label{sequelgeom:global-presentation}
 S=\frac{k[X,Y,Z,q]}{\bigl(\det X,B(X,Y),B(X,Z),\;
 q^2-tq+\det Y\det Z,\;qX-KX\bigr)},
\end{equation}
where the last matrix contributes its four entries.  In particular,
$S$ is finite and birational over $R$.  Its conductor, quotient, and
conductor cover are
\begin{equation}\label{sequelgeom:global-conductor}
 (R:S)=I=IS,\qquad S/R\simeq P(-2),\qquad
 S/I=\frac{P[q]}{(q^2-tq+\det Y\det Z)}.
\end{equation}
Here $X,Y,Z$ have degree one and $q$ has degree two.

The normalization $S$ is Cohen--Macaulay, with
\begin{equation}\label{sequelgeom:global-canonical}
 \omega_S\simeq I(-6),\qquad
 H_S(z)=\frac{1+3z+4z^2}{(1-z)^9}.
\end{equation}
Its Cohen--Macaulay type at the homogeneous maximal ideal is four.
The original ring $R$ is geometrically weakly normal.  The conductor
cover is generically separable in every characteristic; it is \emph{\'etale}
where $t^2-4\det Y\det Z$ is invertible.
\end{theorem}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \node[anchor=west,font=\bfseries\small] at (.05,3.1)
   {Normalization and conductor};
 \node[draw=inkBlue!50,fill=paleBlue,rounded corners=2pt,
       minimum width=2.6cm,minimum height=.8cm] (D) at (1.5,1.95)
       {$\operatorname{Spec}(S/I)$};
 \node[draw=inkBlue!50,fill=paleBlue,rounded corners=2pt,
       minimum width=2.6cm,minimum height=.8cm] (S) at (5.9,1.95)
       {$\operatorname{Spec}S$};
 \node[draw=softGreen!50,fill=paleGreen,rounded corners=2pt,
       minimum width=2.6cm,minimum height=.8cm] (P) at (1.5,-.25)
       {$\operatorname{Spec}P$};
 \node[draw=softGreen!50,fill=paleGreen,rounded corners=2pt,
       minimum width=2.6cm,minimum height=.8cm] (R) at (5.9,-.25)
       {$\operatorname{Spec}R$};
 \draw[->] (D)--node[above] {$I=0$}(S);
 \draw[->] (P)--node[below] {$X=0$}(R);
 \draw[->,warmRed,line width=1pt] (D)--
       node[left,align=right] {finite flat\\degree two}(P);
 \draw[->,inkBlue,line width=1pt] (S)--
       node[right,align=left] {finite\\birational}(R);
 \node[align=center] at (3.7,-1.45)
       {$R=S\times_{S/I}P$,\quad $S/R=P(-2)$.};
 \node[align=center] at (3.7,-2.2)
       {Outside $X=0$, the normalization\\is an isomorphism.};
 \draw[mutedGray!50] (8,-2.55)--(8,3.2);
 \node[anchor=west,font=\bfseries\small] at (8.4,3.1)
       {Geometric fibres over $X=0$};
 \node at (11.2,2.45) {$q^2-tq+\det Y\det Z=0$};
 \fill[inkBlue] (10.2,1.6) circle (3pt);
 \fill[inkBlue] (12.2,1.6) circle (3pt);
 \fill[softGreen] (11.2,.63) circle (3pt);
 \draw[->,inkBlue] (10.2,1.48)--(11.13,.76);
 \draw[->,inkBlue] (12.2,1.48)--(11.27,.76);
 \node[align=center] at (11.2,.05)
       {two points where $t^2-4\det Y\det Z\ne0$};
 \draw[warmRed,fill=warmRed!10,line width=1pt] (11.2,-.95) ellipse (.48 and .2);
 \fill[warmRed] (11.2,-.95) circle (2.5pt);
 \node[anchor=west,text=warmRed] at (11.85,-.95)
       {$\overline{k}[\varepsilon]/(\varepsilon^2)$};
 \draw[->,warmRed] (11.2,-1.2)--(11.2,-1.65);
 \fill[softGreen] (11.2,-1.78) circle (3pt);
 \node[align=center] at (11.2,-2.36) {a double point on the branch locus};
\end{tikzpicture}
\caption{The conductor square describes how the normalization is glued
back to the original scheme. Its upper-left corner is a quadratic cover
of the singular divisor. In characteristic two the discriminant is
$t^2$, so the cover is generically separable and becomes purely inseparable
along $t=0$. The right panel shows the geometric fibres, including the
nonreduced fibre at a branch point.}
\label{fig:sequel-conductor-square}
\end{figure}

\begin{proof}
\emph{The integral element and its equations.}
The equation $KX=qX$ determines the new coordinate wherever $X\ne0$;
the quadratic equation will extend it integrally across $X=0$.
On $X_{11}\ne0$, every rank-one $X$ and tangent matrices $Y,Z$ admit
expressions
\[
 X=vw^{\mathsf t},\qquad
 Y=va^{\mathsf t}+bw^{\mathsf t},\qquad
 Z=vc^{\mathsf t}+dw^{\mathsf t},
\]
with two-component vectors $v,w,a,b,c,d$.  Direct multiplication gives
\begin{equation}\label{sequelgeom:factor-q}
 KX=qX,\qquad
 q=\det(v,b)\det(c,w),\qquad
 q^2-tq+\det Y\det Z=0.
\end{equation}
Consequently $q=(KX)_{11}/X_{11}$ belongs to $\operatorname{Frac}(R)$,
and the displayed identities hold in that field.  Thus $R[q]$ is a
finite birational domain over $R$.  The same construction works on any
nonzero entry of $X$.

\emph{Comparison with the scroll chart.}
After inverting $\det Y$, put
\[
 A=Y^{-1}X=\begin{pmatrix}x&y\\z&-x\end{pmatrix},\qquad
 C=Y^{-1}Z=\begin{pmatrix}a&b\\c&a+D\end{pmatrix},\qquad
 \tau=\frac q{\det Y}-a.
\]
The resulting ring is the polynomial coordinate ring of
$\operatorname{GL}_2$ tensored with the scroll normalization of
Theorem~\ref{exploregeom:scroll-normalization}.  Explicitly, its equations
are the $2\times2$ minors of
\begin{equation}\label{sequelgeom:global-scroll-chart}
 \begin{pmatrix}b&\tau-D&y&-x\\ \tau&c&-x&-z\end{pmatrix},
\end{equation}
and the inverse substitution is $X=YA$, $Z=YC$,
$q=\det Y(a+\tau)$.  That theorem gives both normality of this chart
and conductor $(x,y,z)$, which is the localization of $I$.

The monic quadratic shows that the class of $q$ generates $S/R$ over
$R$, while $qX=KX$ shows that $I$ annihilates this class.  Conversely,
if $rq\in R$, the conductor calculation on $\det Y\ne0$ gives
$r\in I R[1/\det Y]$.  Since
$P\longrightarrow P[1/\det Y]$ is injective, $r\in I$.  This proves
$S/R\simeq P(-2)$ and $(R:S)=I$.  A conductor is an ideal of the
larger ring, so $IS=I$.  The resulting quotient $S/I$ has $P$-basis
$1,q$, giving the last equality in~\eqref{sequelgeom:global-conductor}.

These facts also prove that~\eqref{sequelgeom:global-presentation} has
no missing equations.  Reduce an arbitrary polynomial to $a+bq$ using
the monic quadratic.  If it vanishes in $S$, then $b\in I$ by the
quotient calculation.  Write $b=\sum b_{ij}X_{ij}$ and use the four
relations $qX=KX$ to reduce the relation to one in $R$.

\emph{Normality across the missing pencil locus.}
The action on the tangent directions of a matrix
$\left(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\right)
\in\operatorname{GL}_2$ extends to $S$ by
\begin{align}
 Y'&=\alpha Y+\beta Z,&Z'&=\gamma Y+\delta Z,\notag\\
 q'&=\alpha\gamma\det Y+\beta\delta\det Z+\beta\gamma t
       +(\alpha\delta-\beta\gamma)q.\label{sequelgeom:direction-action}
\end{align}
The formulas follow either from~\eqref{sequelgeom:factor-q} or from
the $2\times2$ adjugate identity.  They give inverse automorphisms
when the direction matrices are inverse.  Thus the scroll charts cover
every point for which the pencil $\langle Y,Z\rangle$ contains an
invertible matrix.  Where $X\ne0$, $q$ is already regular and $S=R$;
this open is smooth.

Over an algebraic closure, the remaining locus is contained in
\[
 X=0,\qquad \det Y=\det Z=B(Y,Z)=0.
\]
The locus of such pairs $(Y,Z)$ has dimension five.  Indeed, two
rank-one matrices $Y=uv^{\mathsf t}$ and $Z=st^{\mathsf t}$ satisfy
$B(Y,Z)=\det(u,s)\det(v,t)$, so either they have a common image or
they have a common kernel.  Each of these two determinantal loci has
dimension five, and they also include the cases in which one matrix
vanishes.  The unexamined locus in $\operatorname{Spec}S$ therefore has
codimension at least four.

It remains to check $S_2$.  If $\mathfrak p$ is a prime of $R$ of
height $h$ containing $I$, then $R_{\mathfrak p}$ is Cohen--Macaulay
of dimension $h$, while $P_{\mathfrak p}$ is Cohen--Macaulay of
dimension $h-1$.  The exact sequence
\begin{equation}\label{sequelgeom:normalization-sequence}
 0\longrightarrow R\longrightarrow S\longrightarrow P(-2)
 \longrightarrow0
\end{equation}
gives $\operatorname{depth}_{R_{\mathfrak p}}S_{\mathfrak p}\ge h-1$.
At the remaining primes $h\ge4$, this gives the required two
regular elements after localization at any prime of $S$ above
$\mathfrak p$.  All other primes are already on the normal charts.
Thus $S$ satisfies $R_1$ and $S_2$, and is normal.
The proof applies after every extension of $k$: the equations and
comparisons are unchanged, and $S$ remains a domain because it embeds
in a localization of the geometrically integral ring $R$.

\emph{Depth and the canonical module.}
Since $R$ is a complete intersection of three quadrics in twelve
variables and $P$ is a polynomial ring in eight variables,
\[
 \omega_R=R(-6),\qquad \omega_P=P(-8),\qquad
 \operatorname{Ext}^j_R(P,R)=
 \begin{cases}P(-2),&j=1,\\0,&j\ne1.\end{cases}
\]
The Ext statement is the usual canonical-module duality for a
Cohen--Macaulay quotient of a Gorenstein ring of codimension one.
The graded extension~\eqref{sequelgeom:normalization-sequence}
therefore represents an element of
\[
 \operatorname{Ext}^1_R(P(-2),R)_0=P_0=k.
\]
This element is nonzero: a splitting would embed the torsion module
$P(-2)$ in the torsion-free $R$-module $S$.  Hence the connecting map
$R\to P$ obtained by applying $\operatorname{Hom}_R(-,R)$ is
surjective.  The long exact Ext sequence gives
$\operatorname{Ext}^{j>0}_R(S,R)=0$.  Local duality over the Gorenstein
ring $R$ now shows that $S$ is maximal Cohen--Macaulay.  Finite
canonical-module duality identifies
\[
 \omega_S=\operatorname{Hom}_R(S,\omega_R)
          =\operatorname{Hom}_R(S,R)(-6)=I(-6).
\]
The four degree-one entries of $X$ minimally generate this ideal at
the homogeneous maximal ideal, so the type is four.  Finally,
\eqref{sequelgeom:normalization-sequence} gives
\[
 H_S(z)=\frac{(1+z)^3}{(1-z)^9}+\frac{z^2}{(1-z)^8},
\]
which is~\eqref{sequelgeom:global-canonical}.

\emph{Weak normality.}
The common conductor gives the pullback
$R=S\times_{S/I}P$ in Figure~\ref{fig:sequel-conductor-square}.
Thus membership in $R$ can be tested after restricting to the conductor.
The conductor quotient $S/I$ is a domain.  On $\det Y\ne0$ this
reduces to irreducibility of $\tau^2-D\tau-bc$, and that chart is
dense in the quadratic finite free cover of $P$.  Its fraction field
is a separable quadratic extension of $\operatorname{Frac}P$, since
the derivative $2q-t$ is nonzero even in characteristic two.
If $u\in S$ has $u^2,u^3\in R$, then its image $\bar u\in S/I$
is either zero or $\bar u^3/\bar u^2\in\operatorname{Frac}P$.
It is integral over the normal ring $P$;
hence $\bar u\in P$ and $u\in R$.  In characteristic $p>0$, the
same argument applies when $u^p\in R$, because a separable algebraic
extension contains no new purely inseparable elements.  The standard
square--cube and $p$-th-root criteria prove weak normality.  Repeating
the argument after field extension proves geometric weak normality.
The formula for the \emph{\'etale} locus is the quadratic
discriminant criterion.
\end{proof}

\begin{remark}\label{sequelgeom:global-char-two}
In characteristic two the conductor cover is \emph{\'etale} on
$t\ne0$.  On $t=0$ its equation is
$q^2=\det Y\det Z$; at the generic point of that divisor it is a
purely inseparable quadratic cover.  This change on a proper locus
is compatible with the geometric weak normality of $R$, which uses
the separability at the generic point of the entire conductor.
\end{remark}

\begin{remark}\label{sequelgeom:global-provenance}
The equations~\eqref{sequelgeom:global-presentation} describe the
normalization with its scheme structure, including the conductor cover
at inseparable fibres. The rank-one factorization and the action on
tangent directions establish this description directly. An identification
with an invariant ring of a nonreductive group would require a separate
argument.
\end{remark}

% Uniform sequel. No change to the frozen manuscript or theorem register.
\section{Square-zero sources of smooth quadric cones}
\label{sequelgeom:quadric-section}

Let $V$ be an $N$-dimensional vector space over a field $k$, with
$N\ge3$, and let $f\colon V\to k$ be a quadratic form whose projective
zero locus
\[
 Q=\{f=0\}\subset\mathbb P(V)
\]
is smooth.  Write $b_f(u,v)=f(u+v)-f(u)-f(v)$ for its polar form, and
$X=\{f=0\}\subset V$ for its affine cone.  We allow $T_0(X)=X$.
For $r\ge0$, the scheme of $A_r$-valued points has equations
\begin{equation}\label{sequelgeom:quadric-equations}
 T_r(X)=\{f(x)=0,\ b_f(x,y_i)=0\ (1\le i\le r)\}
 \subset V^{r+1}.
\end{equation}
The condition on $Q$ is geometric, and all constructions below commute
with extension of the ground field. The vertex is the only singular point
of $X$, with codimension $N-1$. Thus the dimension threshold from
Section~\ref{exploregeom:section} is immediate. An incidence resolution
will determine the singularities and the normalization at the boundary.

\begin{theorem}\label{sequelgeom:quadric-classification}
The following statements hold for every smooth projective quadric as
above.
\begin{enumerate}
\item $T_r(X)$ is geometrically integral and a complete intersection
exactly when $r\le N-2$.  It is geometrically normal exactly when
$r\le N-3$.
\item In characteristic zero, the normal range has rational
singularities.  In that range it is terminal exactly when $r\le N-4$;
at $r=N-3$ it is canonical and is not terminal.
\item In positive characteristic the normal range is geometrically
strongly $F$-regular. At $r=N-2$, $T_r(X)$ is geometrically $F$-split
if $\operatorname{char}k\ne2$ or $N$ is even.  If
$\operatorname{char}k=2$ and $N$ is odd, it is not geometrically weakly
normal and is not $F$-pure.
\item For $r\ge N-1$, $T_r(X)$ is nonreduced over $k$. Its underlying
geometric space has two components: the principal component of
dimension $(r+1)(N-1)$ and the vertex cylinder of dimension $rN$.
At $r=N-1$ it is a reducible complete intersection, and the vertex
component has generic multiplicity two.
\end{enumerate}
In the positive-characteristic assertion, strong $F$-regularity has its
usual meaning over $F$-finite fields; the geometric statement applies
after passing to an algebraic closure, and the splitting formulas
descend over arbitrary coefficient fields.
\end{theorem}

At the first nonnormal value of $r$, the conductor lies over $x=0$ and its
normalization records an isotropic line. Put $r=N-2$, give all coordinates degree one, and
write
\[
 R=k[T_r(X)],\quad I=(x_1,\ldots,x_N),\quad
 P=R/I=k[y_1,\ldots,y_r],\quad D=(r+1)^2.
\]
Here each $y_i$ is a vector with $N$ coordinates, so $P$ has $rN=D-1$
variables.

\begin{theorem}\label{sequelgeom:quadric-normalization}
The geometric normalization $\overline R$ has an exact graded sequence
\begin{equation}\label{sequelgeom:quadric-extension}
 0\longrightarrow R\longrightarrow\overline R
 \longrightarrow P(-r)\longrightarrow0.
\end{equation}
In particular $\overline R=R[\tau]$ for one homogeneous element of
degree $r$, and
\begin{equation}\label{sequelgeom:quadric-conductor}
 (R:\overline R)=I=I\overline R.
\end{equation}
Both $\overline R$ and $\overline R/I$ are geometrically normal
domains.  The latter is a finite free quadratic algebra over $P$,
and is a Gorenstein hypersurface
\[
 \overline R/I=P[\bar\tau]/(\bar\tau^2-a(y)\bar\tau+b(y)),
 \qquad a\in P_r,\quad b\in P_{2r}.
\]
The incidence variety $E_0$ described below gives a crepant resolution
of this conductor cover in every characteristic.  In characteristic
zero the cover has rational and canonical singularities.
Moreover
\begin{equation}\label{sequelgeom:quadric-canonical}
 \omega_{\overline R}=I\bigl(-r(r+1)\bigr),\qquad
 H_{\overline R}(z)=
 \frac{(1+z)^{r+1}+z^r(1-z)}{(1-z)^{(r+1)^2}}.
\end{equation}
The normalization is Cohen--Macaulay of type $N$ at its homogeneous
maximal ideal, and in characteristic zero it has rational singularities.
The original ring $R$ is geometrically weakly normal precisely when
$\operatorname{char}k\ne2$ or $N$ is even.
\end{theorem}

\subsection{The incidence resolution and its cohomology}
On $Q$ let $L=\mathcal O_Q(-1)$, and define the polar hyperplane bundle
$E$ by
\begin{equation}\label{sequelgeom:polar-bundle}
 0\longrightarrow E\longrightarrow V\otimes\mathcal O_Q
 \xrightarrow{\ b_f\ }\mathcal O_Q(1)\longrightarrow0.
\end{equation}
The last map is surjective because $Q$ is smooth, including in
characteristic two. Its fibre at an isotropic line $\ell$ is
$\ell^{\perp_{b_f}}$, so $\operatorname{rank}E=N-1$. The smooth
incidence variety
\[
 Z_r=\operatorname{Tot}(L\oplus E^{\oplus r})
 =\{(\ell,x,y_1,\ldots,y_r):\ell\in Q,\ x\in\ell,
                                      \ b_f(\ell,y_i)=0\}
\]
maps properly to $T_r(X)$: it is closed in
$Q\times V^{r+1}$.  This map is an isomorphism on $x\ne0$, where
$\ell=kx$.  It is therefore birational whenever $r\le N-2$.
The divisor $E_0=\{x=0\}\subset Z_r$ is smooth and irreducible, and
\begin{equation}\label{sequelgeom:incidence-canonical}
 \mathcal O_{Z_r}(E_0)=\mathcal O_Q(-1),\qquad
 \omega_{Z_r}=\mathcal O_Q(r-N+3),
\end{equation}
where pullbacks from $Q$ are understood.

The calculation has two parts. The row of global sections recovers the
equations of $T_r(X)$, while top cohomology contributes one extra
normalization generator precisely when $r=N-2$. Write $d=N-2$ and
$F=L\oplus E^{\oplus r}$.  Dualizing~\eqref{sequelgeom:polar-bundle}
gives
\[
 0\longrightarrow H:=\mathcal O_Q(-1)^{\oplus r}
 \longrightarrow G:=\mathcal O_Q(1)\oplus\mathcal O_Q^{\oplus rN}
 \longrightarrow F^*\longrightarrow0.
\]
For each $m\ge0$, the symmetric Koszul resolution of
$\operatorname{Sym}^m F^*$ has terms
\begin{equation}\label{sequelgeom:symmetric-koszul}
 K^{-j}=\bigwedge^jH\otimes\operatorname{Sym}^{m-j}G
 =\bigoplus_{a=0}^{m-j}
 \mathcal O_Q(a-j)^{\oplus\binom rj}
       \otimes\operatorname{Sym}^{m-j-a}(k^{rN}),
 \quad 0\le j\le\min(r,m).
\end{equation}
The exterior factor $\bigwedge^j k^r$ is represented here by its
multiplicity.  A smooth quadric has
\[
 H^i(Q,\mathcal O_Q(e))=0\quad(0<i<d),\qquad
 \omega_Q=\mathcal O_Q(-d).
\]
These identities follow from the hypersurface sequence in
$\mathbb P^{N-1}$ and Serre duality.  In the range $r\le d$, the
only possible positive-degree cohomology in
\eqref{sequelgeom:symmetric-koszul} is consequently
\begin{equation}\label{sequelgeom:unique-cohomology}
 r=d,\quad j=r,\quad a=0:\qquad
 H^r(Q,\mathcal O_Q(-r))\otimes\operatorname{Sym}^{m-r}(k^{rN})
 =\operatorname{Sym}^{m-r}(k^{rN}).
\end{equation}
It lies in total hypercohomological degree $r-r=0$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \node[anchor=west,font=\bfseries\small] at (.05,3.0)
   {The incidence fibre at $x=0$};
 \node at (3.4,2.35)
   {$W=\langle y_1,\ldots,y_r\rangle^{\perp_{b_f}},\quad\dim_K W=2$};
 \draw[inkBlue,line width=1.1pt] (.7,1.35)--(6.05,1.35);
 \node[anchor=west] at (6.1,1.35) {$\mathbb P(W)$};
 \fill[inkBlue] (1.65,1.35) circle (3pt);
 \fill[inkBlue] (5.15,1.35) circle (3pt);
 \node[above,text=inkBlue] at (1.65,1.5) {$\ell_1$};
 \node[above,text=inkBlue] at (5.15,1.5) {$\ell_2$};
 \draw[->,inkBlue] (1.65,1.2)--(3.3,.18);
 \draw[->,inkBlue] (5.15,1.2)--(3.5,.18);
 \fill[softGreen] (3.4,.08) circle (3pt);
 \node[below] at (3.4,-.05) {$(0,y_1,\ldots,y_r)$};
 \node at (3.4,-1.02) {$f|_W=au^2+buv+cv^2$};
 \node at (3.4,-1.7)
   {$C_0(f|_W)=K[\xi]/(\xi^2-b\xi+ac)$};
 \node[text=mutedGray,align=center] at (3.4,-2.45)
   {The isotropic lines form\\the quadratic conductor cover.};
 \draw[mutedGray!50] (7.55,-2.7)--(7.55,3.2);
 \node[anchor=west,font=\bfseries\small] at (7.9,3.0)
   {The surviving terms of $E_2^{p,q}$};
 \fill[paleBlue] (8.05,-.75) rectangle (13.35,2.05);
 \draw[->,mutedGray] (7.95,-.9)--(14.65,-.9) node[right] {$p$};
 \draw[->,mutedGray] (7.95,-.9)--(7.95,2.32) node[above] {$q$};
 \node[left] at (7.95,1.65) {$r$};
 \node[left] at (7.95,-.45) {$0$};
 \node[below] at (8.4,-.9) {$-r$};
 \node[below] at (10.7,-.9) {$\cdots$};
 \node[below] at (13,-.9) {$0$};
 \node[below,text=warmRed] at (14.2,-.9) {$1$};
 \draw[inkBlue,dashed] (8.4,1.65)--
   node[pos=.55,below,sloped,font=\footnotesize] {$p+q=0$}(13,-.45);
 \fill[inkBlue] (8.4,1.65) circle (3pt);
 \fill[inkBlue] (13,-.45) circle (3pt);
 \node[anchor=south west,text=inkBlue] at (8.53,1.74) {$P_{m-r}$};
 \node[anchor=south east,text=inkBlue] at (12.93,-.35) {$R_m$};
 \draw[->,warmRed,line width=.9pt] (8.53,1.62)
   to[bend left=10] node[above,sloped] {$d_{r+1}$} (14.2,-.45);
 \node[text=warmRed,font=\large] at (14.2,-.45) {$\times$};
 \node[align=center,text=warmRed] at (11.25,-1.65)
   {Column $1$ lies outside the Koszul complex.};
 \node[align=center] at (11.25,-2.42)
   {$x_j:\ H^r(\mathcal O_Q(-r))\longrightarrow
                   H^r(\mathcal O_Q(1-r))=0$.};
\end{tikzpicture}
\caption{At $r=N-2$, geometry and cohomology explain the added
normalization coordinate. On the left, $K=\operatorname{Frac}P$ and the
generic incidence fibre consists of isotropic lines in a binary
quadratic space. The two displayed points are its geometric points in
the separable case. In characteristic two with $N$ odd, the generic cover
is purely inseparable and becomes a double point after algebraic closure.
On the right, $p$ is the Koszul degree and $q$ the cohomology degree.
For $m\ge r$, the extra term survives in total degree zero. Every $x_j$
annihilates it, giving $\overline R/R\cong P(-r)$ with conductor $I$.}
\label{fig:sequel-quadric-incidence}
\end{figure}

The $H^0$ row is exactly the degree-$m$ Koszul complex of the $r$
equations $b_f(x,y_i)$ over
$(k[x]/(f))[y_1,\ldots,y_r]$.  They are a regular sequence for
$r\le N-2$, by the complete-intersection assertion of
Theorem~\ref{exploregeom:threshold}.  This row therefore has cohomology
only in degree zero, where it is $R_m$.  The exceptional term in
\eqref{sequelgeom:unique-cohomology} also survives: any differential
from it to the $H^0$ row would land in Koszul column $1$, outside the
complex.  There are no incoming differentials.  It follows that
\begin{equation}\label{sequelgeom:incidence-cohomology}
 H^{i>0}(Z_r,\mathcal O_{Z_r})=0,
 \qquad
 \Gamma(Z_r,\mathcal O_{Z_r})=
 \begin{cases}
 R,&r<N-2,\\
 \text{an extension of }P(-r)\text{ by }R,&r=N-2.
 \end{cases}
\end{equation}
The $P$-module structure on the extra term is the ordinary multiplication
of symmetric powers in the $y$ variables.  Every $x_j$ kills that
term: its multiplication replaces $H^r(\mathcal O_Q(-r))$ by
$H^r(\mathcal O_Q(1-r))=0$. Thus the surviving term has the
$R$-module structure $P(-r)$, as recorded in
Figure~\ref{fig:sequel-quadric-incidence}. This proves the graded
sequence~\eqref{sequelgeom:quadric-extension}.

\begin{proof}[Proof of Theorem~\ref{sequelgeom:quadric-normalization}]
The proper birational map from the smooth $Z_r$ has Stein algebra
$B=\Gamma(Z_r,\mathcal O_{Z_r})$, finite over $R$.  This algebra is
normal: an element of its fraction field integral over $B$ is regular
at every point of the normal variety $Z_r$.  Hence $B=\overline R$.
The cohomology calculation gives~\eqref{sequelgeom:quadric-extension}.
A lift $\tau$ of the degree-$r$ generator of $P(-r)$ generates $B$
as an $R$-module together with $1$, and hence as an algebra.  The
annihilator of $B/R$ is exactly $I$, proving the conductor formula.

The divisor $E_0$ also resolves the conductor cover.
Apply the same calculation after tensoring the Koszul resolution by
$\mathcal O_Q(1)$.  The exceptional term disappears, and all positive
cohomology still vanishes.  Multiplication by the tautological $x$
identifies
\[
 \Gamma(Z_r,\mathcal O_{Z_r}(-E_0))=I\subset B.
\]
Indeed, in the $H^0$ row the degree-zero Koszul term is now the ideal
of positive $x$-degree, while every negative term is the corresponding
term of the ordinary Koszul complex.  Its degree-zero cohomology is
precisely the image of $(x_1,\ldots,x_N)$ in $R$.  The exact sequence
of $E_0$ therefore yields
\[
 B/I=\Gamma(E_0,\mathcal O_{E_0}).
\]
Since $E_0$ is smooth and integral, this is a normal domain.  The
quotient of~\eqref{sequelgeom:quadric-extension} by $I$ is an extension
of the two free $P$-modules $P$ and $P(-r)$, so $B/I$ is finite free
of rank two.  All these arguments are unchanged after field extension.

The depth calculation is uniform as well.  The complete intersection
$R$ consists of $r+1$ quadrics in $N(r+1)$ variables, and $P$ has
$rN$ variables.  Consequently
\[
 \omega_R=R\bigl(-r(r+1)\bigr),\qquad
 \omega_P=P\bigl(-r(r+2)\bigr),\qquad
 \operatorname{Ext}^j_R(P,R)=
 \begin{cases}P(-r),&j=1,\\0,&j\ne1.\end{cases}
\]
The extension class in~\eqref{sequelgeom:quadric-extension} belongs to
$\operatorname{Ext}^1_R(P(-r),R)_0=k$ and is nonzero, since a splitting
would embed a nonzero torsion module in the torsion-free module $B$.
It is thus a unit.  As in the global determinant calculation, the
connecting map $R\to P$ is surjective and
$\operatorname{Ext}^{j>0}_R(B,R)=0$.  Local duality makes $B$ maximal
Cohen--Macaulay.  Finite canonical-module duality gives
$\omega_B=I(-r(r+1))$.  Its $N$ linear generators are minimal at the
homogeneous maximal ideal.  The Hilbert series follows directly from
the extension, using $\dim P=(r+1)^2-1$.

In characteristic zero, $Z_r\to\operatorname{Spec}B$ is a resolution.
The higher direct images of its structure sheaf vanish by
\eqref{sequelgeom:incidence-cohomology}, since the target is affine.
Thus $B$ has rational singularities.  The conductor cover is generated
over $P$ by $1,\bar\tau$, so its finite free rank-two structure gives
the asserted monic quadratic presentation and proves that it is
Gorenstein.  The divisor sequence, together with the vanishing already
proved for $\mathcal O_{Z_r}$ and $\mathcal O_{Z_r}(-E_0)$, gives
$H^{i>0}(E_0,\mathcal O_{E_0})=0$.  The smooth incidence variety $E_0$
is proper over its Stein algebra $B/I$. Over the generic point of
$\operatorname{Spec}P$, both are the degree-two scheme of isotropic
lines in $\langle y_1,\ldots,y_r\rangle^{\perp_{b_f}}$.
Thus $E_0\to\operatorname{Spec}(B/I)$ is birational, and in
characteristic zero it is a resolution proving rational singularities
of $B/I$.  A Gorenstein variety with rational singularities is canonical.
In fact this resolution is crepant in every characteristic.  The vector
bundle formula gives, with pullbacks understood,
\[
 \omega_{E_0}=\omega_Q\otimes(\det E)^{-r}
             =\mathcal O_Q(-r)\otimes\mathcal O_Q(r)
             =\mathcal O_{E_0},
\]
and the hypersurface $B/I$ also has trivial ungraded canonical sheaf.
Their relative canonical divisor is therefore exceptional and
principal.  Its defining rational function has divisor zero on the
normal affine target, hence is a unit there; its pullback divisor is
zero.  Thus the relative canonical divisor vanishes.
The weak-normality assertion
follows from the conductor description and the next proposition.
\end{proof}

\subsection{The quadratic conductor cover}
The additional normalization coordinate records an isotropic line.
This gives a geometric explanation of its degree and of the
characteristic-two distinction.

\begin{proposition}\label{sequelgeom:quadric-clifford}
Let $K$ be the fraction field of $P$.  At its generic point put
\[
 W=\langle y_1,\ldots,y_r\rangle^{\perp_{b_f}}\subset V_K.
\]
Then $W$ has dimension two, and the generic conductor cover is the
degree-two scheme of isotropic lines of $f|_W$.  Its coordinate algebra
is the even Clifford algebra of this binary quadratic form.  It is
separable if $\operatorname{char}k\ne2$ or $N$ is even, and purely
inseparable if $\operatorname{char}k=2$ and $N$ is odd.
\end{proposition}
\begin{proof}
The fibre of $E_0\to\operatorname{Spec}P$ is, by its defining
incidence equations, the quadric $\{f|_W=0\}\subset\mathbb P(W)$.
For generic $y_i$ the polar equations are independent and this is a
nonzero binary quadratic equation.  Thus it is finite of degree two;
the Stein algebra calculated above is its coordinate algebra.

In a basis $e_1,e_2$ write $f|_W=a u^2+buv+c v^2$.  The even
Clifford algebra has basis $1,\xi=e_1e_2$, with
\[
 \xi^2-b\xi+ac=0.
\]
Left multiplication by $\xi$ preserves $W$ and has matrix
\[
 M_\xi=\begin{pmatrix}b&c\\-a&0\end{pmatrix},\qquad
 M_\xi\begin{pmatrix}1\\z\end{pmatrix}
 =\begin{pmatrix}b+cz\\-a\end{pmatrix}.
\]
For an isotropic line, $a+bz+cz^2=0$, so the last vector is
$(b+cz)(1,z)^{\mathsf t}$. Thus its eigenvalue is $b+cz$, and
\[
 (b+cz)^2-b(b+cz)+ac=c(a+bz+cz^2)=0.
\]
The other chart gives the same algebra map.  This identifies the
isotropic-line cover with the even Clifford algebra; the assertion is
made over the generic field, where the binary equation is nonzero.

In characteristic different from two the polar form of $f$ is
nondegenerate.  In characteristic two, smoothness of $Q$ implies that
the polar radical has dimension zero when $N$ is even, and dimension
one when $N$ is odd; in the latter case $f$ is nonzero on that radical.
When the polar form is nondegenerate, a generic $W$ has nondegenerate
restricted binary form, so the cover is separable.  In the remaining
case, $W$ contains the polar radical.  Its restricted alternating
polar form is therefore zero, and its binary equation is purely
inseparable.  The degree remains two because the generic conductor
algebra is a field, as proved above.
\end{proof}

The conductor ideals in $R$ and $B$ are radical because $P$ and $B/I$
are domains.  If the generic quadratic extension is separable, the
square--cube and $p$-th-root argument used in
Theorem~\ref{sequelgeom:global-normalization} shows that $R$ is
geometrically weakly normal.  In the inseparable case, choose the
homogeneous generator $\tau$ of $B/R$.  Its image in the quadratic
conductor algebra satisfies $\bar\tau^2\in P$, so $\tau^2\in R$,
whereas $\tau\notin R$.  Thus $R$ is not weakly normal.  This argument
works over $k$ itself, as well as after extension.

\subsection{Discrepancies and Frobenius}
\begin{proof}[Proof of Theorem~\ref{sequelgeom:quadric-classification}]
\emph{The normal range and its discrepancies.}
The cone has singular locus exactly the vertex, of codimension $N-1$.
Theorem~\ref{exploregeom:threshold} therefore proves all integrality,
normality, component, and dimension assertions.  If $r\le N-3$, the
incidence calculation gives $\Gamma(Z_r,\mathcal O)=R$ and vanishing
of all higher cohomology.  In characteristic zero it is a resolution
with vanishing higher direct images, proving rational singularities.

In this normal range $E_0$ is the only exceptional divisor: the map
is an isomorphism off it, and its generic fibre over the vertex cylinder
is a quadric of dimension $N-r-2\ge1$.  The target is a Gorenstein
complete intersection with trivial canonical sheaf.  Hence the relative
canonical divisor is a multiple of $E_0$, and
\eqref{sequelgeom:incidence-canonical} determines that multiple:
\begin{equation}\label{sequelgeom:quadric-discrepancy}
 K_{Z_r}-\pi^*K_{T_r(X)}=(N-3-r)E_0.
\end{equation}
Indeed, $\mathcal O(E_0)=\mathcal O_Q(-1)$ has infinite order in the
Picard group, so the coefficient is determined by the canonical line
bundle.  The resolution is a log resolution since $E_0$ is smooth.
It is crepant when $r=N-3$, and all its exceptional discrepancies
are positive when $r\le N-4$. This proves the canonical and
terminal assertions.

\emph{Splittings from disjoint monomials.}
For the Frobenius statements, work first over an algebraic closure.
A smooth quadratic form is a sum of hyperbolic products
$x_1x_2+x_3x_4+\cdots$, with a possible final square when $N$ is odd.
Choose positive weights with initial monomial $x_1x_2$ for $f$.
Each polar equation has its own independent $y_i$-variables.  Giving
one of those variables a sufficiently large weight makes its initial
monomial a prescribed product $x_j y_{i,\ell}$ whenever $x_j$ occurs
in the polar form.  We may therefore choose pairwise disjoint initial
monomials for the $r+1$ equations, using $x_1,x_2$ first and one new
base coordinate for each polar equation.

If $r\le N-3$, choose an unused base coordinate $g$.  When $N$ is
odd in characteristic two, choose the polar-radical coordinate as
$g$; the required $r$ other base coordinates are still available.
The initial monomial of $g$ times the product of the defining equations
is squarefree.  The positive-weight Frobenius trace, multiplied by its
complementary monomial, consequently sends $g^{p-1}$ to a nonzero
constant in the complete-intersection quotient.  Rescaling gives a
map with value $1$.  Iteration gives the same assertion for
$g^{p^e-1}$.  Since $R_g$ is smooth, the localization criterion for
strong $F$-regularity now applies: denominators in a localized splitting
can be cleared and then removed with these splittings of powers of
$g$.  This proves geometric strong $F$-regularity in the normal range.
The construction takes place in the ambient polynomial ring and
descends through the complete-intersection equations.

At $r=N-2$, the same disjoint monomials exist if the polar form has
all $N$ coordinates, namely if the characteristic is different from
two or $N$ is even.  Their product is squarefree, so Fedder's trace
gives an $F$-splitting.  The descent to an arbitrary ground field is
formal.  For a finite-type $k$-algebra $A$, factor its Frobenius as
\[
 A\xrightarrow{\alpha}A^{(p)}:=A\otimes_{k,F_k}k
 \xrightarrow{\varphi}A,\qquad
 \alpha(a)=a\otimes1,\quad \varphi(a\otimes c)=a^pc.
\]
The relative Frobenius $\varphi$ is finite.  Its base change to an
algebraic closure is split, so faithfully flat descent makes it pure.
A finite pure inclusion over a noetherian ring splits.  Choose a
$p^{-1}$-linear map $s\colon k\to k$ with $s(1)=1$; then
$\beta(a\otimes c)=a\,s(c)$ retracts $\alpha$, since
$s(\lambda^pc)=\lambda s(c)$.  Composing $\beta$ with a retraction
of $\varphi$ splits the absolute Frobenius of $A$.
If the characteristic is two and $N$ is odd, $R$ is not weakly normal
by the preceding conductor argument, and hence cannot be $F$-pure.
Equivalently, Fedder's criterion fails directly: a term using the
radical square has a squared variable, while any other term of the
product of the $N-1$ defining equations uses base degree $N$ in only
$N-1$ nonradical coordinates and again has a squared variable.

\emph{Nonreducedness beyond the boundary.}
At $r=N-1$ the equations over the generic point of the vertex
cylinder reduce to one nonzero scalar times the square of the one
remaining base coordinate.  If the polar form is nondegenerate, the
generic $N-1$ linear polar equations leave a nonisotropic line.  In
odd dimension and characteristic two they leave the polar radical,
on which $f$ is nonzero.  In both cases the generic local ring has
length two over its residue field. This proves nonreducedness over $k$.
The projection $T_r(X)\to T_{N-1}(X)$ has a section, so its
coordinate-ring map is injective and the nilpotents persist for every
$r\ge N-1$.
\end{proof}

\begin{remark}\label{sequelgeom:quadric-scope}
The incidence resolution computes the normalization and canonical module
from the square-zero source equations, with their scheme structure.
The Clifford algebra in Proposition~\ref{sequelgeom:quadric-clifford}
is the even algebra of the binary quadratic form on the generic polar
orthogonal space $W$. Identifications with higher-rank Clifford algebras
or with nonreductive invariant rings would require further arguments.
\end{remark}

% Uniform extension of the square-zero source dimension argument.
\section{Square-zero sources of local complete intersections}
\label{sequelgeom:lci-section}

Let $X$ be a geometrically integral local complete intersection of
finite type over $k$, of dimension $d$.  The excess dimension of the
relative tangent space is measured by the closed sets
\[
 \Sigma_j=\{x\in X:\dim_{\kappa(x)}
          (\Omega^1_{X/k}\otimes\kappa(x))\ge d+j\},\qquad j\ge1.
\]
These are the appropriate Fitting loci of $\Omega^1_{X/k}$.  Locally,
if $X$ has codimension $c$ in a smooth ambient scheme, $\Sigma_j$ is
the locus where the Jacobian has rank at most $c-j$.  Define
\[
 c_j=\operatorname{codim}_{X_{\overline k}}(\Sigma_j)_{\overline k},
 \qquad c_j=\infty\text{ if }\Sigma_j=\varnothing.
\]
Only finitely many of these loci are nonempty.  The tangent-space
definition and the ranks are understood relatively over $k$; their
geometric codimensions are unchanged by further field extension.

At a point where the tangent space has excess dimension $j$, each of
the $r$ tangent vectors gains $j$ coordinates. The total gain $rj$
competes with the codimension $c_j$ of that locus. The integer
\[
 \delta_r=\min_{j\ge1}(c_j-rj)
\]
therefore controls the result: $\delta_r\ge0$ gives a local complete
intersection, $\delta_r\ge1$ gives integrality, and $\delta_r\ge2$
gives normality. We set $\delta_r=\infty$ when $X$ is smooth.

\begin{theorem}\label{sequelgeom:lci-thresholds}
For $r\ge1$, put $E=(r+1)d$ and let $T_r(X)$ be the scheme of points
with values in $k[\epsilon_1,\ldots,\epsilon_r]/(\epsilon)^2$.
Then:
\begin{enumerate}
\item $T_r(X)$ is a local complete intersection if and only if
$c_j\ge rj$ for every $j$.  In this case it is geometrically pure of
dimension $E$.
\item $T_r(X)$ is geometrically integral if and only if
$c_j>rj$ for every $j$.  In particular it is then a local complete
intersection.
\item $T_r(X)$ is geometrically normal if and only if
$c_j\ge rj+2$ for every $j$.
\item If all $c_j\ge rj$ and at least one equality occurs, the
scheme $T_r(X)$ is geometrically reducible. Every component other than the
principal component is generically nonreduced after algebraic closure.
\item If some $c_j<rj$, $T_r(X)$ is not geometrically equidimensional.
\end{enumerate}
In the integral range, its geometric nonsmooth locus has codimension
\begin{equation}\label{sequelgeom:lci-singular-codimension}
 \operatorname{codim}_{T_r(X)_{\overline k}}
       \operatorname{Sing}(T_r(X)_{\overline k})
 =\min_{j\ge1}(c_j-rj),
\end{equation}
with value $\infty$ if $X$ is smooth.
\end{theorem}

\begin{proof}
\emph{Dimensions of the rank strata.}
Work first over an algebraic closure.  On a local presentation by a
regular sequence $f_1,\ldots,f_c$ in a smooth $N$-dimensional ambient
scheme, where $N-c=d$, the equations are
\begin{equation}\label{sequelgeom:lci-source-equations}
 f_a(x)=0,\qquad
 \sum_{b=1}^{N}\frac{\partial f_a}{\partial x_b}(x)y_{ib}=0
 \quad(1\le a\le c,\ 1\le i\le r).
\end{equation}
One may take \emph{\'etale} coordinates in the ambient scheme; the
calculation and all the conclusions are local over $X$, so a global
regular sequence is unnecessary.

On the locus where the Jacobian rank is exactly $c-j$, the projection
$T_r(X)\to X$ is a vector bundle of rank $r(d+j)$.  A locally closed
piece $W$ of that locus therefore has inverse image of dimension
\begin{equation}\label{sequelgeom:lci-dimension}
 \dim W+r(d+j)=E-\operatorname{codim}_X W+rj.
\end{equation}
Over $X_{\rm sm}$ the scheme $T_r(X)$ is a vector bundle of rank $rd$. Its
closure is the integral principal component of dimension $E$.
Every component of $T_r(X)$ has dimension at
least $E$, since~\eqref{sequelgeom:lci-source-equations} gives
$c(r+1)$ equations in a smooth ambient scheme of dimension $N(r+1)$.

Taking the finite rank stratification in~\eqref{sequelgeom:lci-dimension}
shows that the inverse image of the nonsmooth locus has dimension
\begin{equation}\label{sequelgeom:lci-stratum-maximum}
 E-\min_{j\ge1}(c_j-rj).
\end{equation}
If the generic rank on a component of $\Sigma_j$ is smaller than
$c-j$, that component also occurs in some later $\Sigma_h$, with
$h>j$. Its contribution is therefore included in the minimum with
its full tangent-space excess. Thus all components have dimension $E$ exactly when
all $c_j\ge rj$.  The local defining equations then have their
expected height and form a regular sequence, proving the positive
direction of the local-complete-intersection assertion.

\emph{Integrality and the intersection of components.}
If every inequality is strict, the nonsmooth inverse image has
dimension less than $E$ and cannot contain a component.  The whole
scheme is irreducible, Cohen--Macaulay, and generically smooth. It is
therefore reduced and integral.  Conversely, if $c_j\le rj$ for
some $j$, the proper closed nonsmooth inverse image has dimension
at least $E$.  It cannot lie in the principal component, so another
component occurs.  This proves the integral criterion and the
reducibility assertion at equality.

If an inequality is reversed, the principal component still has
dimension $E$, while a component over the nonsmooth locus has larger
dimension.  These components meet.  Indeed, simultaneous multiplication
of all tangent vectors by a scalar preserves each irreducible
component; letting that scalar tend to zero puts a point of the
zero section in the component.  The entire zero section belongs to
the principal component, by density of $X_{\rm sm}$ in $X$.
A local complete intersection is locally equidimensional, so the
intersection of components of unequal dimension cannot be a local
complete intersection.  This proves the converse in part~(1), as
well as part~(5).

\Needspace{5\baselineskip}
\emph{Normality and nilpotents at the boundary.}
In the equidimensional range, the nonsmooth locus of $T_r(X)$ is
exactly the inverse image of $\operatorname{Sing}X$.  The forward
inclusion follows because a tangent bundle over a smooth base is
smooth.  For the reverse inclusion, at a point of $\Sigma_1$ the
first $c$ Jacobian rows in~\eqref{sequelgeom:lci-source-equations}
are dependent; the other $rc$ rows cannot restore full rank
$c(r+1)$.  This gives~\eqref{sequelgeom:lci-singular-codimension}.
Since an integral local complete intersection satisfies $S_2$,
Serre's criterion proves the normality threshold in the integral
range.  In the other ranges a vertical component meets the principal
component, so normality is impossible.

Finally suppose all inequalities are weak and an equality occurs.
Every nonprincipal component lies over $\operatorname{Sing}X$ and
has dimension $E$.  At its generic point the same Jacobian rank
deficiency persists.  If that component were generically reduced,
its generic local ring would be a field, and over the algebraically
closed ground field its generic point would be smooth.  This
contradicts the rank calculation.  Hence each such component is
generically nonreduced.  The entire proof uses geometric rank strata
and applies after every field extension, giving the stated scopes.
\end{proof}

\begin{remark}\label{sequelgeom:lci-nilpotent-scope}
The assertion of generic nonreducedness concerns the equidimensional
boundary $c_j\ge rj$ with equality. When some $c_j<rj$, the dimension
argument gives components of excess dimension. Nonreducedness in this
range requires an additional argument, such as retraction to a
previously established nonreduced tangent fibre power in
Theorem~\ref{exploregeom:threshold}.
\end{remark}

\clearpage
\part{The Cayley Hessian surface}
\label{reader:part-k3}
All geometric statements below are over $\mathbb C$ unless a different field is
specified. The polynomial and rational identities have rational coefficients.

\section{Permanent cofactor geometry and an elliptic descent}\label{explore:permanent-section}
\subsection{The cofactor map and its normalization}

Write a $4\times4$ matrix by rows $a,b,c,d$. Define the symmetric matrix
$B(a,b)$ by $B_{ii}=0$ and
\[
 B_{ij}=a_kb_\ell+a_\ell b_k
 \quad\text{if }\{i,j,k,\ell\}=\{1,2,3,4\}.
\]
If $P_j(a,b,c)$ is the permanent obtained by deleting column $j$ from the
first three rows, then
\begin{equation}\label{ep:full-cofactor}
 (P_1,P_2,P_3,P_4)^t=B(a,b)c^t,
 \qquad \per_4(a,b,c,d)=cB(a,b)d^t.
\end{equation}
Thus the four-cofactor zero scheme is the kernel scheme
$B(a,b)c^t=0$ in twelve variables. The matrix $B$ makes its rank strata
accessible through a quartic surface.

On the open set $A=\prod_i a_i\ne0$, put $z_i=b_i/a_i$ and
$D_a=\diag(a_1,a_2,a_3,a_4)$. If $e_j$ denotes the elementary symmetric
polynomial of degree $j$ in the $z_i$, set
\[
 H(z)=\operatorname{Hess}(e_3)=
 \begin{pmatrix}
 0&z_3+z_4&z_2+z_4&z_2+z_3\\
 z_3+z_4&0&z_1+z_4&z_1+z_3\\
 z_2+z_4&z_1+z_4&0&z_1+z_2\\
 z_2+z_3&z_1+z_3&z_1+z_2&0
 \end{pmatrix},\qquad Q=e_1e_3-4e_4.
\]
Then
\begin{equation}\label{ep:normalization}
 B(a,b)=A D_a^{-1}H(z)D_a^{-1},\qquad
 \det H=-4Q,
 \qquad Bc^t=0\ \Longleftrightarrow\ H(z)(c_i/a_i)_i=0.
\end{equation}
The determinant defines the quartic $Y=V(Q)\subset\mathbb P^3$.
The cokernel of $H$ also records the kernel directions over $Y$: its
one-dimensional quotients form the incidence surface studied next.

\subsection{The incidence surface and the Coble involution}

The quartic has fourteen nodes, but only ten lie on the rank-two locus.
This distinction determines which nodes the incidence construction resolves.

\begin{proposition}\label{ep:rank-strata}
The projective rank-at-most-two scheme of $H$ consists of ten reduced points:
\[
 [e_i-e_j]\quad(i<j),\qquad
 \text{the four coordinate permutations of }[(-1,1,1,1)].
\]
The affine ideal of the rank-at-most-one scheme is
$(z_1,z_2,z_3,z_4)^2$. The remaining four nodes of $Y$ are the coordinate
points $[e_i]$, at which $H$ has rank three.
\end{proposition}

\begin{proof}
Put $S=\sum z_i$, $L_i=S-2z_i$ for $1\le i\le4$, and $L_5=-2S$.
The change of coordinates identifies $\mathbb P^3$ with $\sum_{i=1}^5L_i=0$,
and
\begin{equation}\label{ep:sylvester}
 \sum_{i=1}^4L_i^3+\tfrac14 L_5^3=-24e_3(z).
\end{equation}
Consequently $H$ is, up to invertible changes and a nonzero scalar, the
restriction of
\[
 \diag(L_1,L_2,L_3,L_4,L_5/4)
 \quad\text{to}\quad \sum L_i=0.
\]
If exactly $k>0$ of its diagonal entries vanish, the radical of this restricted
form has dimension $k-1$. If none vanish, its radical has dimension at most one.
Hence rank two occurs precisely at the ten pentahedral vertices where three
$L_i$ vanish. Transforming these vertices back gives the displayed points.

At a vertex the first-order normal form of the residual $2\times2$ block is
\[
 \begin{pmatrix}\ell_1+\ell_3&\ell_3\\
 \ell_3&\ell_2+\ell_3\end{pmatrix},
\]
up to invertible scalars. Its three entries are independent local coordinates.
Thus the $3\times3$ minors cut out a reduced point at each vertex.

For the rank-one ideal, principal minors give $(z_i+z_j)^2$ for all $i<j$.
Other $2\times2$ minors give $(z_i+z_k)(z_j+z_k)$ for distinct $i,j,k$.
In the quotient by these minors, the first relations imply
$2z_iz_j=-z_i^2-z_j^2$; substitution in the second relations gives
$z_i^2+z_j^2=0$. Using three distinct indices yields $z_i^2=0$ and then
$z_iz_j=0$. Conversely every minor is quadratic. This proves the asserted
ideal, in fact over every field of characteristic different from two.

The ordinary nodes of the Cayley Hessian are the ten pentahedral vertices and
the four nodes inherited from the Cayley cubic; the latter are $[e_i]$ in
these coordinates \cite[\S3.1]{DvG}. Substitution in $H$ gives rank three.
\end{proof}

A one-dimensional quotient of $\coker H(z)$ is represented by a nonzero
row $y$, modulo scalar, satisfying $yH(z)=0$. Since $H$ is symmetric, the
corresponding relative projectivization, or length-one Quot scheme, is
\begin{equation}\label{ep:incidence}
 \Gamma=\{([z],[y])\in\mathbb P^3\times\mathbb P^3:H(z)y=0\}.
\end{equation}
On the chart $y_1=1$, the equations are $H(z)(1,y_2,y_3,y_4)^t=0$.
On an overlap with $y_j\ne0$, divide every $y$-coordinate by $y_j$.
These transition maps preserve $z$ and include the projective-line fibres
over the rank-two locus.

\begin{proposition}\label{ep:incidence-resolution}
The first projection $\Gamma\to Y$ replaces each of the ten rank-two nodes
by a projective line and is an isomorphism over the rank-three locus.
The surface $\Gamma$ is a complete intersection of four divisors of type
$(1,1)$ and has exactly four ordinary nodes, at $([e_i],[e_i])$.
Interchanging its two factors induces on $Y$ the rational involution
\begin{equation}\label{ep:kappa}
 \kappa([z])=
 \left[\frac{z_1}{S-2z_1}:\frac{z_2}{S-2z_2}:
       \frac{z_3}{S-2z_3}:\frac{z_4}{S-2z_4}\right].
\end{equation}
\end{proposition}

\begin{proof}
The fibres of the first projection are $\mathbb P(\ker H(z))$.
Proposition~\ref{ep:rank-strata} gives the stated fibres, so every component
has dimension two and the four bilinear equations form a complete intersection.
Polarization of the cubic gives
\[
 H(z)y=H(y)z,
 \qquad
 \operatorname{Jac}(H(z)y)=[\,H(y)\mid H(z)\,].
\]
At a point where either matrix has rank three, the relevant projection is
locally an isomorphism to the corresponding rank-three open subset of $Y$.
The only singularities there are therefore the four coordinate nodes.

If both matrices have rank two, use the Sylvester coordinates from
\eqref{ep:sylvester}. A vertex with nonzero coordinates indexed by $a,b$ has
kernel the line defined by $L_a=L_b=0$. Two vertices are incident only when
their two index sets are disjoint. Their kernel spaces then have zero
intersection, since a vector in both would be supported in one coordinate
and have coordinate sum zero. Hence the displayed Jacobian has rank four.
This proves smoothness above all ten rank-two nodes. The disjoint pairs of
two-element index sets give all thirty ordered vertex--vertex incidences.

Writing $L_i=S-2z_i$ and $L=\prod_{i=1}^4L_i$, direct multiplication gives
\begin{equation}\label{ep:kernel-identity}
 H(z)\left(\frac{z_i}{L_i}\right)_i
       =\frac{2Q(z)}{L}(L_i)_i.
\end{equation}
Thus \eqref{ep:kappa} is the kernel line on a dense open subset of $Y$.
Interchange of factors is an involution, so this also proves $\kappa^2=1$.
\end{proof}

Figure~\ref{ep:incidence-figure} separates the two kinds of node. The fibre
dimension detects the ten nodes resolved by $\Gamma\to Y$; the four
rank-three nodes require a further resolution.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \draw[rounded corners,draw=inkBlue!35,fill=paleBlue] (0,0) rectangle (4.5,4.6);
 \draw[rounded corners,draw=inkBlue!35,fill=paleBlue] (4.85,0) rectangle (9.35,4.6);
 \draw[rounded corners,draw=inkBlue!35,fill=paleBlue] (9.7,0) rectangle (14.2,4.6);
 \node[align=center] at (2.25,4.15) {Smooth point of $Y$\\$\rank H=3$};
 \node[align=center] at (7.1,4.15) {Ten pentahedral nodes\\$\rank H=2$};
 \node[align=center] at (11.95,4.15) {Four coordinate nodes\\$\rank H=3$};
 \fill[inkBlue] (2.25,2.55) circle (2.2pt);
 \node[above=3pt] at (2.25,2.55) {$\mathbb P(\ker H)=\mathbb P^0$};
 \draw[very thick,inkBlue] (7.1,2.55) ellipse (1 and .24);
 \node[above=5pt] at (7.1,2.65) {$\mathbb P(\ker H)=\mathbb P^1$};
 \node[below=2pt,text=softGreen] at (7.1,2.25) {$\Gamma$ is smooth here};
 \fill[warmRed] (11.95,2.55) circle (2.2pt);
 \node[above=3pt] at (11.95,2.55) {$([e_i],[e_i])\in\Gamma$};
 \node[below=2pt,text=warmRed] at (11.95,2.45) {ordinary node};
 \draw[->,thick,inkBlue] (2.25,2.15)--(2.25,1.15);
 \draw[->,thick,inkBlue] (7.1,1.95)--(7.1,1.15);
 \draw[->,thick,warmRed] (11.95,1.95)--(11.95,1.15);
 \fill[inkBlue] (2.25,.95) circle (2.2pt);
 \fill[inkBlue] (7.1,.95) circle (2.2pt);
 \fill[warmRed] (11.95,.95) circle (2.2pt);
 \node[below=5pt,align=center] at (2.25,.95) {local isomorphism};
 \node[below=5pt,align=center] at (7.1,.95) {$\mathbb P^1$ contracts to the node};
 \node[below=5pt,align=center] at (11.95,.95) {local isomorphism};
\end{tikzpicture}
\caption{The projection $\Gamma\to Y$ has fibre $\mathbb P(\ker H(z))$.
The rank-two fibres resolve ten nodes because the incidence surface is
smooth along those fibres. At the four coordinate nodes the kernel is
one-dimensional, so the projection preserves the node. Resolving these
four remaining points gives $\widetilde Y$.}
\label{ep:incidence-figure}
\end{figure}

\begin{corollary}\label{ep:coble}
Let $\widetilde Y$ be the minimal resolution of $Y$. The involution $\kappa$
lifts to $\widetilde Y$, and its quotient is a smooth rational Coble surface
$S_C$. The branch divisor is a union of four disjoint rational curves of
self-intersection $-4$, and
\[
 \Aut(S_C)\cong
 ((\mathbb Z/2)* (\mathbb Z/2)* (\mathbb Z/2)* (\mathbb Z/2))\rtimes S_4.
\]
The Coble and automorphism statements also hold over an algebraically closed
field of characteristic different from two and three.
\end{corollary}

\begin{proof}
Equation~\eqref{ep:sylvester} identifies the cubic's Sylvester parameters as
$(1,1,1,1,1/4)$. The classical Hessian involution is
$[L_i]\mapsto[1/(\lambda_iL_i)]$. On the Hessian,
$\sum_{i=1}^4L_i^{-1}=2/S$; applying the inverse linear change shows that
this is \eqref{ep:kappa}. Allcock--Dolgachev prove that the lifted
involution fixes precisely the exceptional curves over the new nodes, and
that their images are disjoint $(-4)$-curves \cite[\S2]{AD}.
Here the new nodes are the four coordinate nodes. Their Lemma~2.2 identifies
the quotient as Coble, and Theorem~4.4 gives the displayed automorphism group,
since $1/4\ne1$. Their field hypothesis is algebraic closure and
characteristic different from two and three.
\end{proof}

\subsection{A rational elliptic surface below the K3 pencil}

The same quartic carries an elliptic pencil whose equation descends under
$t\mapsto t^{-1}$. We first compute the residual plane cubic, then use the
invariant parameter $v=t+t^{-1}$ to identify the rational elliptic surface.

Consider the pencil of planes through the coordinate line $z_1=z_2=0$.
Substituting $(z_1,z_2,z_3,z_4)=(r,tr,x,y)$ gives $Q=rC$, where
\begin{equation}\label{ep:residual-cubic}
 C=(1+t)xy(x+y)+r\{t(x^2+y^2)+(1+t^2)xy\}
                 +r^2t(1+t)(x+y).
\end{equation}
On $x+y\ne0$ put $u=r/(x+y)$ and
\[
 D=(1+t)+(t-1)^2u,\qquad
 P(u,t)=(1+t)D\{1+(1+t)u+4tu^2\}.
\]
The residual cubic is birational over $\mathbb C(t)$ to
\begin{equation}\label{ep:pencil-model}
 w^2=P(u,t),\qquad
 [z]=\left[u:tu:\frac{1+w/D}{2}:\frac{1-w/D}{2}\right].
\end{equation}
On the corresponding dense open set the inverse is
\[
 t=z_2/z_1,\qquad u=z_1/(z_3+z_4),\qquad
 w=D(z_3-z_4)/(z_3+z_4).
\]
The identity
$Q(u,tu,(1+w/D)/2,(1-w/D)/2)=u(P-w^2)/(4D)$ checks the map.
The cubic discriminant is
$256t^4(t+1)^4(t^2-14t+1)$, so its generic fibre is smooth.

\begin{proposition}\label{ep:rational-elliptic}
The pencil \eqref{ep:pencil-model} is the quadratic base change, under
$v=t+t^{-1}$, of the rational elliptic surface with Weierstrass equation
\begin{equation}\label{ep:weierstrass}
 y^2=x^3+(v+2)^2x^2+8v(v^2-4)x+16(v^2-4)^2.
\end{equation}
Its singular fibres are
\[
 \begin{array}{c|rrrr}
 v&\infty&2&14&-2\\\hline
 \text{fibre}&I_6&I_2&I_1&III.
 \end{array}
\]
Over $\mathbb C(v)$ its Mordell--Weil group is $\mathbb Z\oplus\mathbb Z/2$.
The sections
\[
 T=(-4(v+2),0),\qquad P_0=(0,4(v^2-4))
\]
have order two and infinite order, respectively. This statement does not
assert that $P_0$ generates the free summand.
\end{proposition}

\begin{proof}
Use the coordinate substitution
\begin{equation}\label{ep:basechange-map}
 v=t+t^{-1},\qquad X=(t+1)u,\qquad Z=(t+1)w/t.
\end{equation}
It gives, without a quadratic twist,
\begin{align}
 Z^2&=((v+2)+(v-2)X)((v+2)+(v+2)X+4X^2)\label{ep:descended-cubic}\\
 &=4(v-2)X^3+(v+2)^2X^2+2v(v+2)X+(v+2)^2.\nonumber
\end{align}
Now $x=4(v-2)X$ and $y=4(v-2)Z$ give \eqref{ep:weierstrass}.
The three standard invariants are
\begin{align*}
 c_4&=16(v+2)(v^3-18v^2+60v+8),\\
 c_6&=-64(v-10)(v+2)^2(v^3-18v^2+60v-88),\\
 \Delta&=2^{16}(v-14)(v-2)^2(v+2)^3.
\end{align*}
The equation has coefficients of degrees at most $2,4,6$. At infinity use
$s=1/v$, $x_s=s^2x$, $y_s=s^3y$. Then $c_{4,s}$ is a unit and
$\operatorname{ord}_{s=0}\Delta_s=6$. At $v=2,14$, $c_4$ is a unit with
discriminant orders two and one. At $v=-2$ the orders of $c_4,c_6,\Delta$
are $1,2,3$. These valuations prove local minimality and the four stated
Kodaira types \cite[\S4, Table~1]{SS}. The fundamental line bundle is
$\mathcal O_{\mathbb P^1}(1)$, so the relatively minimal elliptic surface
is rational \cite[\S8]{SS}.

Its Picard number is ten. The reducible-fibre root lattices are
$A_5,A_1,A_1$, so Shioda--Tate gives
\[
 \rank E(\mathbb C(v))=10-2-(5+1+1)=1
 \qquad\text{\cite[Corollary~6.13]{SS}}.
\]
Both displayed sections satisfy the equation. In characteristic zero,
torsion injects into the component group of an additive fibre
\cite[Lemma~7.8]{SS}; the type-$III$ component group has order two.
Thus $T$ accounts for all torsion. Since $P_0$ has nonzero $y$-coordinate,
it is neither the identity nor $T$, and has infinite order.
\end{proof}

The four singular fibres downstairs determine all six upstairs.
Figure~\ref{ep:elliptic-basechange-figure} displays the ramification and the
resulting Kodaira types.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[anchor=west,text=inkBlue] at (0,3.4) {K3 pencil over $\mathbb P^1_t$};
 \node[anchor=west,text=inkBlue] at (0,-.65) {Rational elliptic surface over $\mathbb P^1_v$};
 \draw[inkBlue!25] (0,2.1)--(14.5,2.1);
 \draw[inkBlue!25] (0,.5)--(14.5,.5);
 \node[align=center,fill=white] at (1.85,2.65) {$t=0,\ \infty$\\$I_6,\ I_6$};
 \node[align=center,fill=white] at (5.45,2.65) {$t=1$\\$I_4$};
 \node[align=center,fill=white] at (9.05,2.65) {$t=-1$\\$I_0^*$};
 \node[align=center,fill=white] at (12.65,2.65) {$t=7\pm4\sqrt3$\\$I_1,\ I_1$};
 \node[align=center,fill=white] at (1.85,.05) {$v=\infty$\\$I_6$};
 \node[align=center,fill=white] at (5.45,.05) {$v=2$\\$I_2$};
 \node[align=center,fill=white] at (9.05,.05) {$v=-2$\\$III$};
 \node[align=center,fill=white] at (12.65,.05) {$v=14$\\$I_1$};
 \draw[->,thick,inkBlue] (1.25,2.05)--(1.85,.6);
 \draw[->,thick,inkBlue] (2.45,2.05)--(1.85,.6);
 \draw[->,very thick,warmRed] (5.45,2.05)--(5.45,.6);
 \draw[->,very thick,warmRed] (9.05,2.05)--(9.05,.6);
 \draw[->,thick,inkBlue] (12.05,2.05)--(12.65,.6);
 \draw[->,thick,inkBlue] (13.25,2.05)--(12.65,.6);
 \node[fill=white,text=warmRed] at (5.45,1.32) {$e=2$};
 \node[fill=white,text=warmRed] at (9.05,1.32) {$e=2$};
 \node[fill=white,text=inkBlue] at (1.85,1.32) {$e=1$};
 \node[fill=white,text=inkBlue] at (12.65,1.32) {$e=1$};
\end{tikzpicture}
\caption{Quadratic base change $v=t+t^{-1}$. Only $t=1$ and $t=-1$
ramify. Their fibres change from $I_2$ to $I_4$ and from $III$ to $I_0^*$,
respectively; each unramified singular fibre has two inverse images.
The fibre Euler numbers upstairs sum to $6+6+4+6+1+1=24$.}
\label{ep:elliptic-basechange-figure}
\end{figure}

\begin{corollary}\label{ep:k3-fibres}
The minimal elliptic K3 model of \eqref{ep:pencil-model} has fibres
\[
 \begin{array}{c|rrrrrr}
 t&0&\infty&1&-1&7+4\sqrt3&7-4\sqrt3\\\hline
 \text{fibre}&I_6&I_6&I_4&I_0^*&I_1&I_1.
 \end{array}
\]
Its Mordell--Weil group over $\mathbb C(t)$ is again
$\mathbb Z\oplus\mathbb Z/2$.
\end{corollary}

\begin{proof}
The base change is ramified at $v=2,-2$. The valuations in the preceding
proof double there: $I_2$ becomes $I_4$ and $III$ becomes $I_0^*$; the
other fibres pull back without ramification. This also follows from
\cite[\S5, Table~3]{SS}. The Euler number is $24$.
The known Cayley Hessian has Picard number twenty
\cite[Proposition~3.2]{DvG}. Its reducible-fibre ranks are $5,5,3,4$, hence
Shioda--Tate gives rank one. The additive $I_0^*$ fibre forces torsion to
have exponent two. In the factorization \eqref{ep:descended-cubic}, the
quadratic factor has discriminant $(v+2)(v-14)$, which pulls back to
$(t+1)^2(t^2-14t+1)/t^2$. This is not a square in $\mathbb C(t)$, so the
visible two-torsion point is the only nonzero two-torsion point.
\end{proof}

\subsection{The Picard--Fuchs equation and its descent}

The row interchange $z_1\leftrightarrow z_2$ acts on the generic pencil by
\[
 (t,u,w)\longmapsto(t^{-1},tu,w/t).
\]
The invariant parameter is therefore $v=t+t^{-1}$. If $f(t)$ is a period
of $du/w$ along a locally transported cycle, the coordinate changes
\eqref{ep:basechange-map} and \eqref{ep:weierstrass} give
\[
 \frac{dx}{y}=\frac{dX}{Z}=t\,\frac{du}{w},\qquad g(v(t))=t f(t).
\]
Write the right side of \eqref{ep:weierstrass} as $F(x,v)$, so $y^2=F$,
and put
\[
 D_v=(v-14)(v^2-4),\qquad
 b_2=(v+2)D_v,\quad b_1=(v+2)D_v',\quad b_0=v^2-2v-12.
\]
Here $\partial_v$ differentiates while holding $x$ fixed. The differential
identity
\begin{equation}\label{ep:pf-primitive}
 (b_2\partial_v^2+b_1\partial_v+b_0)\frac{dx}{y}
       =d_x\left(\frac{R(x,v)}{y^3}\right)
\end{equation}
provides a direct Picard--Fuchs calculation. Its primitive is
$R=\sum_{j=0}^4R_jx^j$, where
\begin{align*}
 R_0&=128(v-2)^3(v+2)^3,\\
 R_1&=16(v-2)(v+2)^2(v^3-26v^2-4v-88),\\
 R_2&=4(v+2)(v^4-46v^3+4v^2-8v-32),\\
 R_3&=-24(v-2)(v+2)^2,\\
 R_4&=-2(v^2-2v-12).
\end{align*}
To check \eqref{ep:pf-primitive}, clear the denominator $4y^5$:
\[
 4b_0F^2-2b_1F_vF+b_2(3F_v^2-2F_{vv}F)
       =4FR_x-6F_xR.
\]
Both sides are polynomials in $x,v$, so this identity can be checked by
coefficient comparison. Integration around a closed transported cycle
annihilates the right side of \eqref{ep:pf-primitive}. Dividing by $b_2$
gives
\begin{equation}\label{ep:pf-v}
 g''+\frac{3v^2-28v-4}{(v-14)(v-2)(v+2)}g'
 +\frac{v^2-2v-12}{(v-14)(v-2)(v+2)^2}g=0.
\end{equation}
Equivalently,
\[
 (D_vg')'+\left(v-4-\frac4{v+2}\right)g=0.
\]
The local exponents are $(0,0)$ at $v=2,14$, $(-1/4,1/4)$ at $v=-2$,
and $(1,1)$ at infinity, as follows by substituting a Frobenius leading
term into \eqref{ep:pf-v}.

Finally, substitute $v=t+t^{-1}$ and $g=tf$. The chain rule yields
\begin{equation}\label{ep:pf-t}
 a_2f''+a_1f'+a_0f=0,
\end{equation}
where
\begin{align*}
 a_2&=t(t-1)(t+1)^2(t^2-14t+1),\\
 a_1&=5t^5-51t^4-56t^3+28t^2+27t-1,\\
 a_0&=4t^4-28t^3-36t^2+8t+4.
\end{align*}
Thus both equations govern periods of the elliptic fibres, with the
factor $t$ accounting for the change of differential.

\Needspace{22\baselineskip}
\subsection{Two Belyi maps and noncongruence}

\begin{proposition}\label{ep:belyi}
The $j$-invariant of \eqref{ep:weierstrass} is
\begin{equation}\label{ep:j}
 j(v)=\frac{(v^3-18v^2+60v+8)^3}{16(v-14)(v-2)^2}.
\end{equation}
The map $j/1728:\mathbb P^1_v\to\mathbb P^1$ is Belyi of degree nine,
with ramification partitions over $0,1,\infty$ equal to
\[
 (3^3),\qquad (2^4,1),\qquad(6,2,1).
\]
It factors as a degree-three map followed by the standard degree-three
level-two modular $j$-map:
\begin{equation}\label{ep:modular-factor}
 h=\frac{(v-14)(v-2)^2}{4},\qquad j=\frac{(h+16)^3}{h}.
\end{equation}
The corresponding subgroup of $\operatorname{PSL}_2(\mathbb Z)$ has index
nine and is noncongruence. The original $t$-pencil gives a degree-eighteen
Belyi map with partitions
\[
 (3^6),\qquad(2^9),\qquad(6,6,4,1,1),
\]
whose corresponding subgroup is also noncongruence.
\end{proposition}

\begin{proof}
The invariant computation above gives \eqref{ep:j}. Put
$R=v^3-18v^2+60v+8$. The factorizations
\begin{align*}
 j-1728&=
 \frac{(v-10)^2(v+2)(v^3-18v^2+60v-88)^2}
      {16(v-14)(v-2)^2},\\
 j'&=\frac{3(v-10)(v^3-18v^2+60v-88)R^2}
          {8(v-14)^2(v-2)^3}
\end{align*}
give the asserted ramification. All displayed roots are distinct except for
the stated powers, and their total ramification is $16=2\cdot9-2$.
Thus there are no further branch values. Since
$R=(v-14)(v-2)^2+64$, the factorization \eqref{ep:modular-factor} follows.
The cubic map $h(v)$ has critical points $2,10$ and critical values $0,-64$.
Its level-two interpretation also follows from the visible two-torsion point:
after $\xi=x+4(v+2)$ the equation becomes
\[
 y^2=\xi\{\xi^2+(v+2)(v-10)\xi+64(v+2)\},
\]
which is an elliptic curve with a marked cyclic subgroup of order two.

The ramification over $0$ divides three and that over $1$ divides two.
Therefore the cover is an orbifold cover of the modular $j$-line and defines
a subgroup of $\operatorname{PSL}_2(\mathbb Z)$ of index nine. Its cusp widths
are $6,2,1$. If it were congruence, Wohlfahrt's theorem would force its
level to be six \cite[Theorem~2]{Wohlfahrt}; see also the precise projective
formulation in \cite[Remark~8]{KSV}. The quotient by the principal
projective subgroup of level six has order
\[
 \tfrac12\,6^3(1-2^{-2})(1-3^{-2})=72.
\]
Our subgroup would have image of order eight. A width-one cusp forces this
image to contain a conjugate of
$T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$,
whose image modulo six has order six. This contradicts Lagrange's theorem.

Finally, the map $t\mapsto t+t^{-1}$ is branched over $v=2,-2$.
The former is the pole of order two and the latter is the unramified point
above $j=1728$. This gives the degree-eighteen partitions. If the new subgroup
were congruence, its cusp widths would force level twelve. The principal
projective quotient has order
$\tfrac12\,12^3(1-2^{-2})(1-3^{-2})=576$, so the subgroup image would have
order $32$. Its width-one cusp would require an element of order twelve,
again impossible. Here the finite quotient is
$\operatorname{SL}_2(\mathbb Z/N)/\{\pm I\}$; this specifies the convention
when $N$ is composite.
\end{proof}

% Sequel body module. All identities are over Q; geometric assertions are
% stated in characteristic zero. Frozen manuscript and register are untouched.
\section{The two elliptic pencils and the Coble quotient}
\label{sp:coble-section}

Let \(S\) be the minimal resolution of
\(Y=V(Q)\), where \(Q=e_1e_3-4e_4\).
The kernel of the normalized cofactor matrix gives the rational
involution
\begin{equation}\label{sp:kernel-involution}
 \begin{gathered}
 \kappa[z_1:z_2:z_3:z_4]
 =\left[\frac{z_1}{s_z-2z_1}:\frac{z_2}{s_z-2z_2}:
        \frac{z_3}{s_z-2z_3}:\frac{z_4}{s_z-2z_4}\right],\\
 s_z=z_1+z_2+z_3+z_4.
 \end{gathered}
\end{equation}
It extends to the classical Coble involution on \(S\).
We use the parameters of the two elliptic pencils exchanged by
this involution as coordinates. Their symmetric functions give the
invariant ring and a rational parametrization of the quotient. The Coble
surface and its elliptic configurations are classical; in particular
Dolgachev treats this parameter in \cite[Section~5.5]{DolgachevSalem}.
The formulas below identify those structures on the cofactor model.

\subsection{A symmetric model for the two pencil parameters}

On a dense open subset, normalize \(z_3+z_4=1\) and write
\begin{equation}\label{sp:old-elliptic-chart}
 [z]=\left[u:tu:\frac{D+w}{2D}:\frac{D-w}{2D}\right],
 \qquad D=1+t+(t-1)^2u.
\end{equation}
The equation of \(Y\) becomes
\begin{equation}\label{sp:old-elliptic-equation}
 w^2=(1+t)D\{1+(t+1)u+4tu^2\}.
\end{equation}
Here \(t=z_2/z_1\) is the base coordinate of the coordinate-line
elliptic pencil. Let \(q=t\circ\kappa\) be the base coordinate of its
image under \(\kappa\).

\begin{proposition}\label{sp:two-pencil-model}
Over \(\mathbb Q\), the K3 surface \(S\) is birational to
\begin{equation}\label{sp:symmetric-double-cover}
 \eta^2=(t+q)(t+1)(q+1)
       \bigl[(t+q)(tq+t+q+1)-8tq\bigr].
\end{equation}
The two projections to \(t\) and \(q\) are the two elliptic pencils,
and the Coble involution is
\[
                  (t,q,\eta)\longmapsto(q,t,\eta).
\]
The comparison with \eqref{sp:old-elliptic-chart} is
\begin{align}
 q&=\frac{t\{1+(t-1)u\}}{1-(t-1)u},&
 \eta&=\frac{2t(t-1)w}{\{1-(t-1)u\}^2},
 \label{sp:two-pencil-forward}\\
 u&=\frac{q-t}{(t-1)(t+q)},&
 w&=\frac{2t\eta}{(t-1)(t+q)^2}.
 \label{sp:two-pencil-inverse}
\end{align}
In homogeneous coordinates, the map back to the original quartic is
\begin{equation}\label{sp:two-pencil-quartic-map}
 \begin{aligned}
 [z]=\bigl[&2(q-t)(q+1):2t(q-t)(q+1):\\
           &(t-1)(t+q)(q+1)+\eta:
             (t-1)(t+q)(q+1)-\eta\bigr].
 \end{aligned}
\end{equation}
These formulas are rational maps; each displayed inverse is used on
the dense open set where its denominators are nonzero.
\end{proposition}

\begin{proof}
Substitute \eqref{sp:old-elliptic-chart} in
\eqref{sp:kernel-involution}. Renormalizing the last two coordinates
to have sum one gives
\[
 \begin{aligned}
 t'&=\frac{t\{1+(t-1)u\}}{1-(t-1)u},\\
 u'&=-\frac{u\{1-(t-1)u\}}{1+(t+1)u},&
 w'&=\frac{w\{1+(t-1)u\}}{1+(t+1)u}.
 \end{aligned}
\]
The first formula is \(q=t'\). Solving it for \(u\) and setting
\(\eta=w(t+q)^2(t-1)/(2t)\) gives
\eqref{sp:two-pencil-inverse}. Substitution into
\eqref{sp:old-elliptic-equation} gives
\eqref{sp:symmetric-double-cover}. The same displayed action sends
\(q\) back to \(t\) and fixes \(\eta\). Finally, clearing the common
denominator in \eqref{sp:old-elliptic-chart} gives
\eqref{sp:two-pencil-quartic-map}. These calculations also verify the
inverse identities, so the maps are birational.
\end{proof}

\subsection{The invariant ring and its rational parametrization}

The symmetry now determines the quotient algebra. Put \(\sigma=t+q\)
and \(\pi=tq\). The branch polynomial in
\eqref{sp:symmetric-double-cover} is
\[
 G(\sigma,\pi)=
 \sigma(\pi+\sigma+1)
          \{\sigma(\sigma+1)+(\sigma-8)\pi\}.
\]

\begin{proposition}\label{sp:coble-invariant-ring}
Let
\[
 A=\mathbb Q[t,q,\eta]/(\eta^2-G(t+q,tq)).
\]
Its invariant ring and anti-invariant module are
\begin{equation}\label{sp:full-coble-invariants}
 B=A^{\langle\kappa\rangle}
 =\mathbb Q[\sigma,\pi,\eta]/(\eta^2-G(\sigma,\pi)),
 \qquad A^-= (t-q)B.
\end{equation}
The quotient map is finite and free of degree two:
\begin{equation}\label{sp:finite-coble-cover}
 A\simeq B[T]/(T^2-\sigma T+\pi),
 \qquad T\longmapsto t,\quad q=\sigma-t.
\end{equation}
In the basis \(1,T\), its trace pairing is
\[
 \begin{pmatrix}2&\sigma\\ \sigma&\sigma^2-2\pi\end{pmatrix},
 \qquad \det=\sigma^2-4\pi.
\]
The invariant function field is rational over \(\mathbb Q\).
Explicitly, set \(r=\eta/(\pi+\sigma+1)\) and
\(\delta=r^2-\sigma^2+8\sigma\). Then
\begin{equation}\label{sp:coble-rational-parametrization}
 \pi=\frac{(\sigma+1)(\sigma^2-r^2)}{\delta},
 \qquad
 \eta=\frac{8r\sigma(\sigma+1)}{\delta},
 \qquad \operatorname{Frac}(B)=\mathbb Q(\sigma,r).
\end{equation}
\end{proposition}

\begin{proof}
The algebra \(A\) is free with basis \(1,\eta\) over
\(\mathbb Q[t,q]\), and \(\kappa\) fixes \(\eta\). Symmetric
polynomials in \(t,q\) are polynomials in \(\sigma,\pi\), while
anti-symmetric polynomials are \((t-q)\) times symmetric polynomials.
This proves \eqref{sp:full-coble-invariants} in all degrees.
Eliminating \(q=\sigma-t\) gives \(t^2-\sigma t+\pi=0\), hence
\eqref{sp:finite-coble-cover}. The trace identities
\[
 \operatorname{Tr}(1)=2,\qquad
 \operatorname{Tr}(T)=\sigma,\qquad
 \operatorname{Tr}(T^2)=\sigma^2-2\pi
\]
give the stated pairing and its discriminant.

Dividing the quotient equation by \((\pi+\sigma+1)^2\) gives
\[
 r^2(\pi+\sigma+1)
       =\sigma\{\sigma(\sigma+1)+(\sigma-8)\pi\}.
\]
This equation is linear in \(\pi\). Solving it gives the first
formula in \eqref{sp:coble-rational-parametrization}, and then
\(\pi+\sigma+1=8\sigma(\sigma+1)/\delta\) gives the second.
\end{proof}

Figure~\ref{sp:two-pencil-quotient-figure} shows how exchanging the two
pencils becomes the quadratic extension
\(B\subset B[T]/(T^2-\sigma T+\pi)\).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \fill[paleBlue] (.5,.5) rectangle (4.55,4.55);
 \draw[->,inkBlue] (.5,.5)--(4.9,.5) node[right] {$t$};
 \draw[->,inkBlue] (.5,.5)--(.5,4.9) node[above] {$q$};
 \draw[warmRed,thick] (.6,.6)--(4.45,4.45);
 \node[rotate=45,text=warmRed,fill=paleBlue,inner sep=1pt]
       at (3.85,3.85) {$t=q$};
 \draw[inkBlue,very thick] (1.55,.55)--(1.55,4.5);
 \draw[softGreen,very thick] (.55,3.25)--(4.5,3.25);
 \draw[inkBlue,dashed,thick] (3.25,.55)--(3.25,4.5);
 \draw[softGreen,dashed,thick] (.55,1.55)--(4.5,1.55);
 \fill[inkBlue] (1.55,3.25) circle (2.5pt);
 \fill[inkBlue] (3.25,1.55) circle (2.5pt);
 \node[above left,fill=paleBlue,inner sep=2pt] at (1.55,3.25) {$(t,q)$};
 \node[below right,fill=paleBlue,inner sep=2pt] at (3.25,1.55) {$(q,t)$};
 \draw[<->,thick,warmRed] (1.85,3.35) to[bend left=30]
       node[above right] {$\kappa$} (3.4,1.85);
 \node[align=center,font=\footnotesize] at (2.55,-.15)
       {The two pencils project to the two axes.\\
        The coordinate $\eta$ is fixed by $\kappa$.};
 \draw[->,thick,inkBlue] (5.2,2.5)--(6.4,2.5)
       node[midway,above] {quotient};
 \draw[rounded corners,draw=inkBlue!35,fill=paleBlue]
       (6.75,-1.1) rectangle (14.5,4.65);
 \node[anchor=north west,align=left,text width=7.3cm]
       at (7,4.4) {\textbf{Symmetric coordinates}\\[5pt]
       $\sigma=t+q,\quad \pi=tq$\\[7pt]
       $B=\mathbb Q[\sigma,\pi,\eta]/(\eta^2-G)$\\[7pt]
       $A=B\oplus(t-q)B$\\[7pt]
       $\displaystyle (t-q)^2=\sigma^2-4\pi$\\[7pt]
       The discriminant vanishes where the\\two pencil parameters coincide.\\[7pt]
       $\displaystyle r=\frac{\eta}{\pi+\sigma+1},\qquad
                      \operatorname{Frac}(B)=\mathbb Q(\sigma,r)$};
\end{tikzpicture}
\caption{The two-pencil model is a double cover of the parameter plane
drawn on the left. The Coble involution exchanges the two parameters
and fixes \(\eta\), so its quotient uses \(\sigma=t+q\) and
\(\pi=tq\). The quadratic discriminant \(\sigma^2-4\pi\) records
the diagonal \(t=q\) on this affine chart. The rational coordinate
\(r\) then converts the quotient equation into a linear equation for
\(\pi\). Solid and dashed lines show fibres exchanged by \(\kappa\).}
\label{sp:two-pencil-quotient-figure}
\end{figure}
\FloatBarrier

\subsection{A double plane branched along three conics}

The rational parametrization of the quotient also determines the branch
curve of the K3 double cover. Substituting it into
\(\sigma^2-4\pi\) factors the branch equation into three conics.

\begin{corollary}\label{sp:three-conic-model}
The original K3 surface is birational over \(\mathbb Q\) to
\begin{equation}\label{sp:three-conic-double-plane}
 V^2=(r^2-\sigma^2+8\sigma)
       \{(\sigma+2)r-\sigma(\sigma-2)\}
       \{(\sigma+2)r+\sigma(\sigma-2)\}.
\end{equation}
The Coble involution is \(V\mapsto-V\). The forward and inverse maps
recover the two pencil parameters:
\[
 V=(t-q)\delta,\qquad
 t=\frac{\sigma+V/\delta}{2},\qquad
 q=\frac{\sigma-V/\delta}{2}.
\]
The branch curve in \(\mathbb P^2_{[\sigma:r:h]}\) is the union of
the three smooth conics
\[
 C_0:r^2-\sigma^2+8\sigma h=0,
 \qquad
 C_\pm:(\sigma+2h)r\pm\sigma(\sigma-2h)=0.
\]
Over characteristic zero, its double cover has singularities
\(D_4+3A_3+3A_1\). Resolving the branch configuration requires
thirteen blowups of rational points of the plane, including infinitely
near points. On that rational surface the resolved branch divisor
consists of four disjoint rational curves of self-intersection \(-4\).
\end{corollary}

\begin{proof}
The quadratic extension in \eqref{sp:finite-coble-cover} is obtained by
adjoining \(t-q=\sqrt{\sigma^2-4\pi}\). Substituting
\eqref{sp:coble-rational-parametrization} gives
\[
 (\sigma^2-4\pi)\delta^2
 =\delta\{(\sigma+2)^2r^2-\sigma^2(\sigma-2)^2\},
\]
which proves the equation and the comparison maps.

The three conics meet at the ordinary triple point \((0,0)\), with
distinct tangent lines \(\sigma=0\), \(r=\sigma\), and
\(r=-\sigma\). Their other affine intersections are ordinary double
points: \(C_+\cap C_-\) at \((2,0)\), and \(C_0\cap C_\pm\)
at \((-1,\mp3)\). At infinity they are pairwise tangent:
\[
 C_+\cap C_-:[0:1:0],\qquad
 C_0\cap C_+:[1:-1:0],\qquad
 C_0\cap C_-:[1:1:0].
\]
Each tangency has intersection multiplicity two. For each pair of conics
the triple point contributes one, the further transverse point contributes
one, and the tangency contributes two. Their sum is four, so B\'ezout's
theorem shows that the list is complete.

A double cover has a \(D_4\) singularity over an ordinary branch
triple point, an \(A_1\) singularity over a transverse double point,
and an \(A_3\) singularity over a simple tangency of two smooth
branches. Blow up the triple point; its exceptional curve belongs to
the branch divisor because the original multiplicity is odd. Blow up
its three intersections with the strict transforms, the three other
transverse intersections, and twice at each of the three tangencies.
The count is
\[
 \underbrace{1+3}_{\text{triple point and its exceptional curve}}
 +\underbrace{3}_{\text{other transverse points}}
 +\underbrace{2\cdot3}_{\text{tangencies}}=13.
\]
All blowups are defined over \(\mathbb Q\).
The three strict transforms and the exceptional curve over the triple
point are then disjoint. The latter has self-intersection
\(-1-3=-4\). Each strict conic has self-intersection
\(4-1-1-2-4=-4\), accounting respectively for the triple point,
the subsequent intersection with its exceptional curve, the two
ordinary double points, and the two resolved tangencies.
\end{proof}

The existence of a rational Coble quotient, its elliptic configurations,
and a model obtained by thirteen blowups are already in
\cite[Section~5.5]{DolgachevSalem}. Here the three conics and every
comparison map are written in the invariant coordinates of the
cofactor-induced involution.

\subsection{Reciprocal coordinates and translation by two-torsion}

Let \(\gamma[z]=[1/z_1:1/z_2:1/z_3:1/z_4]\), and let
\(\tau\) exchange the first two coordinates. The linear transformation
\(Rz=(s_z-2z_i)_i\) satisfies
\(R^2=4I\), \(Q(Rz)=16Q(z)\), and conjugates \(\kappa\) to
\(\gamma\). Both \(\gamma\) and \(\tau\) replace \(t\) by
\(t^{-1}\), so \(\tau\gamma\) preserves the pencil.

\begin{proposition}\label{sp:reciprocal-two-torsion}
Put \(v=t+t^{-1}\). On the elliptic curve over \(\mathbb Q(v)\)
\[
 E_v:\quad y^2=x^3+(v+2)^2x^2
             +8v(v^2-4)x+16(v^2-4)^2,
\]
the transformation \(\tau\gamma\) is translation by the rational
two-torsion point \(T=(-4(v+2),0)\).
\end{proposition}

\begin{proof}
The comparison with \eqref{sp:old-elliptic-equation} is
\[
 x=4(v-2)(t+1)u,
 \qquad y=\frac{4(v-2)(t+1)}t\,w.
\]
Reciprocating the four coordinates and then exchanging the first two
gives
\[
 (u,w)\longmapsto
 \left(-\frac{1+(t+1)u}{D},-\frac{4tw}{D^2}\right).
\]
In \((x,y)\) coordinates this becomes
\[
 (x,y)\longmapsto
 \left(\frac{64(v+2)}{x+4(v+2)}-4(v+2),
       -\frac{64(v+2)y}{\{x+4(v+2)\}^2}\right).
\]
These are the chord-and-tangent formulas for addition by \(T\),
as follows by shifting the root \(x=-4(v+2)\) to zero in the cubic.
\end{proof}

\end{document}